\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,microtype,xurl,xcolor,needspace,booktabs}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds,fit,shapes.geometric}
\definecolor{foldblue}{HTML}{2B5E8E}
\definecolor{foldorange}{HTML}{B65731}
\definecolor{foldgray}{HTML}{8B9399}
\definecolor{foldgreen}{HTML}{427E70}
\tikzset{
  fold edge/.style={draw=foldgray!80,line width=.75pt,line cap=round},
  marked edge/.style={draw=foldorange,line width=2.1pt,line cap=round},
  mirror/.style={draw=foldblue!55,dashed,line width=.75pt},
  part A/.style={circle,draw=foldblue,fill=foldblue,inner sep=0pt,minimum size=4.5pt},
  part B/.style={circle,draw=foldblue,fill=white,inner sep=0pt,minimum size=4.5pt},
  diagram label/.style={font=\small},
  diagram arrow/.style={-{Stealth[length=4pt,width=3pt]},line width=.8pt,draw=foldblue},
}

\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A characterization of cut-percolating bigraphs},
  pdfauthor={Václav Rozhoň},
  pdfkeywords={graph norms, cut-percolation, reflection groups, graph isomorphism, designs},
  pdflang={en-US}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Fold}{\operatorname{Fold}}
\newcommand{\RR}{\mathbb R}
\newcommand{\EE}{\mathbb E}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\NN}{\mathbb N}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\makeatletter
\renewcommand{\@maketitle}{%
  \newpage
  \null
  \vskip 0pt
  \begin{center}
    {\LARGE \@title \par}
    \ifx\@author\@empty\else
      \vskip .5em
      {\large \begin{tabular}[t]{c}\@author\end{tabular}\par}
    \fi
    \vskip .5em
    {\small \@date \par}
  \end{center}
  \vskip .4em
}
\makeatother
\title{A characterization of cut-percolating bigraphs\thanks{%
All mathematical work was done by GPT-6. The author takes responsibility for the
correctness of the paper.}}
\author{V\'aclav Rozho\v{n}\\[2pt]
  {\small Charles University, Prague, Czech Republic}}
\date{October 11, 2026}
\begin{document}
\maketitle
\begin{abstract}
Conlon and Lee introduced reflection bigraphs and cut-percolation
in their study of graph norms. We prove that, for connected
bigraphs, these two notions coincide, confirming their prediction.
\end{abstract}
\section{Introduction}
Let $H=(A,B;E)$ be a connected bipartite graph with at least one
edge. We distinguish its two vertex parts and call it a
\emph{bigraph} (Definition~\ref{def:bigraph}). For a bounded
measurable function, or \emph{kernel}, $W:[0,1]^2\to\RR$, its
homomorphism density is
\[
 t_H(W)=\int_{[0,1]^A\times[0,1]^B}
       \prod_{uv\in E}W(x_u,y_v)\,dx\,dy.
\]
When $W$ represents the adjacency matrix of a finite graph,
this integral is the proportion of vertex maps that preserve
edges \cite{Lovasz}. The graph $H$ is \emph{weakly norming} if
$\|W\|_{r(H)}:=t_H(|W|)^{1/|E|}$ is a norm on kernels
(Definition~\ref{def:weak-norming}).

Even cycles, complete bipartite graphs, and hypercubes are weakly
norming \cite{Hatami}. Every weakly norming graph is also
edge-transitive: its symmetries can move any edge to any other
\cite{Sidorenko}. A full classification remains open.
Graph norms have close ties to quasirandomness
\cite{Thomason87,CGW}, Schatten--von Neumann norms
\cite{Hatami,Lovasz}, graphon theory \cite{Lovasz,DGRR},
and Sidorenko's inequality \cite{Sidorenko93,Hatami}.

Conlon and Lee \cite{CL} introduced a broad class of weakly norming
graphs, the \emph{reflection bigraphs}. Their construction included
all examples known at the time, and it remains open whether it
captures every weakly norming graph. Roughly, take a finite group
generated by Euclidean reflections and two points in one closed
region between its reflecting hyperplanes. The two vertex parts
are distinguished copies of the points' image sets, with an edge
for each pair of images obtained from the same group element;
see Figure~\ref{fig:reflection-chambers} and
Definition~\ref{def:reflection}.

Their proof proceeds through a combinatorial property called
\emph{cut-percolation}. A \emph{fold} uses a part-preserving symmetry
that is its own inverse and exchanges two sides separated by its
fixed vertices. It keeps the marked edges on one side and copies
that pattern to the other (Definition~\ref{def:fold}). A graph is
cut-percolating if a sequence of folds spreads one marked edge to
all edges;
Figure~\ref{fig:c6-percolation} illustrates this on the six-cycle.
Conlon and Lee proved that reflection bigraphs cut-percolate and
that cut-percolating bigraphs are weakly norming \cite{CL}.
Write $\Fold(H)$ for the group generated by the fold symmetries.

Conlon and Lee suggested that cut-percolating bigraphs should in
turn be reflection bigraphs \cite[Section~6]{CL}. Our main result
proves this prediction (Theorem~\ref{thm:classification}).
Figure~\ref{fig:implications} puts the result in context: reflection
bigraphs now have several equivalent structural characterizations,
while weakly norming graphs have equivalent analytic
characterizations from earlier work \cite{Hatami,DGRR,LS}.
Showing that these two classes coincide would give a powerful structural
characterization of weakly norming graphs.

We also obtain further characterizations and recognition results for
cut-percolating bigraphs, which we describe below.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \step in {0,1,2,3}{
  \pgfmathsetmacro{\xoffset}{3.35*\step}
  \begin{scope}[shift={(\xoffset,0)}]
    \foreach \j in {0,...,5}
      \coordinate (v\j) at ({60*\j}:1);
    \ifcase\step
      \fill[foldblue!8] (v1)--(v0)--(v5)--(v4)--cycle;
      \def\markedlist{0}\def\wallangle{60}\def\edgecount{1}
    \or
      \fill[foldblue!8] (v0)--(v1)--(v2)--(v3)--cycle;
      \def\markedlist{0,1}\def\wallangle{0}\def\edgecount{2}
    \or
      \fill[foldblue!8] (v2)--(v1)--(v0)--(v5)--cycle;
      \def\markedlist{0,1,4,5}\def\wallangle{120}\def\edgecount{4}
    \or
      \def\markedlist{0,1,2,3,4,5}\def\edgecount{6}
    \fi
    \ifnum\step<3
      \draw[mirror] (\wallangle:1.34)--({180+\wallangle}:1.34);
    \fi
    \foreach \j in {0,...,5}{
      \pgfmathtruncatemacro{\nextj}{mod(\j+1,6)}
      \draw[fold edge] (v\j)--(v\nextj);
    }
    \foreach \j in \markedlist{
      \pgfmathtruncatemacro{\nextj}{mod(\j+1,6)}
      \draw[marked edge] (v\j)--(v\nextj);
    }
    \foreach \j in {0,...,5}{
      \ifodd\j
        \node[part B] at (v\j) {};
      \else
        \node[part A] at (v\j) {};
      \fi
      \node[font=\scriptsize,fill=white,inner sep=1pt]
        at ({60*\j}:1.18) {$\j$};
    }
    \node[font=\small,text=foldorange] at (0,-1.6)
      {$\edgecount$ marked \ifnum\edgecount=1 edge\else edges\fi};
  \end{scope}
}
\foreach \j in {1,2,3}{
  \pgfmathsetmacro{\xarrow}{3.35*(\j-1)+1.47}
  \draw[diagram arrow] (\xarrow,0)--({\xarrow+.41},0);
}
\end{tikzpicture}
\caption{Three folds spread one marked edge over $C_6$.
At each step, keep the pattern in the shaded half and copy it
across the dashed line. The number of marked edges grows from
one to two, then four, then six. Filled and empty vertices
distinguish the two vertex parts.}
\label{fig:c6-percolation}
\end{figure}

\begin{figure}[!b]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \tikzset{
    notion/.style={rectangle,draw=black,line width=.6pt,
      minimum width=3.6cm,minimum height=1.15cm,
      inner xsep=5pt,inner ysep=5pt,align=center,font=\small},
    implication/.style={-{Stealth[length=4.5pt,width=3.5pt]},
      draw=black,line width=.7pt},
    implication label/.style={font=\small,align=center},
  }

  \node[font=\small\bfseries] at (0,4.5) {Analytic characterizations};
  \node[font=\small\bfseries] at (8.4,4.5) {Structural characterizations};
  \node[notion] (holder) at (0,3.375)
    {Weak H\"older property};
  \node[notion] (norming) at (0,1.125)
    {Weakly norming};
  \node[notion] (step) at (0,-1.125)
    {Step Sidorenko property};

  \node[notion] (reflection) at (8.4,3.375)
    {Reflection bigraph};
  \node[notion] (percolating) at (8.4,1.125)
    {Cut-percolating};
  \node[notion] (edges) at (8.4,-1.125)
    {$\Fold(H)$\\edge-transitive};
  \node[notion] (parts) at (8.4,-3.375)
    {$\Fold(H)$ transitive\\on each vertex part};

  \draw[implication]
    ($(holder.south)+(-.32,0)$)--($(norming.north)+(-.32,0)$)
    node[midway,left=5pt,implication label] {immediate};
  \draw[implication]
    ($(norming.north)+(.32,0)$)--($(holder.south)+(.32,0)$)
    node[midway,right=5pt,implication label] {\cite{Hatami}};
  \draw[implication]
    ($(norming.south)+(-.32,0)$)--($(step.north)+(-.32,0)$)
    node[midway,left=5pt,implication label] {immediate};
  \draw[implication]
    ($(step.north)+(.32,0)$)--($(norming.south)+(.32,0)$)
    node[midway,right=5pt,implication label] {\cite{DGRR}};

  \draw[implication]
    (reflection.south)--(percolating.north)
    node[midway,right=5pt,implication label] {\cite{CL}};
  \draw[implication]
    (percolating.south)--(edges.north)
    node[midway,right=5pt,implication label] {immediate};
  \draw[implication]
    (edges.south)--(parts.north)
    node[midway,right=5pt,implication label] {immediate};
  \draw[implication]
    (parts.east)--(11,-3.375)--(11,3.375)--(reflection.east);
  \node[implication label,rotate=90] at (11.25,0)
    {Lemma~\ref{lem:transitive-reflection}};

  \draw[implication]
    ($(percolating.west)+(0,.23)$)--($(norming.east)+(0,.23)$)
    node[midway,above=5pt,implication label] {\cite{CL}};
  \draw[implication,dashed,draw=foldgray]
    ($(norming.east)+(0,-.08)$)--($(percolating.west)+(0,-.08)$)
    node[midway,below=7pt,implication label,text=foldgray!60!black]
    {Conjecture};

  \draw[implication,draw=foldgreen]
    ($(norming.east)+(0,-.4)$)--(2.2,.725)--(2.2,-.25)
    --(6.2,-.25)--(6.2,.725)--($(percolating.west)+(0,-.4)$);
  \node[implication label,text=foldgreen,below=5pt] at (4.2,-.25)
    {Theorem~\ref{thm:designs}\\only for simple $2$-designs};
\end{tikzpicture}
\caption{Relations for a finite connected simple bigraph $H$ with an
edge. Weak H\"older bounds copy counts with different edge kernels
by their monochromatic counts \eqref{eq:holder}; step Sidorenko
means that averaging a graphon over partition classes cannot
increase its copy count (Definition~\ref{def:step-sidorenko}).
The new implication, Lemma~\ref{lem:transitive-reflection},
closes the right-hand cycle. The dashed arrow remains conjectural.
The green arrow holds for incidence bigraphs of simple two-designs
and their uniform twin blowups.}
\label{fig:implications}
\end{figure}

\Needspace{6\baselineskip}
\subsection{Our results}
\paragraph{Classification.}
Our main theorem gives four equivalent descriptions of the graphs
obtained by the Conlon--Lee method (Figure~\ref{fig:implications}).
Edge-transitivity of $\Fold(H)$ means that a sequence of fold
symmetries can move any edge to any other. If the copying process
could only add red edges, this would suffice to make every edge red:
we could reach each edge in turn without losing earlier marks.
In the actual folding game, however, a fold copies both red and
uncolored edges. A red edge becomes uncolored when its counterpart
on the retained side is uncolored. Thus, the implication from
edge-transitivity to cut-percolation is nontrivial.

Transitivity of $\Fold(H)$ on each vertex part is a weaker
condition: any vertex can be moved to any other in the same part,
without requiring the same for edges. We show that even this
condition forces a reflection representation
(Lemma~\ref{lem:transitive-reflection}).

\Needspace{10\baselineskip}
\begin{theorem}[Classification]\label{thm:classification}
Let $H=(A,B;E)$ be a finite connected simple bigraph with at least
one edge. The following conditions are equivalent:
\begin{enumerate}
\item $\Fold(H)$ is transitive on each of $A$ and $B$;
\item $\Fold(H)$ is transitive on $E$;
\item $H$ is a reflection bigraph for a finite Coxeter system;
\item $H$ is cut-percolating.
\end{enumerate}
\end{theorem}

Thus transitivity on the two vertex parts already forces
percolation and a reflection representation. In particular,
\textup{(ii)}$\Rightarrow$\textup{(iv)} settles
Coregliano's explicit Conjecture~1.1 \cite{Coregliano}.
The equivalence with \textup{(iii)} confirms the stronger
reflection prediction stated immediately after Conjecture~6.1
in \cite[Section~6]{CL}. Together with their theorem that
reflection bigraphs are weakly norming, it also settles that
conjecture; see Remark~\ref{rem:broader-cut-group} for the
authors' clarification.

\paragraph{Recognition.}
The classification raises an algorithmic question: given a graph,
can we decide efficiently whether it cut-percolates? We reduce
this problem to graph isomorphism, using polynomially many queries
on graphs of polynomial size and polynomial work between them. This is a
\emph{polynomial-time Turing reduction}
(Section~\ref{sec:recognition-model}).

\Needspace{5\baselineskip}
\begin{theorem}[Recognition]\label{thm:recognition}
On finite connected simple bigraphs with at least one edge,
recognizing cut-percolation is polynomial-time Turing reducible
to graph isomorphism. For an input with $n$ vertices, it can
therefore be decided in time $n^{(\log n)^{O(1)}}$, and in
polynomial time at any fixed maximum degree.
\end{theorem}

The running-time bounds use the graph-isomorphism algorithms of
Babai \cite{Babai} and Luks \cite{Luks}. Section~\ref{sec:recognition}
also gives short, efficiently checkable certificates and an
alternative proof independent of the classification.

\paragraph{Incidence designs.}
For incidence bigraphs of simple two-designs, we can also settle
the remaining implication from weak norming to cut-percolation.
Recall that a two-design consists of equal-sized subsets, called
\emph{blocks}, with every point pair in the same number of blocks;
simple means that no block is repeated (Definition~\ref{def:design}).

\Needspace{7\baselineskip}
\begin{theorem}[Simple two-designs]\label{thm:designs}
Let $F$ be the incidence bigraph of a simple two-design on $v$
points, with block size $2\le k<v$ and every point pair in at
least one block. Then $F$ is cut-percolating if and only if every
$k$-element subset of the points is a block. Within this family,
cut-percolation, being a reflection bigraph, and weak norming
are equivalent. The same classification holds after uniformly
duplicating vertices independently in the two parts.
\end{theorem}

These \emph{complete designs} were already known to give weakly
norming reflection bigraphs \cite{CL}. Our contribution is to
exclude all other designs, even after vertex duplication.
The proof in Appendix~\ref{app:designs} is analytic and independent
of the structural classification.

\paragraph{The one-sided criterion fails.}
Coregliano \cite[Section~7]{CoreLeft} suggested a one-sided analogue:
if the fold group is transitive on the left part, can folds spread
one marked left vertex to the whole left part
(Definition~\ref{def:left-percolation})? We give a counterexample,
showing why transitivity on both parts matters in
Theorem~\ref{thm:classification}.

\begin{theorem}[One-sided counterexample]\label{thm:one-sided}
There is a connected bigraph on $256$ vertices, each of degree
four, whose fold group is transitive on the left part, but no
fold sequence spreads one marked left vertex to the whole left
part. This bigraph is not weakly norming.
\end{theorem}

Section~\ref{sec:one-sided} gives the construction and determines
all its folds. The obstruction to weak norming is in
Appendix~\ref{app:local-obstruction}.

\paragraph{Concrete consequences.}
Two vertices in the same part are \emph{twins} if they have the
same neighbors (Definition~\ref{def:twins}). For a connected
cut-percolating graph without twins, the full group $\Fold(H)$
itself is a finite reflection group (Theorem~\ref{thm:intrinsic}).
In general, identifying twin vertices gives this intrinsic
reflection structure (Corollary~\ref{cor:all-twins}).
For fixed degrees $a,b$ on the two parts, there are only finitely
many connected cut-percolating bigraphs exactly when at least
one of $a,b$ is odd (Theorem~\ref{thm:degree-finiteness}).
At every odd prime degree $p\ge5$, exactly four such bigraphs
occur (Theorem~\ref{thm:prime-degree}).
We also classify those with no cycle of length less than eight
(Theorem~\ref{thm:large-girth}). Among them, only the edge--triangle
incidence bigraph of the regular $24$-cell has minimum degree
at least three. It has $192$ vertices; its two parts index the
edges and triangular faces of that four-dimensional polytope,
with adjacency by containment. Appendix~\ref{app:consequences}
derives these lists from the finite Coxeter diagrams.

\subsection{Further context and previous work}\label{sec:previous-work}
The homomorphism density introduced above extends to independent
probability spaces for the two vertex parts and to a different
kernel on each edge (Section~\ref{sec:analytic-formulations}).
This extension explains the role of H\"older and Cauchy--Schwarz
in the theory.

\paragraph{Analytic characterizations.}
Hatami's generalized H\"older inequality \cite[Theorem 2.8]{Hatami},
stated in \eqref{eq:holder} and also
called \emph{decorated H\"older}, allows a different kernel on each
edge. Writing $m=|E|$, it implies the Sidorenko inequality
\[
 t_H(W)\ge\left(\int_{[0,1]^2}W\right)^m
 \qquad(W\ge0).
\]
Sidorenko's conjecture asks for this bound for every bipartite $H$
\cite{Sidorenko93}. Progress beyond weakly norming graphs includes
graphs with a vertex adjacent to every vertex of the other part
\cite{CFS} and graphs built by suitable gluings of trees \cite{CKLL}.

In the usual formulation with \emph{graphons}, symmetric measurable
functions $[0,1]^2\to[0,1]$ \cite{Lovasz}
(Section~\ref{sec:analytic-formulations}),
Kr\'al', Martins, Pach, and Wrochna \cite{KMPW} introduced the
step Sidorenko property from Figure~\ref{fig:implications}.
Weak norming immediately implies it: the averaging operation
cannot increase a relabeling-invariant norm, by convexity;
see the explanation after Definition~\ref{def:step-sidorenko}.
Dole\v{z}al, Greb\'{i}k, Hladk\'{y}, Rocha, and
Rozho\v{n} \cite[Theorem 3.25]{DGRR} proved the converse for
connected graphs.
Lee and Sch\"ulke \cite[Theorem 1.5(i)]{LS} characterized weak
norming by convexity of $W\mapsto t_H(W)$ on nonnegative graphons:
the value at a weighted average of kernels is at most the same
weighted average of their values. They used Hessians, matrices of second partial derivatives
along finite-dimensional kernel perturbations, to exclude several
edge-transitive candidates; the same test underlies
Lemma~\ref{lem:cross-covariance}.

These characterizations are analytic tests for the property,
rather than a description of the graphs that have it.
The remaining structural question is whether every connected
weakly norming bigraph is cut-percolating. We leave this open.
By Theorem~\ref{thm:classification}, it is equivalent to asking
whether weak norming forces transitivity of the fold group.

\paragraph{Symmetry and percolation.}
Hatami \cite{Hatami} proved basic restrictions on weakly norming
graphs, including \emph{biregularity}: all vertices in each part
have the same degree, possibly different between parts
(Definition~\ref{def:bigraph}). Sidorenko \cite{Sidorenko}
proved that a connected weakly norming graph must be
edge-transitive under its full automorphism group, the group of
all part-preserving graph symmetries (Section~\ref{sec:graph-notation}).
That group can be larger than the fold group.
For instance, the Heawood graph has an edge-transitive
automorphism group but is not weakly norming. It is the incidence
graph of the Fano plane, the design on seven points whose seven
three-point blocks contain each point pair exactly once. The criteria of \cite{KMPW} exclude it;
Example~\ref{ex:fano-profile} gives an explicit witness.

For reflection bigraphs, Baek, Conlon, and Lee
\cite[Section 3.1]{BCL} gave an algebraic proof of percolation
on the Coxeter coset spaces of
Definition~\ref{def:reflection}. They used a stronger percolation
property to bound the number of edges in graphs containing no
copy of certain incidence graphs. These arguments start with a reflection representation;
our classification recovers one from the fold group.

Coregliano \cite{Coregliano} proved that a connected bigraph
cut-percolates exactly when every \emph{fold-stable} edge
coloring is monochromatic. Here a coloring may change under
a fold provided the resulting colored bigraph is isomorphic
to the original one (Definition~\ref{def:fold-stable}).
Monochromatic means that all edges have one color.
Our classification supplies a simpler
obstruction: when percolation fails, a nonempty proper union
of fold-group orbits in one vertex part gives a nonconstant
two-color \emph{star coloring}, with all edges at each vertex of
one part sharing a color, fixed pointwise by every oriented
fold. See Corollary~\ref{cor:star-obstruction}.

\paragraph{Incidence designs.}
Our analytic argument builds on the positivity tests for weighted
homomorphism counts of Kr\'al', Martins, Pach, and Wrochna
\cite[Theorem 3]{KMPW}. If a design's incidence bigraph is weakly
norming, these tests force swaps of points to preserve the blocks.
We show that there must be enough
such swaps to make every subset of the prescribed size a block.
The argument also handles uniform vertex duplication. Together
with the known reflection construction \cite{CL}, this proves
Theorem~\ref{thm:designs} independently of the structural classification.

\Needspace{8\baselineskip}
\subsection{Proof ideas and organization}
The proof of the classification has two steps.

\paragraph{Finding a reflection quotient.}
The graph's \emph{Laplacian} is the matrix in~\eqref{eq:laplacian}
comparing each vertex value with the values at its neighbors.
Place the vertices in its \emph{Fiedler eigenspace}, the eigenspace
for the smallest positive eigenvalue, by projecting their coordinate
vectors onto it, as in~\eqref{eq:spectral-map}. A fold is \emph{atomic}
if it exchanges just two components outside its fixed vertices
(Definition~\ref{def:atomic}). Its
\emph{odd functions}, which change sign under the involution, are
controlled by the \emph{Dirichlet Laplacian} on one component:
the Laplacian restricted to functions zero outside that component.
Its lowest eigenvector is strictly positive and unique up to scale.
Consequently, the atom acts on the Fiedler eigenspace either
trivially or as an orthogonal reflection. The reflecting
hyperplane, or \emph{mirror}, contains exactly the images of its
fixed vertices. Identifying vertices with the same image gives the
\emph{spectral quotient}, which is a reflection bigraph.
Section~\ref{sec:spectral-setup} defines the spectral objects;
Definition~\ref{def:spectral-quotient} defines the quotient.

\paragraph{Recovering the fibers.}
The vertices above one quotient vertex form its \emph{vertex
fiber}; the edges above one quotient edge form its \emph{edge
fiber} (Definition~\ref{def:spectral-quotient}).
Fold all image points into one fundamental chamber by a sequence
of atomic folds. This sequence gives a bijection from each original vertex
fiber to one of two fibers above a chosen \emph{base edge}, and
from each whole edge fiber to the base edge fiber, using compatible
endpoint bijections.
The original graph is therefore exactly a part-respecting
tensor product $H=R\otimes F$: its vertices have two coordinates,
and adjacency holds in both coordinates
(Definition~\ref{def:tensor}). Here $R$ is the reflection quotient,
and the \emph{residual factor} $F$ is the graph inside the base
edge fiber (Theorem~\ref{thm:tensor}). It inherits fold-group
transitivity and has fewer edges. Induction gives the
classification.

\paragraph{Recognizing cut-percolation.}
The Laplacian eigenvectors identify a polynomial list of possible
component pairs exchanged by atomic folds
(Lemma~\ref{lem:support-list}). Graph-isomorphism queries then
determine which vertex moves these folds allow. By the classification,
it suffices to check whether these moves connect each vertex part
(Section~\ref{sec:vertex-recognition}).

\paragraph{Excluding incomplete designs.}
We record, for each point, the labels assigned to its neighboring
blocks after deleting one chosen block
(Definition~\ref{def:profiles}). Decorated H\"older imposes a
positivity condition on these records (Lemma~\ref{lem:profile-psd}).
For a design, this forces enough swaps of points to generate all
point permutations, so every possible block must be present.
Deleting all copies of the chosen block extends the argument to
uniform vertex duplication.

\paragraph{Separating the one-sided notions.}
The counterexample encodes its left vertices by bit strings.
Some bits can be copied freely. Among vertices agreeing on these
bits, differences in the remaining three bits survive every fold
sequence. This prevents percolation,
although the fold symmetries together can move any left vertex
to any other. The key work is to determine all folds, ruling out
further symmetries that could erase the protected differences
(Section~\ref{sec:one-sided}).

Section~\ref{sec:prelim} introduces folds, reflection bigraphs,
and their connection to graph norms.
Section~\ref{sec:structure} proves the classification, and
Section~\ref{sec:recognition} gives the recognition algorithm
and an independent alternative. Section~\ref{sec:one-sided}
constructs the one-sided counterexample.
Appendix~\ref{app:designs} contains the design classification
and its analytic inequality, and settles Problem~2 of Amarra,
Devillers, and Praeger \cite{ADP} (Corollary~\ref{cor:adp-aut}).
Appendix~\ref{app:consequences}
describes the intrinsic fold group and derives the consequences
for degrees and short cycles. Appendix~\ref{app:local-obstruction}
proves the analytic obstruction for the one-sided counterexample.

\section{Folds, reflection bigraphs, and graph norms}\label{sec:prelim}
\subsection{Graphs, symmetries, and notation}\label{sec:graph-notation}
\begin{definition}\label{def:bigraph}
A \emph{bigraph} is a finite simple bipartite graph $H=(A,B;E)$
with distinguished vertex parts $A=A(H),B=B(H)$ and
$E=E(H)\subseteq A\times B$.
Simple means that there are no loops or repeated edges.
It is \emph{biregular} if all vertices of $A$ have one common
degree and all vertices of $B$ have another common degree.
\end{definition}
All maps of bigraphs preserve the specified parts. A
\emph{homomorphism} preserves edges; an \emph{isomorphism} is a
bijection preserving both edges and nonedges. An \emph{automorphism}
is an isomorphism from a graph to itself, and an \emph{endomorphism}
is a homomorphism from a graph to itself. Write $\Aut(H)$ for the
automorphism group.

Throughout the paper, our definitions and results concern connected
bigraphs with at least one edge.\footnote{For the disconnected case of
graph norms, see Garbe, Hladk\'y, and Lee~\cite[Theorem 3.1]{GHL}.}
Auxiliary graphs and subgraphs need not be connected.

We write $V(H)=A\sqcup B$, where $\sqcup$ denotes disjoint union,
$N_H(v)$ for the neighbors of $v$, and $\deg_H(v)=|N_H(v)|$.
For a vertex set $T$, put $N_H(T)=\bigcup_{v\in T}N_H(v)$.
We omit the subscript when the graph is clear.
The induced subgraph $H[U]$ keeps the vertices in $U$ and all
edges between them; $H-Z=H[V(H)\setminus Z]$.
A \emph{vertex cut} is a set whose deletion leaves at least two
connected components. The complete bigraph $K_{a,b}$ has parts of
sizes $a,b$ and every possible edge; $C_\ell$ is the cycle with
$\ell$ edges. A \emph{star} is $K_{1,d}$, with one center and $d$
leaves. The star at a vertex means the set of its incident edges.
In $\RR^{V(H)}$, $\mathbf e_v$ is one at $v$ and zero elsewhere.
Throughout, $\NN=\{0,1,2,\ldots\}$.

\begin{definition}\label{def:actions}
For a group $G$ acting on a set $U$, the \emph{orbit} of $u$ is
$Gu=\{gu:g\in G\}$ and its \emph{stabilizer} is
$\Stab_G(u)=\{g\in G:gu=u\}$.
The action is \emph{transitive} if it has one orbit.
For $G\le\Aut(H)$, the induced action on edges sends $uv$ to
$(gu)(gv)$; $G$ is \emph{edge-transitive} if any two edges are
related by this action. Transitivity on each part means that each
of $A,B$ is one vertex orbit.
\end{definition}
A permutation fixes a set \emph{pointwise} if it fixes every member,
and preserves it \emph{setwise} if it maps the set onto itself.
We put $\Fix(f)=\{v:f(v)=v\}$.
An \emph{involution} is a nonidentity permutation whose square is
the identity. A subgroup \emph{generated} by permutations consists
of all finite products of those permutations and their inverses.
Conjugating $f$ by $g$ means replacing it by $gfg^{-1}$.
The symmetric group $\Sym(U)$ consists of all permutations of $U$;
$\Sym(v)$ abbreviates $\Sym(\{1,\ldots,v\})$.
A \emph{transposition} $(u\ w)$ swaps $u,w$ and fixes everything else.

\begin{definition}\label{def:twins}
Vertices in the same part with identical neighborhoods are
\emph{twins}. A bigraph is \emph{twin-free} if each twin class is
a singleton. The \emph{uniform twin blowup} $F(a,b)$, for integers $a,b\ge1$, replaces each
left vertex of $F$ by $a$ independent copies and each right vertex
by $b$ independent copies, replacing each original edge by all
$ab$ edges between its two clone classes. These copies are also called
\emph{clones}.
\end{definition}

\subsection{Genuine folds and cut-percolation}
\begin{definition}\label{def:fold}
A \emph{fold involution} is a nonidentity automorphism $f$ with $f^2=1$ such that
no connected component of $H-\Fix(f)$ is preserved setwise by $f$.
Thus those components occur in exchanged pairs. Choose a union $L$
containing one component from each pair and set $Z=\Fix(f)$.
The associated \emph{oriented fold} $t$ is
\[
 t(v)=\begin{cases}v,&v\in L\cup Z,\\ f(v),&v\in f(L).\end{cases}
\]
We call $L$ the retained side, $L,f(L)$ the \emph{open sides},
and $Z$ their fixed boundary. The \emph{fold group} $\Fold(H)$ is
generated by all fold involutions of $H$.
\end{definition}

There is no edge from $L$ to $f(L)$, so $t$ is a graph endomorphism.
Conversely, a side partition $V(H)=L\sqcup Z\sqcup f(L)$ with
$Z=\Fix(f)$ and no edge between the two open sides gives a fold in
Definition~\ref{def:fold}. This is the fold convention of Coregliano
\cite[Definition 2.6]{Coregliano}.

\begin{definition}\label{def:percolation}
The bigraph $H$ is \emph{cut-percolating} if there are an edge $e_0$
and a possibly empty sequence of oriented folds $t_1,\ldots,t_\ell$ such that
\[
 E_0=\{e_0\},\qquad E_i=t_i^{-1}(E_{i-1}),\qquad E_\ell=E(H).
\]
Here a fold acts on an edge through its two endpoints. Equivalently,
a composition of oriented folds sends every edge to one edge.
\end{definition}

A \emph{word} of transformations means a finite sequence composed
in chronological order; it is \emph{collapsing} if its image is a
singleton. The empty word acts as the identity.
The order reversal in the equivalent formulation is useful: if
$q=t_\ell\circ\cdots\circ t_1$ is a collapsing word in chronological
order, its inverse-image percolation sequence uses
$t_\ell,t_{\ell-1},\ldots,t_1$.

\begin{definition}\label{def:atomic}
A nonidentity fold involution is \emph{atomic} if its nonfixed set
has exactly two connected components.
Its \emph{moved support} is $V(H)\setminus\Fix(f)$, the union of
these two components.
\end{definition}

\begin{lemma}\label{lem:decomposition}
Every fold involution is a product of commuting atomic fold
involutions. Every oriented fold is a composition of commuting
oriented atomic folds. Atomic folds are invariant under conjugation
by $\Aut(H)$.
\end{lemma}
\begin{proof}
For each exchanged component pair, restrict the involution to that
pair and fix all other vertices. This is an automorphism: every edge
leaving either component ends at a vertex fixed by the original
involution. It is atomic. The restrictions have disjoint moved
supports and multiply to the original involution. Orienting each
restriction toward its original retained component gives the
oriented decomposition. Conjugation preserves fixed sets and
connected components, proving the last assertion.
\end{proof}

\begin{remark}[Choices of halves]\label{rem:cl-percolation}
Conlon--Lee \cite[Section~3]{CL} fix a compatible pair of
exchanged halves for each fold involution and allow copying in
either direction. Definition~\ref{def:fold} instead allows the
choice to vary between occurrences of the same involution.
Both conventions generate exactly the same vertex maps, and
hence the same percolating sequences after inserting intermediate
steps. Indeed, Lemma~\ref{lem:decomposition} expresses every
oriented fold as a composition of oriented atomic folds.
An atomic fold has just one exchanged component pair, so its
halves are unique up to reversal and both orientations are
available under either convention. Thus
Definition~\ref{def:percolation} agrees with Conlon--Lee's
percolation notion, independently of their fixed choices.
This argument uses all fold involutions, including the atomic
restrictions; it need not hold for a prescribed smaller family.
\end{remark}

\begin{remark}[The broader fixed-cut group]\label{rem:broader-cut-group}
Conlon--Lee's original definition of a cut involution required
only that its fixed set be a vertex cut; their folding maps also
required exchanged sides. They later included the latter condition
in the definition and explained that it had been used implicitly
throughout their earlier work~\cite[Section~3, footnote~1]{CLdom}.
Our assertions about their conjecture use this clarified convention.

The literal fixed-cut condition defines a possibly larger group,
which we denote by $\operatorname{Cut}(H)$: it is generated by
all involutions $f\in\Aut(H)$ for which $\Fix(f)$ is a vertex
cut, even if $f$ preserves some component of $H-\Fix(f)$ setwise.
Edge-transitivity of this larger group does not imply
cut-percolation.

For example, let $F$ be the incidence bigraph of the Fano plane
and put $H=F(2,1)$, doubling each point vertex. Then $H$ has
21 vertices and 42 edges. Its fold group consists precisely of
the independent swaps within the seven point twin pairs, by
Corollaries~\ref{cor:design-no-atoms} and~\ref{cor:all-twins}.
These swaps have 21 edge orbits, so $H$ does not cut-percolate.
Nevertheless, $\operatorname{Cut}(H)$ is edge-transitive.

To see this, realize the Fano points as the nonzero vectors of
$\mathbb F_2^3$, where $\mathbb F_2$ is the field with two
elements, and its lines as the two-dimensional subspaces,
with adjacency given by membership.
The linear involution
$T(x_1,x_2,x_3)=(x_1+x_2,x_2,x_3)$ fixes the point
$c=(1,0,0)$ and every line through it. Lift $T$ to an
automorphism $\widehat T$ of $H$ by retaining clone indices,
and let $\tau_c$ swap the clones above $c$. The two maps
commute. The moved subgraph of $\widehat T\tau_c$ consists
of the blowup of an eight-cycle and two isolated clones
above $c$. Indeed, $T$ moves four points and four lines;
their induced graph has degree two and no four-cycle,
so it is an eight-cycle. Thus the fixed set of
$\widehat T\tau_c$ is a vertex cut, and
$\widehat T=(\widehat T\tau_c)\tau_c$ belongs to
$\operatorname{Cut}(H)$. The fixed-cut condition is invariant
under conjugation, so conjugating by invertible linear maps
supplies all elementary coordinate additions
$x_i\mapsto x_i+x_j$ with $i\ne j$. These generate the invertible linear
group over $\mathbb F_2$, which is transitive on incident
point--line pairs. Together with the twin swaps, they give
edge-transitivity on $H$.
\end{remark}

\subsection{Reflection bigraphs and tensor products}\label{sec:reflection-bigraphs}
A hyperplane is a linear subspace of codimension one.
An orthogonal reflection fixes a hyperplane pointwise and reverses
the perpendicular direction. The reflecting hyperplane is also
called a \emph{mirror}; its two \emph{closed halfspaces} are the
sets with nonnegative and nonpositive scalar product with a normal
vector, respectively. A finite real reflection group $W$
is a finite group generated by such reflections. Its reflection
hyperplanes divide the orthogonal complement of the common fixed
subspace (the \emph{essential space}) into open
cones called \emph{chambers}. Choose one, called the
\emph{fundamental chamber}; its closure is the \emph{closed
fundamental chamber}. Its bounding hyperplanes are its \emph{walls}.
The reflections in these walls form a generating set $S$ of
\emph{simple reflections}, and $(W,S)$ is a finite Coxeter system.
The word simple refers to
the chosen chamber; the other reflections need not be wall
reflections of that chamber.

The \emph{rank} of the system is $|S|$. For distinct $s,t\in S$,
let $m_{st}$ be the order of $st$. The \emph{Coxeter diagram}
has node set $S$ and an edge $st$ when $m_{st}\ge3$, labeled
by $m_{st}$; labels three are usually omitted. A system is
\emph{irreducible} when this diagram is connected.

We use the following standard facts \cite{Humphreys}. For
$I\subseteq S$, write $W_I=\langle I\rangle$ for the standard
parabolic subgroup, that is, the subgroup generated by $I$.
A point in the closed fundamental chamber has
stabilizer $W_I$, where $I$ consists of the walls containing that
point. Every $W$-orbit meets the closed chamber in exactly one point.

Write $W/W_I$ for the set of left cosets
$wW_I=\{wu:u\in W_I\}$, and similarly for $J\subseteq S$.

\begin{definition}\label{def:reflection}
For $I,J\subseteq S$ with $I\cup J=S$, the
\emph{reflection bigraph} $\mathcal R(W;I,J)$ of Conlon and Lee
\cite{CL} has distinguished
parts $W/W_I$ and $W/W_J$ and edge set
\[
 \{(wW_I,wW_J):w\in W\}.
\]
Repeated pairs are identified, so the graph is simple.
The condition $I\cup J=S$ is exactly the connectedness requirement:
paths change a coset representative by right multiplication in
$W_I$ or $W_J$. We allow $I=S$ or $J=S$, direct products of Coxeter
systems (\emph{reducible} systems), and the trivial system
$W=\{1\}, S=\varnothing$.
\end{definition}

For $\Sym(v)$, the \emph{type-$A_{v-1}$ simple system} consists of
the adjacent transpositions $(1\ 2),(2\ 3),\ldots,(v-1\ v)$.
Its geometric action permutes coordinates in $\RR^v$; the essential
space is the subspace whose coordinate sum is zero.

Geometrically, choose points $x,y$ in the closed chamber with
stabilizers $W_I,W_J$. The two parts are distinguished copies of
their orbits, and the edges are $(wx,wy)$ for $w\in W$.
This description also explains why an edge never crosses a
reflection hyperplane: both endpoints belong to the same closed
chamber $w\overline C$.

\begin{example}\label{ex:reflection-cycle}
Let $W=\Sym(3)$, $S=\{s_1,s_2\}$ with $s_1=(1\ 2)$ and
$s_2=(2\ 3)$, and take $I=\{s_1\}$, $J=\{s_2\}$.
Each part has three cosets and every vertex has degree two.
The resulting graph is $C_6$. In its planar representation the
chambers have angle $60^\circ$, and the two point orbits form
the alternating vertices of a regular hexagon; see
Figure~\ref{fig:reflection-chambers}.
\end{example}

\begin{definition}\label{def:tensor}
The \emph{part-respecting tensor product} $R\otimes F$ has parts
$A(R)\times A(F)$ and $B(R)\times B(F)$. The vertices $(v,x)$ and
$(w,y)$ are adjacent exactly when $vw\in E(R)$ and $xy\in E(F)$.
\end{definition}

Products of reflection bigraphs are reflection bigraphs, using the
direct product of the Coxeter systems and the unions of the
corresponding parabolic subsets. The complete bigraph $K_{a,b}$ is
reflection: use $W=\Sym(a)\times\Sym(b)$ with left stabilizer
$\Sym(a-1)\times\Sym(b)$ and right stabilizer
$\Sym(a)\times\Sym(b-1)$, under the standard type-$A$ simple systems.
The factors with size one are trivial. Consequently
$F(a,b)\cong F\otimes K_{a,b}$.

\subsection{Weak norming and decorated H\"older}\label{sec:analytic-formulations}
Let $(\Omega,\mu)$ and $(\Lambda,\nu)$ be probability spaces. For
bounded measurable functions of two variables, called \emph{kernels},
$W_e:\Omega\times\Lambda\to\RR$, set
\begin{equation}\label{eq:hom-density}
 t_H((W_e)_{e\in E})=
 \int_{\Omega^A\times\Lambda^B}
 \prod_{uv\in E}W_{uv}(x_u,y_v)
 \,d\mu^A(x)\,d\nu^B(y).
\end{equation}
The measures $\mu^A,\nu^B$ are products: each source vertex is
assigned an independent target variable in the corresponding space.
We call this a \emph{decorated homomorphism density}
and write $t_H(W)$ when all edge kernels are equal.

\begin{definition}\label{def:weak-norming}
The bigraph is
\emph{weakly norming} if $W\mapsto t_H(|W|)^{1/|E|}$ is a norm
on the space of bounded kernels, modulo equality almost everywhere,
for every such pair of probability spaces. This is the bigraph
formulation, with independent measures on the two vertex parts.
\end{definition}
Here being a norm means positivity away from zero, absolute
homogeneity, and the triangle inequality. Functions agreeing outside
a set of measure zero are identified.

The \emph{weak H\"older property}, also called \emph{decorated
H\"older}, is the following inequality for every family of
nonnegative bounded kernels:
\begin{equation}\label{eq:holder}
 t_H((W_e)_{e\in E})\le
 \prod_{e\in E} t_H(W_e)^{1/|E|}.
\end{equation}
The implication to weak norming is elementary. For bounded kernels
$U,V$, we have $|U+V|\le |U|+|V|$. Expanding the product defining
$t_H(|U|+|V|)$ and applying \eqref{eq:holder} term by term gives
the triangle inequality. Taking one edge kernel $W\ge0$ and all
others equal to one gives $t_H(W)^{1/|E|}\ge\int W$, ensuring
positivity away from zero; absolute homogeneity is automatic.
The converse is Hatami's theorem \cite{Hatami,Coregliano}.
We also use two known structural facts. Reflection bigraphs are
weakly norming \cite[Theorem 1.2]{CL}, and a connected weakly
norming bigraph has a part-preserving edge-transitive automorphism
group \cite{Sidorenko,Coregliano}. The appendix uses this latter
fact to obtain transitivity on point--block incidences, called
\emph{flags}; see Definition~\ref{def:design}.

\paragraph{Finite models and activities.}\label{def:finite-model}
A \emph{finite-state model} uses finite target sets $\mathcal I$
and $\mathcal J$, nonnegative vertex weights $(\alpha_i)$ and
$(\beta_j)$, and nonnegative kernels given by matrices. The weights are called
\emph{activities}. Its \emph{partition function} is the unnormalized
sum over all assignments:
\begin{equation}\label{eq:finite-model}
 Z=\sum_{x\in\mathcal I^A,\ y\in\mathcal J^B}
 \prod_{u\in A}\alpha_{x_u}\prod_{v\in B}\beta_{y_v}
 \prod_{uv\in E}W_{uv}(x_u,y_v).
\end{equation}
When $Z>0$, dividing each assignment's weight by $Z$ gives a
probability measure; expectations in that measure are denoted by
$\EE_W$ when all kernels equal $W$.
Normalizing the activities
multiplies every homomorphism integral by a common factor, which
cancels in \eqref{eq:holder}. Zero activities and zero kernel entries
are obtained by continuity from strictly positive finite models.

\paragraph{Symmetric kernels.}
A \emph{graphon} is a symmetric measurable kernel
$W:[0,1]^2\to[0,1]$. For a symmetric kernel on one probability
space, $t_H^{\mathrm{sym}}(W)$ denotes the usual graph density:
every vertex, in either part, is assigned a variable in that space.
For connected bipartite graphs, testing weak norming on symmetric
kernels gives the same class as the bigraph formulation above.
Approximating kernels by \emph{finite-step kernels}, constant on
the rectangles of finite measurable partitions, reduces the
question to weighted finite
probability spaces, represented by interval partitions.
Here is the reduction. Write $H^{\mathsf{op}}$ for $H$ with its two
parts exchanged. Given a kernel $W:\Omega\times\Lambda\to\RR$,
its transpose is $W^{\mathsf T}(y,x)=W(x,y)$. Put $W$ and
$W^{\mathsf T}$ in the two off-diagonal blocks of a
symmetric kernel $B_W$ on the equally weighted disjoint union
$\Omega\sqcup\Lambda$, with zeros in the diagonal blocks. Connectedness
gives, with $n=|V(H)|$,
\[
 t_H^{\mathrm{sym}}(|B_W|)
 =2^{-n}\bigl(t_H(|W|)+t_{H^{\mathsf{op}}}(|W|)\bigr).
\]
If the two terms on the right agree for every nonnegative kernel,
the symmetric triangle inequality immediately gives the bigraph one.
Otherwise choose a nonnegative kernel $Z$ with
$t_H(Z)>t_{H^{\mathsf{op}}}(Z)$, transposing a witness and exchanging
its probability spaces if necessary. For kernels $U,Z$ on possibly
different pairs of spaces, their tensor product is
\[
 (U\otimes Z)((x,x'),(y,y'))=U(x,y)Z(x',y'),
\]
on the product probability spaces; $Z^{\otimes r}$ is its $r$-fold
tensor power. Apply the symmetric triangle
inequality to the embeddings of $U\otimes Z^{\otimes r}$ and
$V\otimes Z^{\otimes r}$. Divide by
$2^{-n/|E(H)|}t_H(Z)^{r/|E(H)|}$ and let $r\to\infty$.
Multiplicativity of homomorphism densities makes the opposite
orientation vanish, leaving the bigraph triangle inequality.
Absolute homogeneity is immediate. For positivity, rescale a
nonzero nonnegative kernel $W$ so that $W\le1$. With
$a=|A|$ and $b=|B|$, two applications of Jensen's inequality give
\[
 t_H(W)\ge t_{K_{a,b}}(W)\ge\left(\int W\right)^{ab}>0.
\]
The converse follows by restricting the bigraph norm to symmetric
kernels. This identifies the weak-norming notion used in the
step-Sidorenko characterization \cite{DGRR} with the one used here.

\begin{definition}\label{def:step-sidorenko}
For a finite measurable partition $\mathcal P$ of $[0,1]$ into
sets of positive measure, let $W_{\mathcal P}$ be the graphon
whose value on $P\times Q$ is the average of $W$ there.
The bigraph $H$ has the \emph{step Sidorenko property} if
$t_H^{\mathrm{sym}}(W_{\mathcal P})\le t_H^{\mathrm{sym}}(W)$
for every graphon $W$ and every such partition $\mathcal P$.
\end{definition}
Weak norming implies this inequality directly. The kernel
$W_{\mathcal P}$ is an $L^1$ limit of finite averages of
$W(\phi(x),\psi(y))$, where $\phi,\psi$ independently range over
measure-preserving bijections within the partition classes.
Each such relabeling preserves the graph norm, so the triangle
inequality bounds the norm of every average by $\|W\|_{r(H)}$.
Continuity of homomorphism densities on uniformly bounded kernels
gives the same bound in the limit. The converse for connected
graphs is proved in \cite[Theorem 3.25]{DGRR}.

\subsection{One fold is one Cauchy--Schwarz inequality}\label{sec:fold-cs}
Here is the analytic meaning of the copying operation in
Figure~\ref{fig:c6-percolation}. Give the edges a coloring
$c:E(H)\to\{1,\ldots,r\}$ and choose a nonnegative kernel $W_i$ for
each color. Write $t_H(c)$ for the integral in which edge $e$
carries $W_{c(e)}$.
A coloring is \emph{monochromatic} if all edges have the same color.
A \emph{star coloring} assigns the same color to all edges at each
vertex of one specified part.

\begin{definition}\label{def:fold-stable}
An edge coloring $c$ is \emph{fold-stable} if, for every oriented
fold $t$, the colored bigraphs $(H,c)$ and $(H,c\circ t)$ are
isomorphic. Here a colored isomorphism preserves the parts and
the edge colors. Thus stability allows a relabeling of vertices;
the stronger identity $c\circ t=c$ allows none.
\end{definition}

Let $f$ exchange the open sides $L,R$ and fix $Z$, and let
$t_L,t_R$ be its two oriented folds. Keep the variables at $Z$
fixed and integrate over $L$ and $R$ separately. This gives
nonnegative functions $\Phi_L,\Phi_R$ of the variables at $Z$.
If $K_Z$ is the product of the kernels on edges with both endpoints
in $Z$, then
\[
 t_H(c)=\int K_Z\,\Phi_L\Phi_R.
\]
Apply Cauchy--Schwarz with measure $K_Z$ times the product measure
on the variables at $Z$. Since $f$ preserves the parts, the two
sides use the same product measures. Copying the decoration on
$L$ to $R$ therefore gives $\int K_Z\Phi_L^2$, and copying in the
other direction gives $\int K_Z\Phi_R^2$. Thus
\begin{equation}\label{eq:fold-cs}
 t_H(c)\le
 \bigl(t_H(c\circ t_L)\,t_H(c\circ t_R)\bigr)^{1/2}.
\end{equation}
The action on colors is exactly the inverse-image action on marked
sets: an edge has color $i$ after the fold precisely when its image
had color $i$ before the fold.

For the sequence on $C_6$, the retained open sides are
$\{0,5\}$, then $\{1,2\}$, then $\{0,1\}$.
Their fixed vertex pairs are $\{1,4\}$, $\{0,3\}$, and $\{2,5\}$.
Starting with edge $01$, copying these sides marks
$\{01,12\}$, then $\{01,12,45,50\}$, then all six edges.
Equation~\eqref{eq:fold-cs} explains each step of this process.

A single chosen branch of these inequalities does not yet prove
decorated H\"older: the other factors must also be accounted for.
Conlon--Lee's iteration keeps the full Cauchy--Schwarz tree, repeats
a percolating sequence, and makes the total weight of monochromatic
branches tend to one \cite[Section 3]{CL}. Here the tree records
both factors on the right of each application of
\eqref{eq:fold-cs}; each branch receives one half of its parent's
weight. This is the known implication from cut-percolation to
weak norming.

\section{Spectral classification}\label{sec:structure}
We prove the difficult implication in Theorem~\ref{thm:classification}:
transitivity on the two vertex parts gives a reflection representation.
The proof has two stages. First, the lowest nonconstant Laplacian
eigenspace turns the fold group into a geometric reflection group.
Second, we recover the vertices that this representation identifies.
They form a smaller tensor factor to which we apply induction.

\subsection{Atomic folds on the Fiedler eigenspace}\label{sec:spectral-setup}
Let $\Gamma=\Fold(H)$. The \emph{combinatorial Laplacian} is the
symmetric matrix $\mathsf L=\mathsf D-\mathsf A$, where $\mathsf D$ is diagonal with
$\mathsf D_{vv}=\deg_H(v)$ and $\mathsf A_{uv}$ is one for an edge
and zero otherwise. Equivalently, for a real function $\phi$ on vertices,
\begin{equation}\label{eq:laplacian}
 (\mathsf L\phi)(v)=\sum_{w\in N_H(v)}(\phi(v)-\phi(w)).
\end{equation}
It commutes with every graph automorphism. An eigenvalue $\theta$
has eigenspace $\ker(\mathsf L-\theta I)$, the functions satisfying
$\mathsf L\phi=\theta\phi$; $\spec(\mathsf L)$ denotes the set of
these eigenvalues, and $I$ is the identity matrix.
Let $\lambda>0$ be the smallest positive eigenvalue and
$\mathcal E=\ker(\mathsf L-\lambda I)$ its \emph{Fiedler eigenspace}
\cite{Fiedler}.
Let $P$ be the orthogonal projection onto $\mathcal E$: it is the
identity on $\mathcal E$ and zero on its orthogonal complement.
Define the
\emph{spectral vertex map}
\begin{equation}\label{eq:spectral-map}
 p:V(H)\longrightarrow\mathcal E,\qquad p(v)=P\mathbf e_v.
\end{equation}
Equivalently, choose an orthonormal eigenbasis of $\mathcal E$
and use its values at $v$ as the coordinates of $p(v)$.
The permutation action of $\Gamma$ on $\RR^{V(H)}$ restricts to
an \emph{orthogonal representation} $\rho:\Gamma\to O(\mathcal E)$:
it assigns each group element a linear isometry, compatibly with
composition. Here $O(\mathcal E)$ is the group of linear isometries
of $\mathcal E$, and $p(gv)=\rho(g)p(v)$.

A function is \emph{$f$-odd} if $\phi(fv)=-\phi(v)$.
For $C\subseteq V(H)$, the \emph{Dirichlet Laplacian} on $C$ is
the principal submatrix $\mathsf L_{C,C}$, obtained by retaining
the rows and columns in $C$; it is the Laplacian quadratic form
restricted to functions zero outside $C$.
The \emph{Rayleigh quotient} of a nonzero function is
$\langle\phi,\mathsf L\phi\rangle/\langle\phi,\phi\rangle$.
Connectedness gives its variational characterization
\begin{equation}\label{eq:rayleigh}
 \lambda=\min_{\substack{\phi\ne0\\\sum_v\phi(v)=0}}
 \frac{\langle\phi,\mathsf L\phi\rangle}{\langle\phi,\phi\rangle}.
\end{equation}
The sum condition says that $\phi$ has \emph{mean zero}.

On one moved component of an atom, Perron--Frobenius gives a
positive lowest Dirichlet eigenvector unique up to scale.
It will supply the one-dimensional normal direction of a reflection.
Using the lowest nonconstant eigenvalue of the whole graph ensures
that no other odd direction can appear.

\begin{lemma}[An atomic fold acts as a reflection or the identity]\label{lem:atomic}
For each atomic fold involution $f$, either $\rho(f)=1$ or $\rho(f)$ is an orthogonal reflection. In the latter case, with reflecting hyperplane $M_f\subset\mathcal E$,
\[
 p^{-1}(M_f)=\Fix(f).
\]
Moreover no graph edge crosses $M_f$: its endpoints lie in a common closed halfspace.
\end{lemma}
\begin{proof}
Let $C,C'$ be the two nonfixed components, exchanged by $f$. An $f$-odd function on $V(H)$ is determined by its restriction $u$ to $C$: it is $-u\circ f$ on $C'$ and zero on $\Fix(f)$. Under this identification the Laplacian on odd functions is exactly the principal Dirichlet matrix $\mathsf L_{C,C}$. At a fixed vertex the contributions from $C$ and $C'$ cancel in pairs, so every Dirichlet eigenvector gives an actual odd Laplacian eigenvector on $H$.

Since $H[C]$ is connected, the least eigenvalue $\mu$ of
$\mathsf L_{C,C}$ is simple, meaning its eigenspace is
one-dimensional, and has a strictly positive eigenvector.
Indeed, for large $c$ the matrix $cI-\mathsf L_{C,C}$ is nonnegative
and irreducible: its nonzero off-diagonal entries connect $C$.
Perron--Frobenius says that its largest eigenvalue is simple with
a positive eigenvector. Its odd extension has mean zero, so
\eqref{eq:rayleigh} gives $\mu\ge\lambda$.

If $f$ acts nontrivially on $\mathcal E$, its $-1$ eigenspace there is nonzero, and hence $\lambda$ occurs in the Dirichlet spectrum. Then $\lambda\ge\mu$, so $\lambda=\mu$ and this odd eigenspace is one-dimensional. Thus $\rho(f)$ is a reflection.

Choose its odd normal vector $\psi\in\mathcal E$, positive on $C$, negative on $C'$ and zero on $\Fix(f)$. Since $\langle p(v),\psi\rangle=\psi(v)$, the inverse image of its orthogonal hyperplane is exactly $\Fix(f)$. No edge joins $C$ to $C'$, proving the last assertion.
\end{proof}

\subsection{The reflection quotient}\label{sec:reflection-quotient}
The preceding lemma controls each atom separately. We next need
control of \emph{every} mirror of the resulting reflection group:
two image endpoints must share a chamber. For this purpose it
matters that the atomic folds are closed under conjugation.

\begin{definition}\label{def:spectral-quotient}
The \emph{spectral quotient} $R$ identifies vertices within each
specified part when their images under $p$ agree. Two quotient
vertices are adjacent if some original edge joins their classes;
repeated edges are identified.
The \emph{vertex fiber} over $x$ is its preimage in the appropriate
part of $H$. The \emph{edge fiber} over $xy\in E(R)$ is the set
of original edges with endpoints in those two vertex fibers.
\end{definition}
Write $T(W)$ for the set of all orthogonal reflections in a finite
real reflection group $W\le O(U)$. A subset $T_0$ is
\emph{conjugacy-invariant} if $wT_0w^{-1}=T_0$ for every $w\in W$.
We use the following standard fact to control all mirrors.

\begin{lemma}\label{lem:all-reflections}
If a conjugacy-invariant subset $T_0\subseteq T(W)$ generates $W$,
then $T_0=T(W)$.
\end{lemma}
\begin{proof}
The \emph{Coxeter diagram} of $(W,S)$ has vertices
$S$ and an edge labeled $m_{st}$ when the order of $st$ is
$m_{st}\ge3$. Reflection conjugacy classes correspond to the
components remaining after the even-labeled edges are removed.
The \emph{abelianization}, the quotient obtained by requiring all
group elements to commute, is a product of two-element groups
with one independent generator for each such component.
A reflection maps to the generator of its class, so a generating
set must meet every class. Conjugacy invariance then gives all
reflections. See the proofs of Lemmas 3.6 and 3.7 of
Brady--McCammond--M\"uhlherr--Neumann~\cite{BMMN}, pp.\ 7--8.
These facts apply to the essential space defined in
Section~\ref{sec:reflection-bigraphs}; a common fixed subspace
can be omitted.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
  \foreach \j in {0,...,5}
    \coordinate (u\j) at ({60*\j}:1.12);
  \foreach \j in {0,...,5}{
    \pgfmathtruncatemacro{\nextj}{mod(\j+1,6)}
    \draw[fold edge] (u\j)--(u\nextj);
  }
  \draw[marked edge] (u0)--(u1);
  \foreach \j in {0,...,5}{
    \ifodd\j \node[part B] at (u\j) {};
    \else \node[part A] at (u\j) {};\fi
    \node[font=\small] at ({60*\j}:1.35) {$\j$};
  }
  \node[diagram label] at (0,-2.7) {$H=C_6$};
\end{scope}
\draw[diagram arrow] (1.95,0)--(3.5,0);
\node[diagram label] at (2.725,.32) {Fiedler map $p$};
\begin{scope}[shift={(6,0)}]
  \fill[foldgreen!11] (0,0)--(0:2.12) arc[start angle=0,end angle=60,radius=2.12]--cycle;
  \foreach \angle in {0,60,120}
    \draw[mirror] (\angle:2.3)--({180+\angle}:2.3);
  \draw[draw=foldgreen!80,line width=.9pt] (0,0)--(0:2.25);
  \draw[draw=foldgreen!80,line width=.9pt] (0,0)--(60:2.25);
  \foreach \j in {0,...,5}
    \coordinate (p\j) at ({60*\j}:1.5);
  \foreach \j in {0,...,5}{
    \pgfmathtruncatemacro{\nextj}{mod(\j+1,6)}
    \draw[fold edge] (p\j)--(p\nextj);
  }
  \draw[marked edge] (p0)--(p1);
  \foreach \j in {0,...,5}{
    \ifodd\j \node[part B] at (p\j) {};
    \else \node[part A] at (p\j) {};\fi
  }
  \node[font=\small,anchor=north west] at (p0) {$x=p(0)$};
  \node[font=\small,anchor=south,fill=white,inner sep=1.5pt]
    at (.75,1.38) {$y=p(1)$};
  \foreach \j in {2,...,5}
    \node[font=\scriptsize,fill=white,inner sep=1pt]
      at ({60*\j}:1.78) {$p(\j)$};
  \fill[foldgray] (0,0) circle[radius=1.2pt];
  \node[font=\scriptsize,anchor=north west] at (.03,-.04) {$\mathbf0$};
  \node[font=\small,text=foldgreen] at (30:1.86) {$\overline C$};
  \node[font=\scriptsize,text=foldgreen,anchor=south west]
    at (2.28,.08) {$s_1$};
  \node[font=\scriptsize,text=foldgreen,anchor=west] at (1.18,1.98) {$s_2$};
  \node[diagram label] at (0,-2.7) {$W=\Sym(3)$};
\end{scope}
\end{tikzpicture}
\caption{The spectral vertex map $p$ from \eqref{eq:spectral-map}
for $C_6$, up to scale. Its two vertex parts
form two three-point orbits of the type-$A_2$ reflection group.
The three fold mirrors pass through pairs of opposite vertices.
The marked edge has endpoints $x,y$ in the closed fundamental
chamber $\overline C$; every other edge lies in a translate of this
chamber. Here $s_1,s_2$ are its wall reflections, as in
Section~\ref{sec:reflection-bigraphs}. No edge crosses a mirror.}
\label{fig:reflection-chambers}
\end{figure}

\Needspace{10\baselineskip}
\begin{theorem}[Spectral reflection quotient]\label{thm:quotient}
Suppose $\Gamma$ acts transitively on each of $A$ and $B$, and
let $R$ be the spectral quotient of Definition~\ref{def:spectral-quotient}.
Then:
\begin{enumerate}
\item $W=\rho(\Gamma)$ is a finite real reflection group, allowing the trivial group.
\item $R$ is a connected reflection bigraph for $W$. More precisely, after choosing a suitable fundamental chamber and corresponding simple system $S$, there are $I,J\subseteq S$ with $I\cup J=S$ such that
\[
 R\cong \mathcal R(W;I,J).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
Atomic folds generate $\Gamma$, so Lemma~\ref{lem:atomic} shows that their nontrivial images generate $W$ by reflections. Their image set $T_0$ is invariant under conjugation by $W$, because atomic folds are invariant under conjugation by $\Gamma$ and $\rho$ is onto $W$. Lemma~\ref{lem:all-reflections} gives $T_0=T(W)$.
Consequently every reflecting hyperplane of $W$ is the image of an atomic fold as in Lemma~\ref{lem:atomic}, and no edge of $H$ crosses any of them.

Fix an edge $ab$ with $a\in A,b\in B$, and write $x=p(a),y=p(b)$. The points $x,y$ belong to a common closed fundamental chamber: for each reflection hyperplane their signed coordinates have nonnegative product. Any point $tx+(1-t)y$, $0<t<1$, has the same nonzero signs as either endpoint and lies on a hyperplane only when both endpoints do; every closed chamber containing that combination therefore contains both endpoints. The fixed ambient subspace, if present, can be factored off when making this choice.

Let $S$ be the simple system of this chamber, and let $I,J$ index its walls containing $x,y$, respectively. The standard stabilizer theorem for a finite reflection group (Humphreys~\cite{Humphreys}, Theorem 1.12(a)--(d), pp.\ 22--23) gives
\[
 \Stab_W(x)=W_I,\qquad \Stab_W(y)=W_J.
\]
Transitivity on each of $A,B$ implies that the two parts of $R$ are exactly
the two $W$-orbits of $x,y$, represented by $W/W_I$ and $W/W_J$.

Every image edge has its endpoints in some common closed chamber.
Move that chamber to the chosen one by an element of $W$. The resulting
endpoints must be $x,y$, since a $W$-orbit meets a closed fundamental
chamber in exactly one point. Thus the edges of $R$ are exactly the orbit
of $(x,y)$, namely the pairs $(wW_I,wW_J)$ for $w\in W$.
The quotient is connected because it is the image of the connected
graph $H$ under the quotient homomorphism. Thus $I\cup J=S$, and
this is the reflection bigraph of Definition~\ref{def:reflection};
original edge transitivity was not assumed. Keeping the two
parts distinguished handles the possibility that the same point occurs
in both orbit sets.
\end{proof}

An \emph{atomic lift} of a reflection in $W$ is an atomic fold
whose image under $\rho$ is that reflection. The proof above shows
that every reflection has an atomic lift. The following additional
fiber symmetry is useful, although the tensor splitting below does
not require it.

\begin{remark}[Symmetry within vertex fibers]\label{rem:kernel-fibers}
The \emph{representation kernel}
$K=\ker\rho=\{g\in\Gamma:\rho(g)=1\}$ consists of the group
elements acting trivially on $\mathcal E$. Under the hypotheses
of Theorem~\ref{thm:quotient}, it is transitive on every vertex fiber.
Indeed, take $v,v'$ in the same part with $p(v)=p(v')$ and choose
$g\in\Gamma$ with $gv=v'$. Then $\rho(g)$ belongs to the parabolic
subgroup $\Stab_W(p(v))$, generated by reflections fixing $p(v)$.
By Lemma~\ref{lem:atomic}, each atomic lift of such a reflection
fixes every vertex above $p(v)$ pointwise. A product $h$ of these
lifts therefore fixes $v$ and satisfies $\rho(h)=\rho(g)$.
Thus $gh^{-1}\in K$ sends $v$ to $v'$.
\end{remark}

\subsection{Exact tensor splitting}\label{sec:tensor-splitting}
The quotient need not distinguish all vertices of $H$. Knowing the
quotient and the sizes of the fibers from
Definition~\ref{def:spectral-quotient} would not determine $H$:
we must also recover the incidence pattern inside each edge fiber.

We do this with one common folding word. It moves all image points
into a chosen chamber and identifies each original vertex fiber
bijectively with one of the two vertex fibers above a chosen edge,
called the \emph{base fibers}. The same word identifies
each whole edge fiber with the base edge fiber. This compatibility
is what gives an exact tensor product.

\begin{theorem}[The spectral quotient splits as a tensor factor]\label{thm:tensor}
Under the hypotheses of Theorem~\ref{thm:quotient}, there is a connected bigraph $F$ such that
\[
 H\cong R\otimes F,
\]
where $\otimes$ is the tensor product of Definition~\ref{def:tensor}.
The graph $F$ is the subgraph of $H$ induced by the two vertex fibers
above any quotient edge whose image points lie in a chosen closed
fundamental chamber. We call $F$ the \emph{residual factor}.
\end{theorem}
\begin{proof}
Retain the base edge and closed fundamental chamber $\overline C$ chosen in Theorem~\ref{thm:quotient}. Put $A_0=p^{-1}(x)\cap A$ and $B_0=p^{-1}(y)\cap B$ for its two vertex fibers. For a simple reflection $s$, let $T_s$ be the geometric fold that fixes the closed halfspace containing $\overline C$ and reflects the other halfspace.
There is a finite sequence $T_{s_m}\cdots T_{s_1}$ taking every point
of $p(V(H))$ into $\overline C$. Choose $c$ in the interior of the
essential chamber. If a current point lies outside $\overline C$,
choose a simple wall for which its coordinate is negative and fold
toward the chamber. The scalar product with $c$ strictly increases
for every moved point and stays unchanged for the others.
Each point remains in its finite $W$-orbit, so it can move only
finitely many times. Each step moves at least one current point;
the procedure therefore terminates with every point in
$\overline C$.

For each selected $s_i$ choose an atomic lift $f_i$ and orient its graph fold $t_i$ toward the positive halfspace. Lemma~\ref{lem:atomic} gives $p\circ t_i=T_{s_i}\circ p$. Define
\[
 q=t_m\cdots t_1:H\longrightarrow H.
\]
Each $t_i$ is a graph endomorphism, so $q$ is one as well.
Every $W$-orbit meets $\overline C$ in exactly one point (Humphreys~\cite{Humphreys}, Theorem 1.12). Consequently $q$ maps each left vertex fiber bijectively onto the base left fiber $A_0$ and each right vertex fiber bijectively onto the base right fiber $B_0$. The asserted bijectivity holds at each step: on a whole vertex fiber, $t_i$ is either the identity or the restriction of the automorphism $f_i$. For a fiber lying on the wall, $f_i$ fixes it pointwise by Lemma~\ref{lem:atomic}.

More strongly, on each whole edge fiber, $t_i$ is either the identity or the restriction of the same full automorphism $f_i$ at both endpoints. Indeed, the two image endpoints never have opposite nonzero signs with respect to the wall. If one lies on the wall, $f_i$ fixes its entire vertex fiber pointwise. Thus each $t_i$, and hence $q$, maps any complete edge fiber bijectively onto the corresponding image edge fiber. After all steps this image is the base edge fiber.

Let $F=H[A_0\cup B_0]$. The map $q$ fixes every vertex of $F$ because its image point already lies in $\overline C$, so $q$ is a \emph{retraction} onto $F$: a homomorphism to $F$
that is the identity on $F$. In particular $F$ is connected as the image of connected $H$.

For a quotient vertex $v$, let $V_v$ be its vertex fiber. The map
\[
 u\longmapsto (p(u),q(u))
\]
(with the part label included in the first coordinate) is a bijection from $V(H)$ onto the appropriate part-respecting Cartesian product of vertex sets, since $q|_{V_v}$ is a bijection onto $A_0$ or $B_0$. For every quotient edge $vw$, its restriction maps the entire edge fiber bijectively onto $E(F)$ using exactly those endpoint bijections. Hence adjacency in $H$ is equivalent to adjacency in both coordinates, proving $H\cong R\otimes F$.
\end{proof}

\begin{example}\label{ex:complete-bigraph}
The residual factor can be nontrivial even for a complete bigraph.
Let $H=K_{a,b}$ with $1\le a<b$. Its Fiedler eigenvalue is $a$,
and its Fiedler eigenspace consists of functions supported on the
$b$-vertex part with sum zero. All vertices of the $a$-vertex part
therefore have image zero, while the other images form a regular
simplex, with all pairwise distances equal. The spectral quotient is $K_{1,b}$ and the residual factor
is $K_{a,1}$, giving $K_{a,b}=K_{1,b}\otimes K_{a,1}$. Permutations
of twins in the $a$-vertex part are invisible on the first Fiedler
eigenspace and are recovered by induction on the residual factor.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
  \fill[foldblue!8] (0,0) ellipse[x radius=.3,y radius=.86];
  \coordinate (a0) at (0,.55);
  \coordinate (a1) at (0,-.55);
  \foreach \j in {0,1,2}
    \coordinate (b\j) at (1.75,{.9-.9*\j});
  \foreach \i in {0,1}
    \foreach \j in {0,1,2}
      \draw[fold edge] (a\i)--(b\j);
  \foreach \i in {0,1}
    \draw[marked edge] (a\i)--(b0);
  \foreach \i in {0,1}{
    \node[part A] at (a\i) {};
    \node[font=\small,anchor=east] at (-.12,{.55-1.1*\i}) {$a_{\i}$};
  }
  \foreach \j in {0,1,2}{
    \node[part B] at (b\j) {};
    \node[font=\small,anchor=west] at (1.85,{.9-.9*\j}) {$b_{\j}$};
  }
  \node[diagram label] at (.85,-1.65) {$H=K_{2,3}$};
\end{scope}
\node[font=\Large] at (2.85,0) {$=$};
\begin{scope}[shift={(3.7,0)}]
  \coordinate (r) at (0,0);
  \foreach \j in {0,1,2}{
    \coordinate (rb\j) at (1.75,{.9-.9*\j});
    \draw[fold edge] (r)--(rb\j);
  }
  \draw[marked edge] (r)--(rb0);
  \node[part A] at (r) {};
  \node[font=\small,anchor=north east] at (-.05,-.05) {$\mathbf0$};
  \foreach \j in {0,1,2}{
    \node[part B] at (rb\j) {};
    \node[font=\small,anchor=west] at (1.85,{.9-.9*\j}) {$p(b_{\j})$};
  }
  \node[diagram label] at (.85,-1.65) {$R=K_{1,3}$};
\end{scope}
\node[font=\Large] at (6.85,0) {$\otimes$};
\begin{scope}[shift={(7.7,0)}]
  \coordinate (fa0) at (0,.55);
  \coordinate (fa1) at (0,-.55);
  \coordinate (fb) at (1.75,0);
  \foreach \i in {0,1}{
    \draw[marked edge] (fa\i)--(fb);
    \node[part A] at (fa\i) {};
    \node[font=\small,anchor=east] at (-.12,{.55-1.1*\i}) {$a_{\i}$};
  }
  \node[part B] at (fb) {};
  \node[font=\small,anchor=west] at (1.85,0) {$b_0$};
  \node[diagram label] at (.85,-1.65) {$F=K_{2,1}$};
\end{scope}
\end{tikzpicture}
\caption{A spectral quotient can lose a whole tensor factor.
For $K_{2,3}$, the Fiedler map identifies $a_0,a_1$ and keeps
the three right vertices distinct, giving $R=K_{1,3}$.
The colored edges above the selected quotient edge form the
entire residual graph $F=K_{2,1}$. Each other quotient edge has
the same edge fiber. The tensor splitting proves that these
copies have compatible endpoint identifications in general;
see Definition~\ref{def:spectral-quotient} and
Theorem~\ref{thm:tensor}.}
\label{fig:tensor-fibers}
\end{figure}

\begin{example}[Fibers need not be twin classes]\label{ex:non-twin-fibers}
The \emph{bipartite adjacency matrix} $M$ has rows indexed by the left
part and columns by the right part, with entry one exactly at an
edge. Its singular values are the square roots of the eigenvalues
of $M^{\mathsf T}M$. A matrix tensor product has entries equal to
the products of the entries at the corresponding coordinate pairs.
Take $H=C_{10}\otimes C_6$. The bipartite adjacency matrices of
$C_{10}$ and $C_6$ have largest singular value $2$ and
second singular values $2\cos(\pi/5)$ and $1$, respectively.
Since the bipartite adjacency matrix of $H$ is their tensor
product and $H$ is $4$-regular, meaning every vertex has degree four, its Fiedler
eigenvalue is
$4-4\cos(\pi/5)$. The corresponding functions depend only on
the $C_{10}$ coordinate. Thus its spectral quotient is $C_{10}$
and its residual factor is $C_6$. A vertex fiber contains three
vertices with different neighborhoods.
\end{example}

To continue by induction, we must show that $F$ still has
fold-group transitivity. Atoms \emph{invisible} on the Fiedler eigenspace, with $\rho(f)=1$,
restrict to folds inside its edge fibers. \emph{Visible} atoms, with $\rho(f)\ne1$, require a
different argument: their action on the $F$ coordinate consists
only of permutations of twins. The next lemma gives this argument.

\begin{lemma}[Fiber automorphisms with one fixed fiber]\label{lem:twins}
Let $R,F$ be connected bigraphs. Suppose an automorphism of $R\otimes F$ induces an automorphism $\alpha$ on the $R$ coordinate, so that it has the form
\[
 (v,x)\longmapsto (\alpha v,\tau_v x),
\]
where $\tau_v$ is a permutation of the appropriate part of $F$. If $\tau_{v_0}$ is the identity for at least one quotient vertex $v_0$, then every $\tau_v$ permutes vertices only within their twin classes in $F$.
\end{lemma}
\begin{proof}
For each edge $vw\in E(R)$, the pair $(\tau_v,\tau_w)$ is a part-preserving automorphism of $F$, because it bijects the full edge fiber over $vw$ onto the full edge fiber over $\alpha(vw)$. A permutation $\tau$ of one part of $F$ extends to an automorphism fixing the other part pointwise if and only if it preserves every twin class.
Call a permutation preserving each twin class a \emph{twin permutation}.
Thus if $\tau_v$ is a twin permutation, compose $(\tau_v,\tau_w)$ with $(\tau_v^{-1},1)$ to deduce that $\tau_w$ is a twin permutation too. Starting from $v_0$ and following paths in connected $R$ proves the assertion.
\end{proof}

\begin{theorem}[Fold transitivity passes to the residual tensor factor]\label{thm:inherit}
If $\Fold(H)$ is transitive on each part, then $\Fold(F)$ is transitive
on each part for the factor $F$ in Theorem~\ref{thm:tensor}.
\end{theorem}
\begin{proof}
Work in the tensor coordinates supplied by Theorem~\ref{thm:tensor}.
We show that every atomic fold of $H$ preserves the $\Fold(F)$-orbit of
the $F$-coordinate of each vertex and each edge of $H$.
Let $f$ be such an atomic fold.
If $\rho(f)=1$, then $f$ preserves every vertex fiber and every edge
fiber individually. On the subgraph formed by any edge fiber it is
either the identity or a fold involution: intersect its fixed set
and its two exchanged open sides with that edge fiber.
The intersections still have no edge between the open sides and
are exchanged by the restricted involution. Transporting this
restriction by the fiber isomorphism to $F$ gives the identity
or a fold involution of $F$. Thus it preserves the claimed vertex
and edge orbits. Every vertex lies in an incident edge fiber because
$H$ has no isolated vertices.

If $\rho(f)\ne1$, its image is a reflection $\alpha$ on $R$.
It has the form $f(v,x)=(\alpha v,\tau_vx)$.
Since $H$ is connected and $f$ is a nonidentity fold,
$\Fix(f)$ is nonempty: otherwise the sole component of
$H-\Fix(f)$ would be preserved setwise.
Choose a vertex of $H$ fixed by $f$, and let $v_0$ be its quotient
vertex. Its spectral image lies on the reflecting hyperplane.
Lemma~\ref{lem:atomic} says that $f$ fixes \emph{the entire fiber}
over $v_0$ pointwise, so $\tau_{v_0}=1$.

Lemma~\ref{lem:twins} now implies that every $\tau_v$ is a twin permutation of $F$. A transposition of twins is a fold involution: after its fixed vertices are removed, the two moved vertices are separate components. Hence all twin permutations belong to $\Fold(F)$. For any quotient edge $vw$, the pair $(\tau_v,\tau_w)$ is therefore an element of $\Fold(F)$, proving the edge-orbit assertion also in the visible case.

Atomic folds generate $\Fold(H)$. If $\Fold(F)$ had more than one vertex
orbit in a part, the corresponding $F$-coordinate classes of vertices of
$H$ would be invariant under $\Fold(H)$, contradicting transitivity in
that part. The same argument also shows that edge transitivity descends
whenever it is assumed.
\end{proof}

\subsection{Completion of the classification}
The quotient and the residual factor now have the same symmetry
property with which we started, and the quotient is reflection.
We finish by checking that the residual factor is strictly smaller.
We also recall the geometric proof of the known reverse implication,
so that all four equivalences can be followed directly.

\begin{lemma}[Reflection bigraphs cut-percolate]\label{lem:reflection-percolates}
Every reflection bigraph is cut-percolating.
\end{lemma}
\begin{proof}
We recall a geometric proof of the result of Conlon--Lee~\cite{CL};
an algebraic proof on Coxeter coset spaces is given in
\cite[Section 3.1]{BCL}. Choose a fundamental closed chamber $\overline C$
for $W$, and points $x,y$ in its faces whose stabilizers are exactly
$W_I,W_J$. Embed the two parts as the distinguished orbits $Wx,Wy$.
Every edge has endpoints in some $w\overline C$, so no edge has endpoints
on opposite strict sides of a reflection hyperplane. A reflection fixes
exactly the vertices on its hyperplane; its positive and negative vertex
sets are exchanged unions of components. If the reflection acts
nontrivially on the graph, it therefore gives a genuine fold.
Repeatedly fold across simple walls toward $\overline C$. The finite-orbit
argument in Theorem~\ref{thm:tensor} gives a common finite word
taking every vertex into $\overline C$. The unique orbit representatives
there are $x$ and $y$, so the word sends every edge to the base edge $xy$.
Reverse the word and take inverse images to obtain cut-percolation.
\end{proof}

The following elementary implications will be useful
\cite[Section 1]{Coregliano}.
Every oriented fold maps an edge either to itself or to its image under
the underlying fold involution. It therefore preserves each
$\Fold(H)$-edge orbit. If its compositions send all edges to one edge,
there can be only one such orbit. Thus cut-percolation implies
fold-group edge transitivity. Edge transitivity in turn implies
transitivity on each vertex part, since every vertex is incident
with an edge.

\begin{lemma}[Part transitivity forces a reflection representation]
\label{lem:transitive-reflection}
Let $H$ be a finite connected simple bigraph with at least one edge.
If $\Fold(H)$ is transitive on each vertex part, then $H$ is a
reflection bigraph. Consequently $H$ cut-percolates and $\Fold(H)$
is edge-transitive.
\end{lemma}
\begin{proof}
Induct on $|E(H)|$ to obtain the reflection representation.
The single-edge graph is reflection, using the trivial Coxeter group.
For $|E(H)|>1$, Theorems~\ref{thm:quotient}--\ref{thm:inherit} give $H\cong R\otimes F$, with $R$ reflection and $F$ connected and fold-group transitive on each part. We verify that $|E(R)|\ge2$, making $|E(F)|<|E(H)|$.

Transitivity on each part makes $H$ biregular, of degrees $r,s$ on the two parts. If $R$ had only one edge, every function in the Fiedler eigenspace would be constant on each part. The only Laplacian eigenvalues on that two-dimensional space are $0$ and $r+s$, so $\lambda=r+s$. But at least one part has two vertices $u,v$. They have the same degree $d\in\{r,s\}$ and are nonadjacent. The mean-zero test function $\mathbf e_u-\mathbf e_v$ has Rayleigh quotient $d$, whence $\lambda\le d<r+s$, a contradiction.

Thus the induction hypothesis makes $F$ reflection. The part-respecting tensor product of reflection bigraphs is reflection, realized by the direct product of their finite Coxeter systems. Therefore $H$ is reflection.
Lemma~\ref{lem:reflection-percolates} gives cut-percolation, and the
elementary orbit argument above gives fold-group edge transitivity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
The known implications form the chain
\textup{(iii)}$\Rightarrow$\textup{(iv)}$\Rightarrow$\textup{(ii)}
$\Rightarrow$\textup{(i)}: the first is
Lemma~\ref{lem:reflection-percolates}, and the other two are the
elementary implications just recalled.
Lemma~\ref{lem:transitive-reflection} proves
\textup{(i)}$\Rightarrow$\textup{(iii)}, closing the cycle.
\end{proof}

\begin{corollary}[A binary star obstruction]\label{cor:star-obstruction}
If a finite connected simple bigraph $H$ with an edge is not
cut-percolating, it has a nonconstant two-color edge coloring $c$ such that
$c\circ t=c$ for every oriented fold $t$ of $H$.
Moreover, all edges at each vertex of one specified part have the same
color: the coloring can be chosen by coloring the stars centered in
that part.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:classification} says that $\Fold(H)$ has at least two
vertex orbits in one of the specified parts, say $A$. Choose a nonempty
proper union $U$ of these orbits, and color an edge red exactly when its
$A$-endpoint lies in $U$. There are edges of both colors since $H$ has no
isolated vertices. An oriented fold sends a vertex either to itself or
to its image under an element of $\Fold(H)$, so it preserves membership
in $U$ and therefore preserves the coloring pointwise.
\end{proof}

\section{Recognition through graph isomorphism}\label{sec:recognition}
We first prove Theorem~\ref{thm:recognition} using the classification
and vertex orbits. We then give an independent recognition proof
using pairs of edges. The input is a connected simple bigraph with at least one edge
and its bipartition supplied. Put $n=|V(H)|$ and $m=|E(H)|$.
For an unpartitioned connected bipartite input, a bipartition is
found in linear time; its two possible orders give the same
cut-percolation decision.

\paragraph{Decision model and running time.}\label{sec:recognition-model}
The \emph{graph-isomorphism problem} asks whether two finite graphs
are isomorphic. A polynomial-time Turing reduction to it is an
algorithm allowed polynomially many such queries on polynomial-sized
graphs, with polynomial computation between queries. Running times
are measured in the binary input length; this is the \emph{bit
complexity} model. Quasipolynomial time is
$n^{(\log n)^{O(1)}}$. A decision problem is in $\mathsf{NP}$ if
every positive instance has a polynomial-length certificate checkable
in polynomial time.

\begin{definition}\label{def:colored-isomorphism}
A \emph{vertex-colored graph} has a specified label at each vertex.
A \emph{colored isomorphism} must preserve these labels as well as
adjacency. Label names are shared between the two input graphs.
\end{definition}

Although there can be many atomic folds, their moved components
belong to a polynomial list determined by the Laplacian.
Colored graph-isomorphism queries test which vertex images are
possible for each component pair. These possible moves determine
the vertex orbits of the fold group. By the classification,
transitivity on each part decides cut-percolation; see
Section~\ref{sec:vertex-recognition}. The edge-pair alternative
in Section~\ref{sec:pair-automaton} uses the same support list.

\subsection{A polynomial list of atomic supports}
We enumerate possible moved component pairs before testing their
isomorphisms.

Let $\mathsf L$ be the combinatorial Laplacian from
\eqref{eq:laplacian} and $P_\theta$ its
orthogonal projector onto the $\theta$-eigenspace. Here $\theta$
ranges over all distinct eigenvalues, not just the Fiedler eigenvalue.
For a vector $z$, its \emph{positive support} is $\{v:z_v>0\}$,
and its \emph{negative support} is $\{v:z_v<0\}$.

\begin{lemma}\label{lem:support-list}
The two moved components of every atomic fold occur as the positive
and negative supports of a vector in the list
\begin{equation}\label{eq:support-list}
 \bigl\{P_\theta(\mathbf e_u-\mathbf e_v):
       \theta\in\spec(\mathsf L),\ u,v\in V(H)\bigr\}.
\end{equation}
The list, including the exact signs of all its coordinates, can be
computed in polynomial bit complexity.
\end{lemma}
\begin{proof}
Let $f$ be atomic, with moved components $C,D$ and fixed set $Z$.
As in Lemma~\ref{lem:atomic}, the Laplacian on the $f$-odd subspace
is the principal Dirichlet matrix $\mathsf L_{C,C}$. Its least
eigenvalue $\mu$ is simple and has a strictly positive eigenvector.
Its odd extension $u$ is an eigenvector of the full Laplacian,
strictly positive on $C$, strictly negative on $D$, and zero on $Z$.
On the entire $\mu$-eigenspace, the $f$-odd subspace is exactly
the line $\RR u$.

Choose $a\in C$ and $b=f(a)$. The vector $\mathbf e_a-\mathbf e_b$
is $f$-odd, and $P_\mu$ commutes with $f$. Therefore
\[
 P_\mu(\mathbf e_a-\mathbf e_b)=c u.
\]
Its scalar product with $u$ is $2u(a)>0$, so $c>0$. This gives
exactly the supports $C,D$ in \eqref{eq:support-list}.

For completeness, the projector computation uses only one real
algebraic number at a time. A real algebraic number is specified by
an integer polynomial and a rational interval isolating one of its
real roots. Let
\[
 \chi(t)=\det(tI-\mathsf L),\qquad
 Q(t)=\chi(t)/\gcd(\chi(t),\chi'(t)).
\]
Here $\chi$ is the characteristic polynomial, $\gcd$ is the greatest
common polynomial divisor, and the prime denotes differentiation.
The polynomial $Q$ is squarefree, meaning that it has no repeated
roots, and has the distinct Laplacian
eigenvalues as its roots. For a root $\theta$, polynomial division
gives $R_\theta(t)=Q(t)/(t-\theta)$, and diagonalizability gives
\begin{equation}\label{eq:projector}
 P_\theta=\frac{R_\theta(\mathsf L)}{Q'(\theta)}.
\end{equation}
Indeed, the right side is one on the $\theta$-eigenspace and zero
on every other eigenspace. Each coordinate in the list is thus a
rational function of one real algebraic number of degree at most
$n$. The binary lengths of characteristic-polynomial coefficients, polynomial
division, and the matrix powers needed in \eqref{eq:projector}
have polynomial bit size. Isolating the real roots and determining the signs of these rational
functions compute all signs in polynomial time
\cite{BPR}. There are at most $n^3$ vectors to inspect.
\end{proof}

For each sign pair $(C,D)$ from the list, put
$Z=V(H)\setminus(C\cup D)$. Retain it only if $C,D$ are nonempty,
both induced subgraphs are connected, and there is no edge between
them. Then $C,D$ are precisely the two components of $H-Z$.
Duplicates can be discarded.

\begin{lemma}\label{lem:boundary-gi}
For a retained support pair, its atomic fold involutions correspond
exactly to isomorphisms $\phi:H[C]\to H[D]$ that preserve the
bipartition and the neighborhood of each vertex in the named set $Z$.
Named means that each boundary vertex retains its identity, rather
than being freely relabeled.
Existence, including at most four prescribed vertex images, is a
vertex-colored graph-isomorphism query of polynomial size.
\end{lemma}
\begin{proof}
Give each vertex $x\in C\cup D$ the color
\[
 \bigl(\text{part of }x,\ N_H(x)\cap Z\bigr).
\]
The second coordinate is the exact subset of named boundary
vertices, encoded as a bit vector. A color-preserving isomorphism
$\phi$ extends to an involution that is $\phi$ on $C$,
$\phi^{-1}$ on $D$, and the identity on $Z$. All internal and
boundary edges are preserved. Its nonfixed components are exactly
$C,D$, so it is atomic. Conversely, an atomic fold with these
supports restricts to such an isomorphism.

To prescribe $\phi(x_i)=y_i$, reject inconsistent or noninjective
prescriptions and assign a fresh matched individual color to each
prescribed pair, retaining its original color. This imposes the
prescribed images without changing the underlying induced graphs.
\end{proof}

\subsection{Recognition from vertex orbits}\label{sec:vertex-recognition}
The classification lets us work with single vertices rather than
pairs of edges. We only need to know which vertices an atom can exchange.

\begin{proposition}\label{prop:vertex-recognition}
Cut-percolation can be recognized using $O(n^5)$ colored
graph-isomorphism queries of polynomial size and polynomial
computation between queries. Each query prescribes just one vertex image.
\end{proposition}
\begin{proof}
Form an undirected graph $Q$ on $V(H)$. For each retained candidate
$(C,D)$ and each $u\in C$, $v\in D$, add the edge $uv$ when
Lemma~\ref{lem:boundary-gi} admits an isomorphism with $\phi(u)=v$.
Every such edge is an actual move of an atomic fold. Conversely,
Lemma~\ref{lem:support-list} includes the support of every atom,
so all its nonfixed vertex moves occur in $Q$.

The components of $Q$ are exactly the orbits of the group generated
by atoms: a path is a sequence of atom moves, and every atom
preserves each component. This group is $\Fold(H)$ by
Lemma~\ref{lem:decomposition}. No edge of $Q$ joins the two parts.
Theorem~\ref{thm:classification} therefore says that $H$ cut-percolates
if and only if $Q[A]$ and $Q[B]$ are both connected.
There are at most $n^3$ candidates and at most $n^2$ prescribed
images for each. All other operations take polynomial time.
\end{proof}

Colored graph isomorphism is polynomial-time reducible to ordinary
graph isomorphism by attaching auxiliary graphs encoding the vertex
labels. This standard reduction preserves isomorphism answers and
has polynomial size. Proposition~\ref{prop:vertex-recognition}
therefore proves the Turing reduction in Theorem~\ref{thm:recognition}.
The quasipolynomial bound follows from the corrected
graph-isomorphism algorithm of Babai \cite{Babai}. At any fixed
maximum degree, the colored queries in Lemma~\ref{lem:boundary-gi}
retain that degree bound, so the colored bounded-degree method of
Luks \cite{Luks} gives polynomial recognition. We use that colored
method directly, without attaching degree-increasing color gadgets.

\paragraph{A short certificate.}
The same classification gives a certificate consisting only of a
few atomic involutions. No folding word needs to be supplied.

\begin{proposition}\label{prop:short-certificate}
A connected $n$-vertex bigraph with at least one edge is
cut-percolating if and only if a list of atomic fold involutions
generates a group transitive on each part. A positive instance
of degrees $d_A,d_B$ has such a list of length at most
$\min\{n-2,d_A+d_B-2\}$ and hence a certificate with
$O(n\min\{n,d_A+d_B\}\log n)$ bits, verifiable in polynomial time.
\end{proposition}
\begin{proof}
For a cut-percolating graph, the group generated by all atoms is
transitive on each part. Start with no selected atoms and hence
$n$ singleton vertex orbits. Suppose the selected atoms generate
more than the two part orbits. Some atom must send a vertex between
two current orbits: otherwise every atom would preserve every
current orbit, contradicting transitivity of the full fold group.
Add this atom. The number of orbits decreases by at least one.
After at most $n-2$ additions, the selected atoms are transitive
on each part. Corollary~\ref{cor:degree-generators} gives the
degree bound by describing the full fold group and its atomic
generators. Conversely, such atoms imply part-transitivity of
$\Fold(H)$ and hence cut-percolation by
Theorem~\ref{thm:classification}.

Record each involution as its vertex permutation. Check that it
is a nonidentity involution preserving parts and adjacency, and
that deleting its fixed vertices leaves exactly two connected
components which it exchanges. These are precisely the atomic
fold conditions. To compute the generated group's vertex orbits,
form the graph with edges $vf(v)$ for every recorded atom $f$ and
vertex $v$. Its components must be exactly $A$ and $B$.
All checks take polynomial time, and the list uses
$O(n\min\{n,d_A+d_B\}\log n)$ bits.
For $n=2$, the empty list certifies $K_{1,1}$.
\end{proof}

The bound $n-2$ is sharp for the star $K_{1,n-1}$: its atoms
are leaf transpositions, and at least $n-2$ of them are needed
to connect the $n-1$ leaves. The certificate test above also shows
that recognizing cut-percolation is in $\mathsf{NP}$.

\subsection{An independent alternative: the pair automaton}\label{sec:pair-automaton}
View each oriented atomic fold as a transformation of the $m$-element
edge set. The set of available transformations may be large; we test its
action on edge pairs without enumerating it. States are unordered
edge pairs $\{e_1,e_2\}$, with diagonal states $\{e,e\}$ allowed.
There are $\binom m2+m$ states.
A transition sends $\{e_1,e_2\}$ to $\{t(e_1),t(e_2)\}$ for one
oriented atomic fold $t$. This directed state graph is the
\emph{pair automaton}. A word gives a path in it, and reaching a
diagonal state means merging the original pair.

\paragraph{A three-edge example.}
On the star $K_{1,3}$, let $t_{12}$ send leaf $u_2$ to $u_1$
and let $t_{13}$ send leaf $u_3$ to $u_1$, fixing all other
vertices. Each map is an oriented atomic fold.
Figure~\ref{fig:pair-automaton} shows their actions on edge pairs:
every pair can be merged into $\{e_1,e_1\}$.
The same two folds also collapse all three edges at once:
$t_{13}\circ t_{12}$ has image $\{e_1\}$.
The pair criterion below makes this conclusion available
without searching for a word on the whole edge set.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \coordinate (r) at (0,0);
  \coordinate (u1) at (2,1);
  \coordinate (u2) at (2,0);
  \coordinate (u3) at (2,-1);
  \foreach \j in {1,2,3}{
    \draw[fold edge] (r)--(u\j)
      node[midway,above,sloped,font=\small] {$e_{\j}$};
    \node[part B] at (u\j) {};
    \node[right=3pt,font=\small] at (u\j) {$u_{\j}$};
  }
  \node[part A] at (r) {};
  \node[left=3pt,font=\small] at (r) {$r$};
  \node[diagram label] at (1,2.8) {$H=K_{1,3}$};
  \node[font=\small,text=foldblue] at (1,-1.85)
    {$t_{12}:u_2\mapsto u_1$};
  \node[font=\small,text=foldorange] at (1,-2.35)
    {$t_{13}:u_3\mapsto u_1$};

  \tikzset{
    pair state/.style={ellipse,draw=foldgray,line width=.7pt,
      fill=white,inner xsep=5pt,inner ysep=5pt,font=\small},
    pair blue/.style={diagram arrow,draw=foldblue},
    pair orange/.style={diagram arrow,draw=foldorange},
  }
  \node[pair state] (p23) at (5,0) {$\{e_2,e_3\}$};
  \node[pair state] (p13) at (7.65,1) {$\{e_1,e_3\}$};
  \node[pair state] (p12) at (7.65,-1) {$\{e_1,e_2\}$};
  \node[pair state,draw=foldgreen,fill=foldgreen!6] (p11)
    at (10.4,0) {$\{e_1,e_1\}$};
  \node[diagram label] at (7.65,2.8) {Edge-pair states};
  \draw[pair blue] (p23)--(p13)
    node[midway,above,sloped,font=\small,text=foldblue] {$t_{12}$};
  \draw[pair orange] (p23)--(p12)
    node[midway,below,sloped,font=\small,text=foldorange] {$t_{13}$};
  \draw[pair orange] (p13)--(p11)
    node[midway,above,sloped,font=\small,text=foldorange] {$t_{13}$};
  \draw[pair blue] (p12)--(p11)
    node[midway,below,sloped,font=\small,text=foldblue] {$t_{12}$};
  \draw[pair blue] (p13) to[loop above]
    node[font=\small,text=foldblue] {$t_{12}$} (p13);
  \draw[pair orange] (p12) to[loop below]
    node[font=\small,text=foldorange] {$t_{13}$} (p12);
  \node[font=\small,text=foldgreen] at (10.4,-1.05) {merged};
\end{tikzpicture}
\caption{Pairwise merging on a three-edge star.
The fold $t_{12}$ sends $u_2$ to $u_1$, and $t_{13}$ sends $u_3$ to $u_1$;
all other vertices are fixed. Every off-diagonal edge-pair state reaches
the diagonal state, where both edges have the same image
(Section~\ref{sec:pair-automaton}). The diagram follows edge images; marked-edge
percolation uses inverse images in the reverse order.}
\label{fig:pair-automaton}
\end{figure}

\paragraph{Testing a transition.}
For a retained pair $(C,D)$, consider the orientation that maps $C$
to $D$ by $\phi$ and fixes $D\cup Z$. To test a transition from
$\{e_1,e_2\}$ to $\{e'_1,e'_2\}$, try both matchings of source
and target edges. Order the endpoints of each edge by their specified
parts. A source endpoint outside $C$ must equal its matched target
endpoint. A source endpoint $x\in C$ must have matched target
$y\in D$, and imposes $\phi(x)=y$. There are at most four such
prescriptions. By Lemma~\ref{lem:boundary-gi}, the transition exists
exactly when one of these colored-isomorphism queries succeeds.
Test the other orientation in the same way.

There are $O(n^3)$ retained candidates and $O(m^4)$ pairs of
automaton states, and a constant number of queries for each choice.
Thus the full directed pair graph is obtained with polynomially
many queries of polynomial size. An identity transition can be
included without a query; it has no effect on reachability.

\paragraph{From pairs to a single word.}
The following elementary automata criterion is standard;
see, for example, \cite{Eppstein}.
\begin{lemma}[Pairwise merging]\label{lem:pairwise}
A finite family of transformations of a nonempty finite set admits a word
whose image is a singleton if and only if every pair can be merged
by some word.
\end{lemma}
\begin{proof}
A collapsing word merges every pair. For the converse, start with
the whole set as the current image. If its size exceeds one,
choose two distinct elements of that image and apply a word merging
them. The image cardinality drops by at least one; applying a
function cannot increase it. Repeat until only one element remains.
\end{proof}

Graph search from all diagonal states along reversed transitions
decides whether every edge pair can be merged. By
Lemma~\ref{lem:decomposition}, oriented atomic folds suffice for
every collapsing word. By Lemma~\ref{lem:pairwise} and
Definition~\ref{def:percolation}, the test is exactly cut-percolation
recognition.

This gives an independent polynomial-time Turing reduction using
$O(n^3m^4)$ colored-isomorphism queries. The preceding vertex-orbit
procedure uses only $O(n^5)$ queries. Both use the same exact
spectral computation and the same boundary-colored induced graphs.

\subsection{A single automorphism-group computation}
Instead of making a separate isomorphism query for each constrained
move, we can compute $\Aut(H)$ once and answer all queries with
permutation-group algorithms.
\begin{proposition}\label{prop:aut-gens}
Given generators of the part-preserving automorphism group of $H$,
cut-percolation can be decided in polynomial time without further
graph-isomorphism queries.
\end{proposition}
\begin{proof}
Let $G=\Aut(H)$ be supplied by generators. For a retained candidate,
compute the pointwise stabilizer
$G_{(Z)}=\{g\in G:gz=z\text{ for every }z\in Z\}$ by permutation-group
algorithms. An element of this stabilizer sending one vertex of $C$
to $D$ interchanges the two components of $H-Z$. Its restriction
$\phi:C\to D$ is the boundary-preserving isomorphism required in
Lemma~\ref{lem:boundary-gi}, even if that element is not an
involution: extend $\phi$ and its inverse separately to obtain the
atomic involution.

Consequently each nontrivial transition test asks whether there is
$g\in G_{(Z)}$ satisfying $g(x_i)=y_i$ for a tuple of at most four
vertices. The set of such $g$ is called the \emph{tuple transporter}. The prescribed
images lie in the opposite component, so a nonempty tuple enforces
the component interchange. If the tuple is empty, the fold fixes
both source edges and the transition is an irrelevant self-loop.
For constant tuple length, tuple transporters and successive point
stabilizers are computed in polynomial time from generators
\cite{Seress}. Equivalently, the \emph{tuple orbit}, the set of all ordered tuples
$(gx_1,\ldots,gx_\ell)$ with $g\in G_{(Z)}$, has at most $n^4$
elements and can be traversed directly.
The spectral list and
the pair-graph search are already polynomial-time operations.
\end{proof}

Generators of $\Aut(H)$ are found with polynomially many colored
graph-isomorphism queries. Successively fix named vertices,
compute the orbit of the next vertex under the pointwise stabilizer,
and find witnesses by further \emph{individualization}, assigning
selected vertices distinct new colors to prescribe their images.
Orbit representatives over these levels generate the group \cite{Seress}.

\subsection{Certificates consisting of folding words}
The reachability argument gives a different certificate, independently
of the classification and Proposition~\ref{prop:short-certificate}.
It bounds the length of a successful folding word, which can also
be checked without graph-isomorphism queries.

\begin{proposition}\label{prop:np}
If $H$ is cut-percolating, it has a collapsing fold word of length
at most $(m-1)\binom m2$. Hence cut-percolation recognition is in
$\mathsf{NP}$.
\end{proposition}
\begin{proof}
A shortest word merging a given pair has length at most
$\binom m2$, since no nondiagonal pair repeats before the first
diagonal is reached. The greedy proof of
Lemma~\ref{lem:pairwise} uses at most $m-1$ such merges. This
gives the claimed word, with the empty word allowed at $m=1$.

A certificate records every fold's involutory vertex permutation
and retained side. In polynomial time one checks nonidentity, part preservation,
adjacency preservation, the fixed set, the exchanged side partition,
and absence of edges between open sides. Applying the recorded
oriented folds to every edge verifies that the final image is a
singleton. The total certificate length is polynomial in the input
size.
\end{proof}

\section{One-sided transitivity does not imply percolation}\label{sec:one-sided}
Theorem~\ref{thm:classification} requires transitivity on both
vertex parts. The corresponding statement for just one part is
false, even for regular edge-transitive graphs. Coregliano suggested this one-sided
analogue in \cite[Section~7]{CoreLeft}. We disprove it with the
graph in Theorem~\ref{thm:one-sided}, without using the structural
classification.

\begin{definition}\label{def:left-percolation}
A bigraph \emph{left-cut-percolates} if some word of oriented
folds maps its whole left part to one vertex. Its \emph{minimum
left image size} is the minimum of $|t(A)|$ over all such words
$t$, including the empty word. Reversing the word identifies
left cut-percolation with spreading one marked left vertex to
the whole left part by successive inverse images
\cite[Definition~2.4]{CoreLeft}.
\end{definition}

\paragraph{Idea.}
Separate the binary coordinates into a protected part $D$ and
an ordinary part $B$. There are four fold directions. Each fold
reads one bit of $B$ and copies by a translation that may also
change $D$. Products of the fold involutions generate every
translation, so their group is transitive on points. But points
with the same $B$ coordinates receive the same change in $D$.
Their difference survives every copying operation. This leaves
eight unavoidable point images.
The main task is to prove that these are all the folds.

\subsection{The binary-coset construction}\label{sec:binary-construction}

All vector additions are over $\mathbb F_2=\{0,1\}$, with
addition and multiplication modulo two. Let $D=\mathbb F_2^3$,
choose its standard basis $a_1,a_2,a_3$, and put
$a_4=a_1+a_2+a_3$. Their only nonempty linear dependence is
$a_1+a_2+a_3+a_4=0$.
Let $b_1,b_2,b_3,b_4$ be the standard basis of $B=\mathbb F_2^4$,
and set $X=D\oplus B$. Write $x=(d,b)$ and
$b=\sum_{i=1}^4 b_i(x)b_i$, where $b_i(x)\in\mathbb F_2$
is an ordinary coordinate. For each $i\in\{1,2,3,4\}$, put
\[
                         U_i=\langle a_i,b_i\rangle.
\]
A coset $x+U_i$ has the four points
$x,x+a_i,x+b_i,x+a_i+b_i$. Let $H_4$ be the incidence
bigraph between the $128$ points of $X$ and all these cosets.
Each direction has $128/4=32$ cosets, giving $128$ right
vertices as well. Distinct directions give different point sets,
so no repeated coset vertices occur.

\begin{figure}[htbp]
\centering
\input{figures/one-sided-counterexample-drawing}
\caption{Minimum left images for the binary-coset bigraph $H_4$.
Only point images are shown; the coset vertices are omitted.
Each row is a fiber $D\times\{b\}$, with its four ordinary
bits $b$ on the left. The eight protected coordinates
$d\in D$ are distinguished by color and by filled or hollow markers.
Orienting translations by $b_1,b_2,b_3,b_4$ successively toward
zero leaves $128,64,32,16,8$ point images. Any two points in
one row receive the same translation under every oriented
fold, so their difference in $D$ cannot disappear.
The last eight images are unavoidable, even though the fold
involutions generate a point-transitive group
(Theorem~\ref{thm:binary-family}).}
\label{fig:one-sided-counterexample}
\end{figure}

\begin{theorem}\label{thm:binary-family}
The bigraph $H_4$ is connected, twin-free, $C_4$-free,
four-regular, and edge-transitive, with $256$ vertices.
Its fold involutions are exactly the eight translations by
$b_i$ and $b_i+a_i$, $1\le i\le4$.
Its fold group is the full translation group of $X$, transitive
on the $128$ points and with four orbits on the coset part.
Its minimum left fold image size is eight.
\end{theorem}

Connectedness follows since the $U_i$ span $X$. Distinct points
have different incident cosets because $U_i\cap U_j=0$ for
$i\ne j$, and distinct cosets have distinct neighborhoods;
thus the graph is twin-free. Two cosets in distinct directions
meet in at most one point, while cosets in one direction are
disjoint; this also proves $C_4$-freeness. Each point is on one coset in each
direction. Each coset has four points, proving four-regularity. Translations act on the graph.
Every permutation of $a_1,\ldots,a_4$ extends to a linear
automorphism of $D$, since the displayed dependence is unique;
permuting the $b_i$ in the same way permutes the directions.
These automorphisms act transitively on flags, hence on edges.

\subsection{All automorphisms}
We determine the part-preserving automorphisms before classifying
folds. This prevents a choice of coordinates from hiding additional
separating symmetries. Call two points \emph{collinear} if they
belong to a common coset vertex. A \emph{parallel class} is the
family of cosets of one $U_i$.

\begin{lemma}\label{lem:parallel-recovery}
The parallel classes are intrinsic. More precisely, form a graph
on coset vertices by joining two disjoint cosets when at least four
pairs of their points are collinear. Its connected components are
exactly the four parallel classes.
\end{lemma}
\begin{proof}
For two disjoint cosets of the same $U_i$, every allowed
translation in some $U_j$, $j\ne i$, taking one coset to the
other supplies four collinear point pairs. All such translations
generate $X/U_i$, so these joins connect the whole parallel class.

For different directions, translate one coset to $U_i$ and write
the other as $x+U_j$. Disjointness means $x\notin U_i+U_j$.
Each collinear pair corresponds uniquely to a vector in
$(x+U_i+U_j)\cap U_k$ for $k\ne i,j$, because
$U_i\cap U_j=0$. Any three of the $a_i$ are independent, so each of the two
remaining $U_k$ has trivial intersection with $U_i+U_j$.
Each contributes at most one pair. Thus different parallel
classes have at most two collinear pairs and never reach
the threshold four.
\end{proof}

\begin{lemma}\label{lem:binary-aut}
Every part-preserving automorphism is generated by translations,
simultaneous permutations of the $a_i,b_i$, and the independent
shears
\[
                   b_i\longmapsto b_i+a_i.
\]
In particular, the full part-preserving automorphism group has
order $2^{11}4!=49152$.
\end{lemma}
\begin{proof}
An automorphism permutes the parallel classes. Delete all coset
vertices of direction $i$. The remaining graph has exactly two
components, distinguished by the bit $b_i(x)$: the other $U_j$
span the codimension-one space $\ker b_i$, since
$a_i=\sum_{j\ne i}a_j$. Thus an automorphism acts on the $b$
coordinates by a coordinate permutation and independent bit flips.
Compose with the corresponding known automorphism so it preserves
each direction and every $b$ fiber.

Within a fiber, collinearity in direction $i$ is the matching
$d\leftrightarrow d+a_i$. Preserving all these named matchings
forces the action on that fiber to be a translation
$d\mapsto d+\delta_b$, because the $a_i$ span $D$. Across two
fibers differing only in bit $i$, the coset incidences force
\[
                   \delta_{b+b_i}+\delta_b\in\langle a_i\rangle.
\]
For distinct $i,j$, a mixed difference of $\delta$ therefore lies
both in $\langle a_i\rangle$ and $\langle a_j\rangle$, whose
intersection is zero. Hence the difference in direction $i$
does not depend on the other bits. Consequently
\[
               \delta_b=\delta_0+\sum_i\varepsilon_i b_i(x)a_i,
                    \qquad\varepsilon_i\in\mathbb F_2.
\]
This is a translation followed by the asserted shears.
All these choices are distinct: the action on $b$ determines
the signed coordinate permutation, and then the four differences
and the value at $b=0$ determine the shear bits and $\delta_0$.
Counting gives $2^7\cdot2^4\cdot4!$.
\end{proof}

\subsection{All fold involutions}
Let $N$ be the point--coset incidence matrix. Its product
$NN^{\mathsf T}$ is the convolution operator
$f(x)\mapsto\sum_i\sum_{u\in U_i}f(x+u)$. The real
characters of $X$ are the functions $x\mapsto(-1)^{\ell(x)}$
for linear functionals $\ell:X\to\mathbb F_2$. A character's eigenvalue
is four times the number of $U_i$ on which $\ell$ vanishes.
The constant eigenvalue is $16$. The largest nonconstant
eigenvalue is $12$, with eigenspace spanned exactly by
the four characters $(-1)^{b_i(x)}$. Indeed, a functional
nonzero on $D$ is nonzero on at least two $a_i$, since their
sum is zero. A functional zero on $D$ attains three vanishing
subspaces exactly when it is one coordinate $b_i$.

For the combinatorial Laplacian, the smallest positive eigenvalue is
$\theta=4-2\sqrt3$, the smaller root of $(4-\theta)^2=12$.
All other positive eigenvalue branches are larger. Thus the Fiedler vertex map on points,
up to a common positive scale, is
\[
                (d,b)\longmapsto\big((-1)^{b_1},\ldots,(-1)^{b_4}\big).
\]
On a direction-$i$ coset its $i$-th coordinate is zero and all
other coordinates are the corresponding signs, multiplied by
the common positive factor $4/(4-\theta)$.
The spectral quotient is the subdivision of the four-dimensional cube,
obtained by inserting one new vertex in every cube edge:
its point vertices are ordinary bit strings, and its coset
vertices join the two strings differing in one coordinate.
A point fiber is $D$, while a direction-$i$ coset fiber is
$D/\langle a_i\rangle$. Thus the quotient remembers the
ordinary bits but loses the protected coordinates.
The automorphism action on this eigenspace is the group of signed
coordinate permutations. Its reflections are coordinate sign
flips and signed transpositions of two coordinates.

\begin{lemma}\label{lem:binary-atoms}
The atomic folds are exactly translation by $b_i$ or $b_i+a_i$.
\end{lemma}
\begin{proof}
First rule out invisible folds, whose Fiedler action is the identity.
By Lemma~\ref{lem:binary-aut}, such an involution fixes $b$ and
acts by $d\mapsto d+\delta_b$. Fix a moved point $(d,b)$, so $\delta_b\ne0$.
A direction-$j$ coset through it is fixed exactly when
$\delta_b\in\langle a_j\rangle$. If $\delta_b$ is none
of the $a_j$, every direction is moved, and their $a$-vectors
span $D$. If $\delta_b=a_i$, every direction except $i$
is moved, and $a_i=\sum_{j\ne i}a_j$.
In either case, add a suitable sequence of $a$-vectors from
moved directions to connect $(d,b)$ to $(d+\delta_b,b)$.
All intermediate points keep $b$ and remain moved; the cosets
used along the path are moved as well. Thus a moved component
contains a point and its image and is preserved by the
involution, contrary to the fold condition.

An atom visible on the Fiedler space must be one of its
reflections. A signed transposition of coordinates $i,j$ fixes
all spectral points with the corresponding equal or opposite
bits. The atomic Fiedler lemma would require it to fix every
point of each such $D$ fiber. But its action on that fiber has
linear part exchanging $a_i,a_j$, which is nontrivial, followed
by a translation. It cannot fix the whole fiber. This rules out
these reflections.

For a coordinate flip $i$, the mirror contains exactly the
direction-$i$ coset vertices. The lemma requires all these
cosets fixed individually. In the normal form of
Lemma~\ref{lem:binary-aut}, this forces
$\varepsilon_j=0$ for $j\ne i$ and
$\delta_0\in\langle a_i\rangle$. The involution condition
also forces $\varepsilon_i=0$. The only possibilities are
translation by $b_i$ and by $b_i+a_i$.

Both are atoms. Their fixed vertices are exactly the direction-$i$
cosets, and deleting these leaves the two connected components
distinguished by $b_i(x)$, which the translation exchanges.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:binary-family}]
Every atom moves the entire point part. A fold cannot decompose
into two or more atoms, whose moved supports must be disjoint.
Thus every genuine fold is one of the listed atoms.
These translations generate every $a_i,b_i$ and hence all of $X$.
Translations are transitive on points and on each direction class
of cosets, and never change direction.

Each oriented fold reads only bit $b_i(x)$ and adds one of
$b_i,b_i+a_i$ when copying that side. Points differing by a
vector in $D$ have identical bits and receive identical additions.
Their difference is therefore preserved by every folding word.
The eight points in any one $D$ fiber can never merge.
Conversely, for each $i$ orient translation by $b_i$ toward
$b_i(x)=0$. These four folds send all points to $D\oplus0$,
attaining exactly eight images.
\end{proof}

\paragraph{A stable two-color witness.}
Choose a nonzero linear functional $\ell:D\to\mathbb F_2$
and color every edge at point $(d,b)$ by $\ell(d)$.
This is a nonconstant two-color star coloring: every edge at a
point has its color. It is fold-stable in the sense of
Definition~\ref{def:fold-stable}, even though the fold group
is point-transitive.
For an oriented atom in direction $i$, the new point color
is $\ell(d+g(b_i)a_i)$, where $g$ is either zero or the
indicator of the copied bit. The map
$(d,b)\mapsto(d+g(b_i)a_i,b)$ is an automorphism from
Lemma~\ref{lem:binary-aut}; it identifies the new colored
bigraph with the original one. All folds of $H_4$ are atoms,
so this covers every oriented fold. The witness records
the protected coordinate rather than a point orbit of the
fold group.

\paragraph{Analytic scope.}
Unlike a counterexample lacking edge transitivity, this graph
passes Sidorenko's basic necessary symmetry condition.
Nevertheless $H_4$ is not weakly norming. Appendix~\ref{app:local-obstruction} proves this
by a local distance obstruction and the deleted-root profile
inequality of Lemma~\ref{lem:profile-psd}.

\begin{proof}[Proof of Theorem~\ref{thm:one-sided}]
Take $H_4$. Theorem~\ref{thm:binary-family} gives the
combinatorial assertions, and
Corollary~\ref{cor:binary-not-norming} gives the analytic one.
\end{proof}

\paragraph{Relation to a known graph.}
The graph $H_4$ agrees with the $256$-vertex graph on line $687$
of the semisymmetric tetravalent catalogue
\cite{GraphSym,PotocnikWilson}. Our statement concerns its
complete fold classification and the failure of the one-sided
criterion. The proof uses no catalogue computation.

\section*{Acknowledgments}
The author is supported by the Czech Science Foundation
(GA\v{C}R), grant no.\ 26-23599M.

\appendix
\section{Cut-percolating incidence bigraphs of simple two-designs}
\label{app:designs}
\begin{definition}\label{def:design}
A \emph{simple $2$-$(v,k,\lambda)$ design} $\mathcal D=(X,\mathcal B)$
has $v$ points and a family $\mathcal B$ of distinct $k$-element
subsets, called \emph{blocks}, with each pair of distinct points in
exactly $\lambda$ blocks. Its \emph{incidence bigraph} has parts
$X,\mathcal B$ and joins $x$ to $V$ when $x\in V$.
The design is \emph{complete} if $\mathcal B=\binom{X}{k}$,
\emph{symmetric} if $|\mathcal B|=v$, and \emph{nontrivial} here
if $2\le k<v$ and $\lambda\ge1$.
A \emph{flag} is an incident point--block pair. Design
\emph{automorphisms}, denoted $\Aut(\mathcal D)$, are point
permutations preserving $\mathcal B$; the design is
\emph{flag-transitive} if these act transitively on its flags.
\end{definition}

This appendix proves Theorem~\ref{thm:designs} independently of the
structural classification. Its main analytic step is that a weakly
norming incidence bigraph of a simple two-design, even after a
uniform twin blowup, forces the design to be complete. Figure~\ref{fig:design-comparison}
compares the cube, coming from the complete design on four points,
with the Heawood graph, coming from the Fano plane.

Complete designs give reflection bigraphs. The known implications
from reflection bigraphs to cut-percolation and from cut-percolation
to weak norming \cite{CL} give one direction. For the converse,
we prove that every incomplete design violates decorated H\"older.
Thus all the equivalences within this family follow without using
Theorem~\ref{thm:classification}.

Decorated H\"older gives a positivity condition on neighborhood profiles,
the counts of labels on neighboring blocks after a root block and
all its copies are deleted (Definition~\ref{def:profiles}).
For a design, two profiles suffice: the identity assignment
supplies an off-diagonal entry, and positivity forces a diagonal
assignment collapsing two points to one. Such a collapse either
contradicts the design's \emph{closure lines}, intersections of all
blocks through two points (Section~\ref{sec:closure-lines}), or gives an automorphism
transposing two points. Applying the argument across a suitable
binary partition forces all point transpositions, hence all
$k$-element blocks.

The analytic step must delete a whole right twin class and retain
separate activities inside and outside its neighborhood.
We give it in full. The underlying weighted rooted
homomorphism matrix method comes from
Kr\'al', Martins, Pach, and Wrochna \cite[Theorem 3]{KMPW}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
  \coordinate (T) at (0,1.7);
  \coordinate (L) at (-1.47224,-.85);
  \coordinate (R) at (1.47224,-.85);
  \coordinate (ML) at (-.73612,.425);
  \coordinate (MR) at (.73612,.425);
  \coordinate (MB) at (0,-.85);
  \coordinate (O) at (0,0);
  \draw[fold edge] (T)--(L)--(R)--cycle;
  \draw[fold edge] (T)--(MB) (L)--(MR) (R)--(ML);
  \draw[fold edge] (0,0) circle[radius=.85];
  \draw[marked edge] (T)--(L);
  \foreach \v in {T,L,R,ML,MR,MB,O}
    \node[part A,minimum size=5pt] at (\v) {};
  \node[font=\small,text=foldorange,anchor=east] at (-1.2,.86) {$V_0$};
  \node[font=\small,anchor=south] at (0,1.79) {$A$};
  \node[font=\small,anchor=east] at (-.85,.38) {$B$};
  \node[diagram label] at (0,2.35) {Fano plane};
  \node[font=\small] at (0,-1.38) {$2$-$(7,3,1)$};
  \node[font=\small,text=foldorange] at (0,-1.88) {not cut-percolating};
\end{scope}
\begin{scope}[shift={(6.55,-.48)}]
  \foreach \i in {0,1}
    \foreach \j in {0,1}
      \foreach \k in {0,1}
        \coordinate (q\i\j\k) at ({1.5*\i+.64*\k},{1.5*\j+.64*\k});
  \foreach \j in {0,1}
    \foreach \k in {0,1}
      \draw[fold edge] (q0\j\k)--(q1\j\k);
  \foreach \i in {0,1}
    \foreach \k in {0,1}
      \draw[fold edge] (q\i0\k)--(q\i1\k);
  \foreach \i in {0,1}
    \foreach \j in {0,1}
      \draw[fold edge] (q\i\j0)--(q\i\j1);
  \draw[marked edge] (q111)--(q011) (q111)--(q101) (q111)--(q110);
  \foreach \i in {0,1}
    \foreach \j in {0,1}
      \foreach \k in {0,1}{
        \pgfmathtruncatemacro{\parity}{mod(\i+\j+\k,2)}
        \ifnum\parity=0
          \node[part A,minimum size=5pt] at (q\i\j\k) {};
        \else
          \node[part B,minimum size=5pt] at (q\i\j\k) {};
        \fi
      }
  \node[font=\small,text=foldorange,anchor=south west] at (2.18,2.18) {$V_0$};
  \node[font=\small,anchor=south east] at (.57,2.18) {$A$};
  \node[font=\small,anchor=west] at (2.25,.64) {$B$};
  \node[diagram label] at (1.07,2.83) {Complete design};
  \node[font=\small] at (1.07,-.9) {$2$-$(4,3,2)$};
  \node[font=\small,text=foldgreen] at (1.07,-1.4) {cut-percolating};
\end{scope}
\end{tikzpicture}
\caption{Two three-point-block designs. Left: the Fano plane,
with its seven blocks drawn as the three sides, three medians,
and the circle; incidences occur only at the marked points.
Every closure line, the intersection of the blocks through two
points (see~\eqref{eq:closure-lines}), has three points. Its incidence bigraph
is not cut-percolating. Right: the incidence bigraph of all
three-subsets of a four-point set is the cube $Q_3$, a reflection
bigraph and hence cut-percolating. The colored line or star represents one block in each
picture; $A$ and $B$ are two of its incident points.
The classification also holds after every uniform twin blowup.}
\label{fig:design-comparison}
\end{figure}

\subsection{A correlation consequence of decorated H\"older}
We begin with a local consequence of H\"older. Apply the same
perturbation to two groups of edges, with parameters $s$ and $t$.
The logarithmic gap in H\"older is nonnegative and vanishes when
$s=t$. Its mixed second derivative is therefore constrained.
This gives the following correlation inequality.

Use the finite-state model of \eqref{eq:finite-model}, with a
strictly positive common kernel $W$ and positive activity vectors
on each target part. A real \emph{observable} is a function of the
assigned target states. Let $\EE_W$ denote expectation under the
normalized assignment measure, and write
$\Cov_W(X,Y)=\EE_W[XY]-\EE_W[X]\EE_W[Y]$ for covariance.
The Hessian of a function of $(s,t)$ is its matrix of second
partial derivatives. A real symmetric matrix $M$ is
\emph{positive semidefinite} if
\begin{equation}\label{eq:psd}
 z^{\mathsf T}Mz\ge0\qquad\text{for every real vector }z.
\end{equation}
A \emph{principal submatrix} retains the same selected row and
column indices; its determinant is a \emph{principal minor}.
Positive semidefiniteness forces every such minor to be nonnegative.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:cross-covariance}
Suppose $H$ is weakly norming, $E(H)=E_1\sqcup E_2$, and $F$ is a
real observable on a pair of target states. Under the common-kernel
model, put
\[
 X=\sum_{uv\in E_1}F(x_u,y_v),\qquad
 Y=\sum_{uv\in E_2}F(x_u,y_v).
\]
Then $\Cov_W(X,Y)\ge0$.
\end{lemma}
\begin{proof}
Let $Z(s,t)$ be the partition function with kernels $We^{sF}$
on $E_1$ and $We^{tF}$ on $E_2$. With
$p=|E_1|/|E(H)|$ and $q=1-p$, decorated H\"older gives
\[
 D(s,t):=p\log Z(s,s)+q\log Z(t,t)-\log Z(s,t)\ge0.
\]
Moreover $D(r,r)=0$ for all $r$. Its Hessian at the origin is
positive semidefinite and annihilates $(1,1)$: the second derivative
in that direction is zero, and a positive semidefinite matrix with
zero quadratic form on a vector annihilates that vector. Hence
the Hessian has the form $c\bigl(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\bigr)$
with $c\ge0$. The mixed derivative of $D$ is
$-\Cov_W(X,Y)$, so $c=\Cov_W(X,Y)$.
\end{proof}

There is a useful way to remove the centering. Partition the left
source vertices into $C_*$ and $D_*$. Choose a right target state
$j$ and replace it by two identical states $j^+,j^-$ of equal
half-weight. Let $\psi(j^+)=1$, $\psi(j^-)=-1$, and let $\psi=0$
on every other state. Apply Lemma~\ref{lem:cross-covariance} to
$F(x,y)=f(x)\psi(y)$ and to the edge partition determined by
$C_*,D_*$. Conditional on the unsplit state labels, the signs are
independent and centered. Thus $\EE X=\EE Y=0$, and terms from
different right source vertices vanish. Write $\xi_u$ for the target state of source vertex $u$.
The inequality becomes
\begin{equation}\label{eq:split-state}
 \sum_{z\in B(H)}\Pr(y_z=j)\,
 \EE\left[
  \left(\sum_{u\in N(z)\cap C_*}f(\xi_u)\right)
  \left(\sum_{u\in N(z)\cap D_*}f(\xi_u)\right)
  \,\middle|\, y_z=j\right]\ge0.
\end{equation}
Zero kernels are allowed by approximation.

\subsection{Deleted-root profile positivity}\label{sec:profile-model}
The correlation inequality concerns functions of target states.
For the design argument we need functions of \emph{neighborhood
profiles}: the labels seen by a point after its root block is
deleted. The next lemma makes this conversion. We state it for
general biregular bigraphs, since the analytic argument uses no
design structure.

\begin{definition}\label{def:profiles}
Let $G=(X,Y;E)$ be a connected twin-free biregular bigraph whose
automorphism group is transitive on $Y$. Fix $a,b\ge1$ and a
partition $X=C\sqcup D$. Choose a distinguished right vertex $v\in Y$, the \emph{root},
and delete all $b$ right
clones above $v$ from $G(a,b)$. Call the left classes in $N_G(v)$
\emph{inner}, and the remaining left classes \emph{outer}.

Use a finite right target alphabet, a set of target states $\mathcal J$,
a common right
activity vector, and a common nonnegative kernel $K$. Allow separate
common left activities for the inner and outer classes. They may
also use different finite left alphabets, treated as a disjoint
union for the common kernel. For each inner class $u$, define its
\emph{profile} $h_u\in\NN^{\mathcal J}$ to be the histogram of
target labels on all its remaining neighboring right clones. Its
total size is $b(\deg_G(u)-1)$. Every left clone in that class
has this same profile. Write $x_{u,i}$ for the target state of the
$i$-th left clone above $u$. The coordinate $h_u(j)$ counts right clones
with target label $j$ adjacent to $u$ after the deletion. Only
histograms of this fixed total size index the profile matrix.
\end{definition}
Figure~\ref{fig:deleted-root-profiles} illustrates the definition.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \coordinate (root0) at (0,.23);
  \coordinate (root1) at (0,-.23);
  \coordinate (u) at (3,1.35);
  \coordinate (w) at (3,-1.35);
  \coordinate (z) at (3.5,0);
  \coordinate (top0) at (6.3,1.58);
  \coordinate (top1) at (6.3,1.12);
  \coordinate (bottom0) at (6.3,-1.12);
  \coordinate (bottom1) at (6.3,-1.58);
  \begin{scope}[on background layer]
    \node[draw=foldgray,densely dotted,rounded corners=4pt,
      fill=foldgray!6,inner sep=9pt,fit=(root0)(root1)] {};
    \node[draw=foldblue!35,rounded corners=4pt,
      fill=foldblue!4,inner sep=8pt,fit=(top0)(top1)] {};
    \node[draw=foldblue!35,rounded corners=4pt,
      fill=foldblue!4,inner sep=8pt,fit=(bottom0)(bottom1)] {};
  \end{scope}
  \foreach \r in {root0,root1}{
    \draw[draw=foldgray!65,densely dotted,line width=.65pt] (\r)--(u);
    \draw[draw=foldgray!65,densely dotted,line width=.65pt] (\r)--(w);
    \node[part B,draw=foldgray!65] at (\r) {};
  }
  \foreach \r in {top0,top1}{
    \draw[fold edge] (u)--(\r);
    \draw[fold edge] (z)--(\r);
    \node[part B] at (\r) {};
    \node[font=\small,anchor=west] at ($(\r)+(.26,0)$) {$j_1$};
  }
  \foreach \r in {bottom0,bottom1}{
    \draw[fold edge] (w)--(\r);
    \draw[fold edge] (z)--(\r);
    \node[part B] at (\r) {};
  }
  \node[font=\small,anchor=west] at (6.56,-1.12) {$j_1$};
  \node[font=\small,anchor=west] at (6.56,-1.58) {$j_2$};
  \foreach \v in {u,w,z}
    \node[part A] at (\v) {};
  \node[font=\small,anchor=east] at (2.84,1.35) {$u\in C$};
  \node[font=\small,anchor=east] at (2.84,-1.35) {$w\in D$};
  \node[font=\small,anchor=south east] at (3.36,.03) {$z$};
  \node[font=\small,text=foldblue] at (3,2.12) {$h_u=(2,0)$};
  \node[font=\small,text=foldblue] at (3,-2.12) {$h_w=(1,1)$};
  \node[diagram label] at (0,.85) {root class};
  \node[font=\small,text=foldgray] at (0,-.85) {deleted};
  \node[diagram label] at (6.3,2.35) {remaining right clones};
  \node[font=\scriptsize,text=foldgray,anchor=north] at (3.5,-.13) {outer};
\end{tikzpicture}
\caption{Deleted-root profiles in $C_6(1,2)$. Dotted edges and
the two faded right vertices are removed together. The root
neighbors $u,w$ are inner classes, and $z$ is outer.
After assigning labels from $\mathcal J=\{j_1,j_2\}$ to the
remaining right clones, $h_u$ and $h_w$ record their label counts.
These are the profiles of Definition~\ref{def:profiles}.
For general multiplicities, all left twins above one base vertex
see the same profile.}
\label{fig:deleted-root-profiles}
\end{figure}

Let $Z_v$ denote the deleted-root partition function and $\EE_v$
its normalized expectation, with $\Pr_v$ the associated probability.
Define a symmetric profile matrix by
\begin{align}
 M_{h,h'}=\frac12\sum_{v\in Y}Z_v
 \sum_{\substack{u\in N(v)\cap C\\w\in N(v)\cap D}}
 \bigl(&\Pr_v(h_u=h,h_w=h')\notag\\
       &+\Pr_v(h_u=h',h_w=h)\bigr).
 \label{eq:profile-matrix}
\end{align}
If $Z_v=0$, its contribution means the unnormalized joint weight,
which is well-defined as a finite polynomial.

\begin{lemma}[Colored deleted-root profiles]\label{lem:profile-psd}
If $G(a,b)$ is weakly norming, then $M$ in
\eqref{eq:profile-matrix} is positive semidefinite for every such
finite model. Equivalently, for every real function $g$ on the
finite set of possible profiles,
\begin{equation}\label{eq:profile-q}
 \sum_{v\in Y}Z_v
 \sum_{\substack{u\in N(v)\cap C\\w\in N(v)\cap D}}
 \EE_v[g(h_u)g(h_w)]\ge0.
\end{equation}
\end{lemma}
\begin{proof}
We use three limits in order. First we remove the root class while
fixing the background model. Next, with that class removed, we
interpolate profile functions using rare rows and send their mass
to zero. Finally we separate the inner and outer alphabets and pass
to zero parameters. These are successive limits, not a joint limit.
Start with positive old kernels and activities; boundary cases
follow at the end.
If $|Y|=1$, twin-freeness and connectedness force $G=K_{1,1}$.
Then $X$ is a singleton, one of $C,D$ is empty, and $M=0$.
Assume henceforth that $|Y|\ge2$.

\emph{Deleting the entire right twin class.}
Duplicate each old left state $x$ into an ordinary state of activity
$\mu_x$ and a marked state of activity $t\mu_x$. Old right
columns ignore the mark. Add a right state $j$ of activity $t^{-c}$,
with kernel value $\ell_x^{1/b}$ on the marked copy of $x$ and
zero on its ordinary copy. Here $\ell_x>0$ is a prescribed inner
\emph{unary multiplier}, a factor depending only on the left state. Let $d$ be the degree of a right vertex in $G$,
and choose
\[
 0<c<\frac{a}{b(|Y|-1)}.
\]

Condition one named right clone above $v$ to have label $j$.
For a configuration, let $k_z$ be the number of $j$-clones above
each right class $z$, let $T=\{z\ne v:k_z>0\}$, and let $e$ be
the number of marked left clones beyond the ones forced by these
$j$-clones. Up to a common conditioning factor, its power of $t$ is
\begin{equation}\label{eq:marked-exponent}
 ad+a|N_G(T)\setminus N_G(v)|+e-c\sum_z k_z.
\end{equation}
If $T\ne\varnothing$, twin-freeness and equal right degrees imply
$|N_G(T)\setminus N_G(v)|\ge1$. Relative to the configuration
$k_v=b$, $T=\varnothing$, $e=0$, the exponent is larger by at least
$a-cb(|Y|-1)>0$. If $T$ is empty, either missing a $j$-clone at
$v$ or adding an unnecessary marked clone also strictly increases
the exponent. Therefore the unique leading family has all $b$
root clones at $j$, no other right clone at $j$, and exactly the
inner left clones marked.

As $t\downarrow0$, the conditional model converges to the model
with the whole root class deleted. Each inner clone acquires the
factor $\ell_x$, since its $b$ incident root entries contribute
$(\ell_x^{1/b})^b=\ell_x$. Outer activities remain $\mu_x$.
Apply \eqref{eq:split-state} to this new right state, with
$C_*,D_*$ the clone unions above $C,D$, and let the observable
on marked left states be an arbitrary function $f$ of their old
labels. Right transitivity of $G$ and clone symmetry make
$\Pr(y_z=j)$ equal for every right source clone before taking
the limit. Dividing out this positive common probability gives,
in the limit,
\begin{equation}\label{eq:deleted-raw}
 \sum_{v\in Y}\sum_{\substack{u\in N(v)\cap C\\w\in N(v)\cap D}}
 \EE_v\left[
    \left(\sum_{i=1}^a f(x_{u,i})\right)
    \left(\sum_{i=1}^a f(x_{w,i})\right)\right]\ge0.
\end{equation}
The sum over the $b$ clones of each root contributes a common
factor $b$, which has also been divided out.
All $Z_v$ are equal, including when inner and outer activities
differ. To see this, an automorphism of $G$ taking $v$ to $v'$
takes $N(v)$ to $N(v')$ and its complement to the corresponding
complement. Lift it to the clones, retaining each clone index.
It gives a weight-preserving bijection of assignments between the
two deleted-root backgrounds: the kernel and right activities are
common, and the left activity vectors are common within the inner
and outer sets separately. The two vectors need not agree with
each other. The source coloring occurs only in the observable sums,
so this automorphism need not preserve $C,D$.
Multiplying \eqref{eq:deleted-raw} by the common positive partition
function gives its unnormalized version.

\emph{Interpolating an arbitrary profile function.}
For a positive deleted-root background, the conditional partition
factor of one inner left clone with profile $h$ is
\[
 Z(h)=\sum_x\mu_x\ell_x\prod_{j\in\mathcal J}K(x,j)^{h_j}>0.
\]
Recall that a kernel row records its values at all right target
states. Add finitely many \emph{rare} left rows, whose activities
will tend to zero, with strictly positive row vectors
$w_i=(w_{i,j})_{j\in\mathcal J}$, masses $\rho c_i$ with $c_i>0$,
and inner multipliers one. In this proof $O(\rho^d)$ means a
quantity bounded by a constant times $\rho^d$ as $\rho\downarrow0$,
with the finite background and the chosen rare rows fixed. Let $f$
be zero on old rows and equal to $f_i\in\RR$ on rare row $i$.
Write $w_i^h=\prod_j w_{i,j}^{h_j}$,
$B(h)=\sum_i c_i f_iw_i^h$, and $S(h)=\sum_i c_iw_i^h$.
The exact conditional mean and its expansion are
\[
 \EE[f(x)\mid h]
 =\frac{\rho B(h)}{Z(h)+\rho S(h)}
 =\rho\frac{B(h)}{Z(h)}+O(\rho^2).
\]
There are finitely many profiles and $\min_h Z(h)>0$.
The error is therefore uniform over all profiles for this fixed model.
The functions $h\mapsto w^h$ with $w$ strictly positive span all
functions on the finite profile set. Otherwise a nonzero linear
combination of distinct monomials would vanish on the open positive
orthant, that is, the open set of vectors with all coordinates
positive. A nonzero polynomial cannot vanish on this open set. Choose the rows and
coefficients so that $\sum_i c_i f_i w_i^h=Z(h)g(h)$ for all $h$.

Given all right labels, the left clones are independent. In
particular, the two distinct classes $u\in C,w\in D$ in
\eqref{eq:deleted-raw} have conditional product mean
\[
 a^2\rho^2g(h_u)g(h_w)+O(\rho^3).
\]
The $O(\rho^3)$ error is uniform over the finitely many profiles,
roots, and source pairs. The marginal background on right labels
changes by $O(\rho)$ uniformly over its finite assignment set,
since its weights are polynomials and its normalization is positive
at $\rho=0$. Choose the rows and interpolation coefficients before
varying $\rho$. For each fixed $\rho>0$, the preceding root-class
limit gives the deleted-root inequality. Now divide its unnormalized
form by $a^2\rho^2$ and let $\rho\downarrow0$.
This proves \eqref{eq:profile-q}
for positive backgrounds with inner activities $\mu_x\ell_x$
and outer activities $\mu_x$.

\emph{Independent alphabets and zero entries.}
To give inner and outer classes disjoint alphabets, assign each
desired inner state activity $\eta m_x$ and multiplier
$\eta^{-1}$; assign each outer state activity $m_x$ and
multiplier zero. For each fixed $\eta>0$, first approach the zero multiplier from
positive values, after taking the root-class and rare-row limits.
Then let $\eta\downarrow0$. Inner states retain their desired
effective activities, while their outer activities vanish; outer
states have zero inner activity. This realizes arbitrary inner and
outer activity vectors on disjoint alphabets. The unnormalized
entries of $M$ are finite polynomials in the effective activity
vectors and kernel entries. A final continuity argument therefore
extends the inequality to all nonnegative finite models, including
zero partition functions. The earlier error bounds are asserted
only for each fixed positive model; no uniformity in these final
boundary limits is needed. This proves the lemma.
\end{proof}

\begin{example}[A two-profile witness for the Fano plane]\label{ex:fano-profile}
Let $(X,\mathcal B)$ be the Fano plane, $G$ its incidence bigraph,
and $V_0$ a target line with distinct points $A,B$.
Here \emph{lines} are the design's three-point blocks.
The \emph{incidence kernel} is $K(x,J)=1$ if $x\in J$ and zero
otherwise. Take $C=\{A\}$
and $D=X\setminus C$. Use inner target alphabet $V_0$, outer
alphabet $X\setminus V_0$, right alphabet
$\mathcal B\setminus\{V_0\}$, and the incidence kernel,
with all activities one. Let $p_A$ record $b$ copies of
each of the two lines in $N(A)\setminus\{V_0\}$, and define
$p_B$ similarly.

Two different inner source classes cannot both have profile $p_A$.
Their left clones would all be at $A$, since the two target lines
in that profile intersect only at $A$. Any nonroot source line
through one class meets any nonroot line through the other at an
outer source point. Their target lines must therefore contain both
$A$ and a common point outside $V_0$, forcing them to coincide.
All target lines in both profiles would be equal, contrary to
the two distinct lines in $p_A$. The same argument applies to $p_B$.

Thus the two diagonal entries are zero. The identity assignment
at source root $V_0$ contributes to the off-diagonal entry, so
the principal submatrix is
\[
 \begin{pmatrix}0&c\\c&0\end{pmatrix},
 \qquad c>0.
\]
It has negative determinant. Since the Fano plane is
flag-transitive, Lemma~\ref{lem:profile-psd} applies under a
weak-norming assumption and excludes every $G(a,b)$.
\end{example}

\subsection{A two-profile minor in a design}
We now choose the finite model that will test a design. The two
profiles belong to two target points $A,B$ on a root block $V_0$.
Give both points a small activity $\varepsilon$. Then the identity
assignment contributes to the off-diagonal entry at order
$\varepsilon^{2a}$. If the corresponding diagonal entry has higher
order, a $2$-by-$2$ principal minor is negative. The rest of the
proof determines what a diagonal assignment of order
$\varepsilon^{2a}$ would force.

Let $\mathcal D=(X,\mathcal B)$ be a design with the parameters of
Theorem~\ref{thm:designs}, in the notation of
Definition~\ref{def:design}. Every point lies in
\[
 r=\frac{\lambda(v-1)}{k-1}>\lambda
\]
blocks. Its incidence bigraph $F$ is connected and biregular. It is
twin-free: distinct points have only $\lambda<r$ common blocks,
and distinct blocks are distinct point sets.

Assume that $F(a,b)$ is weakly norming. Its known necessary
part-preserving edge transitivity descends through the canonical
twin classes to $F$. Hence the design is flag-transitive; in
particular its block part is transitive. Lemma~\ref{lem:profile-psd}
applies.

Fix a partition $X=C\sqcup D$, a target block $V_0$, and distinct
points $A\in V_0\cap C$, $B\in V_0\cap D$. The deleted-root
model uses inner target alphabet $V_0$, outer alphabet
$X\setminus V_0$, right alphabet $\mathcal B\setminus\{V_0\}$,
and the incidence kernel. All activities are one, except that
the inner points $A,B$ have activity $\varepsilon>0$.

Let $p_A$ contain $b$ copies of each block in
$N(A)\setminus\{V_0\}$, and define $p_B$ analogously. The profiles
are distinct. If an inner source class has profile $p_A$, every
one of its left clones is at $A$: after restoring the deleted root class with every clone labeled
$V_0$, a \emph{virtual root block}, its target point is incident with every member
of $N(A)$, and equal point degrees and twin-freeness force that
point to be $A$. The same holds for $p_B$ and $B$.

The assignment sending every point clone to its base point and
every nonroot block clone to its base block, at source root $V_0$,
contributes to the off-diagonal entry for the source pair $A,B$.
Consequently, for some constant $c_0>0$ independent of
$\varepsilon$,
\begin{equation}\label{eq:minor-orders}
 M_{p_A,p_B}\ge c_0\varepsilon^{2a},\qquad
 M_{p_B,p_B}=O(\varepsilon^{2a}).
\end{equation}
If no $p_A,p_A$ assignment has degree exactly $2a$ in
$\varepsilon$, then
$M_{p_A,p_A}=O(\varepsilon^{2a+1})$. The determinant of this
two-profile principal submatrix is then negative for small
$\varepsilon$, contradicting Lemma~\ref{lem:profile-psd}.

Call an assignment contributing at degree exactly $2a$ in
$\varepsilon$ a \emph{minimal assignment}. We record what it would entail.
At some source root $V$, there would be distinct classes
$u\in V\cap C$, $w\in V\cap D$ all of whose clones are at $A$.
All other point clones would avoid $A,B$. Selecting one actual
target image from each point class gives a map $f:X\to X$ with
\begin{equation}\label{eq:collapse-fibers}
 f^{-1}(A)=\{u,w\},\qquad f^{-1}(B)=\varnothing.
\end{equation}
Select actual target images of all block classes as well, and
restore a virtual root row $V\mapsto V_0$. This gives an
incidence-preserving map $h$ with point restriction $f$.

More information comes from the clone counts on $N(u)$. Divide
these counts by $b$ to form a matrix $P$ with rows $N(u)$ and
columns $N(A)$; the virtual root row has its single entry at
$V_0$. Every row and column sum is one because the prescribed
profile contains exactly $b$ copies of every nonroot column.
Thus $P$ is \emph{doubly stochastic}: its entries are nonnegative
and each row and column sums to one. Complete adjacency between
clone classes implies
\begin{equation}\label{eq:transport-compatible}
 P_{E,J}>0\quad\Longrightarrow\quad f(x)\in J
 \quad\text{for every }x\in E.
\end{equation}
The selected image of each block in $N(u)$ can be chosen from
its positive columns.

\subsection{Closure lines and saturated transport}\label{sec:closure-lines}
For distinct points $u,x$, put
\begin{equation}\label{eq:closure-lines}
 S_x^u=N(u)\cap N(x),\qquad
 L(u,x)=\{z\in X:S_x^u\subseteq N(z)\}.
\end{equation}
Thus $S_x^u$ is the set of blocks through both points and $L(u,x)$
is their intersection, called the \emph{closure line}.
Each $S_x^u$ has size $\lambda$. If $z,t$ are distinct members
of $L(u,x)$, then the $\lambda$ defining blocks contain both,
and therefore $N(z)\cap N(t)=S_x^u$. It follows that
$L(z,t)=L(u,x)$. These \emph{closure lines} form a linear space:
every pair belongs to a unique line, and distinct lines meet in
at most one point. Any design block containing two points of a
closure line contains the entire line. Call a line \emph{thick}
if it has at least three points, and \emph{thin} if it has two.

For $x\notin\{u,w\}$, \eqref{eq:collapse-fibers} gives
$f(x)\ne A$. By \eqref{eq:transport-compatible}, the $\lambda$
rows in $S_x^u$ send all their mass to the $\lambda$ columns in
$S_{f(x)}^A$. The latter columns have total capacity $\lambda$,
so they are saturated and no other row can send mass to them.
Hence
\begin{equation}\label{eq:saturation}
 P_{E,J}>0\quad\Longrightarrow\quad
 \bigl(E\in S_x^u\ \Longleftrightarrow\ J\in S_{f(x)}^A\bigr).
\end{equation}
In particular, distinct source patterns $S_x^u,S_y^u$ have
distinct target patterns $S_{f(x)}^A,S_{f(y)}^A$. If the latter
sets were equal, their saturated preimages would be equal.

\begin{lemma}[A collapse creates a thin flag]\label{lem:thin-flag}
Any minimal assignment described in
\eqref{eq:collapse-fibers}--\eqref{eq:transport-compatible}
produces a target flag $(A,J)$ such that every closure line
through $A$ contained in $J$ has size two.
\end{lemma}
\begin{proof}
Choose a block $E$ containing $w$ but not $u$, using $r>\lambda$.
Its $k-1$ other points lie on distinct closure lines through $u$.
Otherwise $E$ would contain two points on such a line and hence
the whole line, including $u$. Their patterns $S_x^u$ are thus
distinct. By \eqref{eq:saturation}, their images lie on $k-1$
distinct closure lines through $A$.

The block $J=h(E)$ contains $A=f(w)$ and all these $k-1$ images,
which are distinct and different from $A$. They exhaust its $k$
points. If a closure line through $A$ in $J$ had a third point,
that point would be one of these images and would duplicate an
already represented closure line. This contradicts their distinctness.
\end{proof}

If the design has any thick line, a defining block and a point on
that line give a flag whose block contains a thick line through
its point. Flag transitivity forces this property at every flag,
contrary to Lemma~\ref{lem:thin-flag}. Thus no minimal assignment
exists. Choose any two distinct target points in a block and any
partition placing them in opposite classes. The minor
\eqref{eq:minor-orders} contradicts weak norming. We conclude:
under our weak-norming assumption, every closure line has size two.
Equivalently, for fixed $u$ the patterns $S_x^u$, $x\ne u$, are
all distinct.

\subsection{Thin closure lines force a point transposition}
Two-point closure lines alone do not force a complete design.
For example, complementing the seven blocks of the Fano plane
gives a $2$-$(7,4,2)$ design. Two distinct complemented blocks
intersect in two points, so every closure line has size two.
The additional information comes from the collapse assignment
forced by profile positivity. We now show that it produces a
point transposition preserving all blocks.

Suppose now that all closure lines have size two and that a
minimal assignment exists. By \eqref{eq:saturation}, $f$ is
injective outside $\{u,w\}$. Together with
\eqref{eq:collapse-fibers}, this gives a bijection
\begin{equation}\label{eq:outside-bijection}
 f:X\setminus\{u,w\}\longrightarrow X\setminus\{A,B\}.
\end{equation}

Distinct target blocks through $A$ are distinguished by their
incidence with $X\setminus\{A,B\}$. Indeed, two equal-sized sets
both containing $A$ cannot become identical after deleting $B$
unless they were identical already. By
\eqref{eq:saturation}--\eqref{eq:outside-bijection}, all positive
columns of any row of $P$ have the same such signature. Each row
therefore has only one positive column. Since $P$ is doubly
stochastic, it is a \emph{permutation matrix}, with one entry one
in each row and column and all others zero. All right classes in
$N(u)$ are monochromatic, meaning that every clone in a class
has the same target label, and $h$ maps $N(u)$ bijectively to $N(A)$.

\begin{lemma}\label{lem:design-transposition}
For a minimal assignment in a design with only two-point closure
lines, the transposition $(u\ w)$ preserves the entire block family.
\end{lemma}
\begin{proof}
Change only $f(w)=A$ to $\pi(w)=B$. By
\eqref{eq:outside-bijection}, the resulting map $\pi$ is a point
permutation, with $\pi(u)=A$.

There are $r-\lambda$ blocks through $u$ avoiding $w$. On such
a block $E$, $f$ is injective, so the $k$ points of $f(E)$ exhaust
the image block $h(E)$. Thus $h(E)=f(E)=\pi(E)$ is a block through
$A$ avoiding $B$. The star bijection shows that these images
exhaust all $r-\lambda$ target blocks through $A$ avoiding $B$.
The remaining $\lambda$ blocks through both $u,w$ map bijectively
to the target blocks through both $A,B$. Their image point sets
have $k-1$ points and avoid $B$, so in that case
$h(E)=f(E)\cup\{B\}=\pi(E)$ as well.

For a block $E'$ through $w$ avoiding $u$, $f$ is again injective
on its point set. Therefore
$h(E')=f(E')=\pi(u\ w)(E')$. These $r-\lambda$ images are
distinct and exhaust the same target family through $A$ avoiding
$B$. Pairing the two image families shows that for every block
$E$ through $u$ avoiding $w$, the set $(u\ w)(E)$ is a block
through $w$ avoiding $u$. The transposition exchanges these two
families, and fixes every block containing both points or neither.
It preserves all blocks.
\end{proof}

The corresponding involution of the incidence bigraph is a genuine
atomic fold. Its nonfixed subgraph consists of two disjoint stars,
centered at $u,w$, whose leaves are the blocks containing exactly
their respective center. The two stars are exchanged. The
following argument needs only the design automorphism, but this
observation explains its connection with the main theorem.

\subsection{A binary partition forces the complete design}
Let $T\le\Aut(\mathcal D)$ be generated by all point
transpositions preserving the design. Suppose $T$ has at least
two point orbits. Choose one orbit $C$ and put $D=X\setminus C$.
Since $\lambda\ge1$, there is a target block $V_0$ containing
$A\in C$ and $B\in D$.

Apply the colored profile matrix with this partition and these
target profiles. Any minimal $p_A,p_A$ assignment must collapse
a source pair $u\in C,w\in D$. By
Lemma~\ref{lem:design-transposition}, $(u\ w)\in T$, contrary
to their different $T$-orbits. Thus no minimal assignment exists,
and the two-profile determinant from
\eqref{eq:minor-orders} is negative. Weak norming forces $T$
to be transitive.

Form a graph on $X$ whose edges are the pairs whose transpositions
preserve the design. Its components are exactly the $T$-orbits.
Transpositions on the edges of a connected graph generate the
full symmetric group: swaps along a path generate a transposition
between its endpoints. Therefore $T=\Sym(X)$. The nonempty block
family is invariant under $\Sym(X)$ and consists of $k$-sets,
so it must be all of $\binom{X}{k}$.

\begin{proof}[Proof of Theorem~\ref{thm:designs}]
If $F(a,b)$ cut-percolates, it is weakly norming by \cite{CL}.
The preceding argument then forces
$\mathcal B=\binom{X}{k}$.

Conversely, suppose $\mathcal B=\binom{X}{k}$. Take
$W=\Sym(v)$ with its standard type-$A_{v-1}$ simple system.
The stabilizers of $\{1\}$ and $\{1,\ldots,k\}$ are standard
parabolic subgroups, and their orbit pairs are exactly incidences
between singletons and $k$-subsets. Thus $F$ is reflection.
As $F(a,b)=F\otimes K_{a,b}$, every indicated blowup is reflection.
The known reflection-to-cut-percolation implication of \cite{CL}
shows that this blowup cut-percolates and is weakly norming.
The preceding analytic argument shows that weak norming forces
the design to be complete. Thus completeness implies reflection,
reflection implies cut-percolation, cut-percolation implies weak
norming, and weak norming implies completeness. This proves all
the claimed equivalences independently of
Theorem~\ref{thm:classification}.
\end{proof}

\Needspace{8\baselineskip}
\begin{corollary}\label{cor:symmetric-design}
For a nontrivial simple symmetric $2$-$(v,k,\lambda)$ design,
its incidence bigraph and every uniform twin blowup are
cut-percolating exactly when $k=v-1$, equivalently $\lambda=k-1$.
The same criterion holds for weak norming.
These incidence bigraphs are the \emph{crown graphs}:
$K_{v,v}$ with a perfect matching deleted, that is, with $v$
disjoint edges covering all vertices removed.
\end{corollary}
\begin{proof}
The complete design has $\binom vk$ blocks. Under $2\le k<v$,
$\binom vk=v$ holds exactly at $k=v-1$. In a symmetric design
$r=k$, so $k(k-1)=\lambda(v-1)$ and the stated parameter
equivalence follows.
\end{proof}

A \emph{finite projective plane of order $q$} is a symmetric
$2$-$(q^2+q+1,q+1,1)$ design. The Fano plane is the order-two
example used above.

\begin{corollary}\label{cor:planes}
The incidence bigraph of a finite projective plane of order
$q\ge2$, and every uniform twin blowup of it, is not
cut-percolating and is not weakly norming.
\end{corollary}
\begin{proof}
Its parameters are $v=q^2+q+1$, $k=q+1$, and $\lambda=1$.
For $q\ge2$ one has $k\ne v-1$, so
Corollary~\ref{cor:symmetric-design} excludes both properties.
\end{proof}

\subsection{The fold group and the exact one-sided obstruction}
\label{sec:design-fold-group}
There is a complementary combinatorial description of the folds
of every design in Definition~\ref{def:design}, regardless of
whether it is weakly norming. The incidence spectrum puts all
atomic folds into the ordinary permutation representation on
points. The result below needs only Lemma~\ref{lem:atomic}; it
does not use the structural classification or the analytic
argument above. The \emph{minimum left image size} is the least
number of point vertices remaining in the image of a word of
oriented folds, as in Definition~\ref{def:left-percolation}.
Assume throughout this subsection that $2\le k<v$ and
$\lambda\ge1$.
Write $G$ for the incidence bigraph of the design. The point
subspace $\mathbf1_X^\perp$ below consists of real functions on
$X$ whose values sum to zero.

For a concrete example, partition sixteen points into four
classes of four and take every block choosing two points in
each of three classes. Swapping two points in one class always
preserves the blocks, but swapping points from different classes
does not. The fold group is the product of the four within-class
symmetric groups, and its minimum left image size is four.
Figure~\ref{fig:design-fold-classes} also shows the support family
used in the following subsection to recover the full
automorphism group.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \foreach \i in {0,1,2,3}{
    \pgfmathsetmacro{\x}{1.75*\i}
    \draw[foldgray,rounded corners=3pt] (\x-.56,-.6) rectangle (\x+.56,.6);
    \foreach \j/\u/\v in {0/-.23/.23,1/.23/.23,2/-.23/-.23,3/.23/-.23}{
      \ifnum\i<3
        \ifnum\j<2
          \node[circle,draw=foldorange,fill=foldorange,inner sep=0pt,minimum size=5.5pt] at (\x+\u,\v) {};
        \else
          \node[part B] at (\x+\u,\v) {};
        \fi
      \else
        \node[part B] at (\x+\u,\v) {};
      \fi
    }
    \node at (\x,-.91) {$X_{\the\numexpr\i+1\relax}$};
  }
  \node[align=center] at (2.625,1.15) {one block: two points in each\\of three classes};
  \node[align=center] at (2.625,-1.65) {folds act within classes\\minimum point image: four};
  \draw[diagram arrow] (6.15,0) -- (7.65,0);
  \node[align=center,font=\footnotesize] at (6.9,.69) {retain the\\support};
  \foreach \i/\x/\y in {0/8.4/.45,1/9.65/.45,2/8.4/-.45,3/9.65/-.45}{
    \ifnum\i<3
      \node[circle,draw=foldorange,fill=foldorange,inner sep=0pt,minimum size=7pt] at (\x,\y) {};
    \else
      \node[part B,minimum size=7pt] at (\x,\y) {};
    \fi
    \node[font=\footnotesize] at (\x,\y-.27) {$X_{\the\numexpr\i+1\relax}$};
  }
  \node[align=center] at (9.025,1.15) {all three-subsets\\of four classes};
  \node[align=center] at (9.025,-1.65) {the support automorphisms\\permute the four classes};
\end{tikzpicture}
\caption{Partition sixteen points into four classes of four,
and take all blocks choosing two points in each of three classes.
This is the $2$-$(16,6,108)$ design from
\cite[Construction~4.2]{ADP} with $(e_1,e_2;k)=(4,4;6)$.
Its incidence bigraph has $880$ vertices. Its fold group is
$\Sym(4)^4$, so folds leave at least one point image per class
(Theorem~\ref{thm:design-fold-group}). Retaining only which
classes a block meets gives the complete three-subset design on
four classes. Recovering both levels shows that the full design
automorphism group is $\Sym(4)\wr\Sym(4)$, acting independently
within classes and permuting the classes
(Theorem~\ref{thm:nested-aut}). The orange points indicate one block
and its support.}
\label{fig:design-fold-classes}
\end{figure}

Call distinct points $x,y$ \emph{exchangeable} if their
transposition, fixing every other point, preserves $\mathcal B$.
Declare every point exchangeable with itself. This is an
equivalence relation: conjugating $(x\ y)$ by $(y\ z)$ gives
$(x\ z)$. Let $X_1,\ldots,X_c$ be its classes.

\begin{theorem}\label{thm:design-fold-group}
The atomic folds of $G$ are exactly the automorphisms induced
by transpositions of exchangeable points. In particular, as
an action on the points and their blocks,
\[
 \Fold(G)=\mathfrak S_{X_1}\times\cdots\times\mathfrak S_{X_c},
\]
where $\mathfrak S_{X_i}$ means all permutations within $X_i$,
fixing the other points. For every uniform twin blowup $G(a,b)$,
the minimum possible image size of its left (point) part under
a word of oriented folds is exactly $c$.
\end{theorem}

\begin{proof}
Every point has degree $r=\lambda(v-1)/(k-1)$ and every block
has degree $k$. Let $N$ be the point--block incidence matrix,
with entry one for an incidence and zero otherwise. Then
\[
 NN^{\mathsf T}=(r-\lambda)I+\lambda J,
\]
where $I$ is the identity and $J$ the all-ones matrix. Since
$k<v$, we have $r>\lambda$. On the point subspace
$\mathbf1_X^{\perp}$ the matrix $NN^{\mathsf T}$ is the positive
scalar $r-\lambda$. On the constants its eigenvalue is $rk$.

Put $\theta$ for the smaller root of
\[
 (r-\theta)(k-\theta)=r-\lambda.
\]
It lies strictly between zero and $\min\{r,k\}$. The Fiedler eigenspace, the lowest nonconstant Laplacian
eigenspace from Section~\ref{sec:spectral-setup}, is exactly
\[
 \left\{\left(u,\frac{N^{\mathsf T}u}{k-\theta}\right):
                 u\in\mathbf1_X^{\perp}\right\}.
\]
Indeed, the two nonconstant eigenvalue branches come from
that quadratic equation; its larger root exceeds
$\max\{r,k\}$. The remaining eigenvalues are $0,r+k$ on
the constant vectors and possibly $k$ on $\ker N$.
Restriction to the point coordinates thus identifies the
Fiedler representation of every graph automorphism with
its ordinary permutation action on $\mathbf1_X^{\perp}$.
That action is faithful, meaning that only the identity acts
as the identity: fixing every point fixes every
block because the design is simple.

Lemma~\ref{lem:atomic} says an atom acts as a reflection
or the identity on this space. It cannot act as the identity
by faithfulness. An involutive point permutation has one
negative direction on $\mathbf1_X^{\perp}$ for each disjoint
point transposition in its cycle decomposition. Hence an
atom must transpose exactly two points.

Conversely, if $(x\ y)$ preserves the design, the moved
vertices of the induced incidence automorphism are $x,y$
and the blocks containing exactly one of them. The moved
subgraph consists of two exchanged stars, centered at $x,y$.
Both stars have $r-\lambda>0$ leaves. Thus this automorphism
is an atomic fold. All permutations within each exchangeability
class are generated by these transpositions, giving the formula.

Corollary~\ref{cor:all-twins}, whose group formula needs no
cut-percolation assumption, shows that every fold
of $G(a,b)$ preserves the union of left clones above each
$X_i$. No word can merge points from different classes, so
its left image has at least $c$ vertices. In the base graph,
orient transposition folds within $X_i$ toward one selected
point to collapse that class. Lift these folds while retaining
clone indices; then collapse the remaining clones by twin
transpositions. This attains exactly one image vertex per
class, hence $c$.
\end{proof}

\begin{corollary}\label{cor:design-left-exact}
For every such design and every $a,b\ge1$, the following are
equivalent: left cut-percolation of $G(a,b)$; transitivity of
its fold group on the point part; completeness of the design.
\end{corollary}
\begin{proof}
The first two properties both mean $c=1$. Then all point
transpositions preserve the design, so the full symmetric
group preserves it. This group is transitive on the $k$-subsets;
the nonempty block family must contain them all. Conversely,
a complete design has every transposition, so $c=1$.
\end{proof}

\begin{corollary}\label{cor:design-no-atoms}
If $\lambda=1$ and $k\ge3$, the base incidence bigraph has no
nonidentity fold. The same holds for every incomplete symmetric
two-design, where symmetric means $|\mathcal B|=v$.
\end{corollary}
\begin{proof}
In a Steiner two-design, meaning $\lambda=1$, a point transposition
$(x\ y)$ would take a block containing $x$ but not $y$ to a
different block sharing $k-1\ge2$ points. Those common points
would occur together twice, contradicting $\lambda=1$.

For a symmetric design, $r=k$ and $N$ is square and invertible.
The induced point and block permutation matrices are conjugate
by $N$, so a point transposition would move exactly two blocks.
They differ only in exchanging $x,y$ and thus intersect in
$k-1$ points. Distinct blocks in a symmetric design meet in
$\lambda$ points, so $\lambda=k-1$. The parameter identity
$k(k-1)=\lambda(v-1)$ gives $k=v-1$, the complete design.
Apply Theorem~\ref{thm:design-fold-group} in both cases.
\end{proof}

\subsection{An automorphism question for nested designs}
\label{sec:nested-designs}
The exchangeability classes also recover a prescribed partition
without knowing it in advance. Repeating this operation recovers
an entire nested chain. Amarra, Devillers, and Praeger
\cite[Problem~2]{ADP} asked whether the full automorphism group
of their flag-transitive two-designs is the iterated wreath
product used in their construction. They proved this for chains
of length two and three. We give the equality for all lengths.
The reconstruction itself applies to a larger class of set
families and needs no two-design assumption.

\paragraph{Recovering a nested partition.}
Let $s\ge1$, and let $e_1,\ldots,e_s$ and
$t_1,\ldots,t_s$ be integers with
\[
                  2\le t_i<e_i \quad (1\le i\le s).
\]
Put $X=[e_1]\times\cdots\times[e_s]$, where
$[e]=\{1,\ldots,e\}$. For $0\le i\le s$, the partition $\mathcal C_i$ fixes
the coordinates $i+1,\ldots,s$, so its classes have size
$c_i=\prod_{j=1}^i e_j$. Set $y_0=1$ and
$y_i=\prod_{j=1}^i t_j$. Let $\mathcal B(e;t)$ be all
$y_s$-element subsets $B\subseteq X$ such that
\[
         |B\cap C|\in\{0,y_i\}
       \quad(C\in\mathcal C_i,\ 0\le i\le s).
\]
Equivalently, at the top choose $t_s$ of the $e_s$ classes;
inside each chosen class choose $t_{s-1}$ children, and continue
independently to the bottom. The group preserving the partition
chain is the iterated imprimitive wreath product
$W=\Sym(e_1)\wr\cdots\wr\Sym(e_s)$: arbitrary permutations
within each bottom class, together with arbitrary permutations
of sibling classes at every level. Every element of $W$ preserves
$\mathcal B(e;t)$.

\begin{theorem}\label{thm:nested-aut}
Every permutation of $X$ preserving $\mathcal B(e;t)$ preserves
the whole partition chain. In particular,
\[
                  \Aut(X,\mathcal B(e;t))=W.
\]
\end{theorem}
\begin{proof}
For $s=1$ the family consists of all $t_1$-subsets and has
automorphism group $\Sym(e_1)$. Assume $s\ge2$.
The exchangeability relation defined above makes sense for any
nonempty set family, with the same conjugation proof. It is
invariant under every automorphism of that family.

For our family, its classes are exactly $\mathcal C_1$.
Every transposition within such a class preserves the family,
because it does not change any of the required intersection
sizes. Now let $x,y$ be in different bottom classes $C,D$.
There is a member of $\mathcal B(e;t)$ meeting both $C,D$:
at the first parent containing them, choose both relevant
children, which is possible because every $t_i\ge2$; continue
the required choices above and below that parent.
Within $C$ choose its $t_1$ points to contain $x$, and within
$D$ choose them to avoid $y$, which is possible since
$t_1<e_1$. The resulting block $B$ has $x\in B$, $y\notin B$,
and meets both classes in $t_1$ points. Its image under
$(x\ y)$ meets $C$ in $t_1-1$ points. Since
$1\le t_1-1<t_1$, that image is not a block. Thus $x,y$
are not exchangeable.

Consequently every automorphism preserves $\mathcal C_1$.
For each block retain only its \emph{support}, the set of
bottom classes it meets. The resulting family on
the $\mathcal C_1$-classes is precisely
$\mathcal B((e_2,\ldots,e_s);(t_2,\ldots,t_s))$.
Conversely, every support in this family and every independent
choice of $t_1$ points within its classes give an original block.
Thus the kernel of the induced automorphism action is
$\Sym(e_1)^{\prod_{i=2}^s e_i}$, and every support-family
automorphism lifts by arbitrary bijections of the bottom classes.
Apply induction to the support family. It recovers all the remaining levels and
gives the stated iterated wreath product.
\end{proof}

\paragraph{The published design problem.}
In Construction~4.2 of \cite{ADP}, set
$v=\prod_i e_i$, choose $1<k<v$, and put
\[
        y_i=1+\frac{k-1}{v-1}(c_i-1),\qquad y_0=1.
\]
The arithmetic hypotheses there imply, by \cite[Lemma~4.1]{ADP},
that all ratios $t_i=y_i/y_{i-1}$ are integers with
$1<t_i<e_i$. Lemma~3.2 of \cite{ADP} identifies the orbit of the
specified generating block under $W$ with all the sets
having the required intersection sizes. This is exactly
the family in Theorem~\ref{thm:nested-aut}. Hence:

\begin{corollary}\label{cor:adp-aut}
For every two-design $\mathcal D^{\mathrm{ft}}(e;k)$ in
\cite[Construction~4.2]{ADP},
\[
 \Aut(\mathcal D^{\mathrm{ft}}(e;k))
       =\Sym(e_1)\wr\cdots\wr\Sym(e_s).
\]
Thus the equality in \cite[Problem~2]{ADP} holds for every chain length.
\end{corollary}

For a two-design in this construction, the first partition is
also the point-orbit partition of its fold group by
Theorem~\ref{thm:design-fold-group}. The fold group is therefore
$\Sym(e_1)^{v/e_1}$, and its minimum left image size is $v/e_1$,
including uniform twin blowups. Thus these known designs provide
explicit examples with many stable point classes, although
the full automorphism group is flag-transitive.

\section{Some consequences of the classification}\label{app:consequences}
The classification turns questions about degrees and short cycles
into restrictions on finite Coxeter diagrams. We record a rank
bound, a finiteness criterion, the intrinsic fold group, and
three explicit lists. The positive
examples in the lists were already known to Conlon and Lee
\cite{CL}; the new deduction is that the lists are exhaustive
under their stated hypotheses. These statements concern
cut-percolating bigraphs, not all weakly norming bigraphs.

We use the Coxeter diagram and rank from
Section~\ref{sec:reflection-bigraphs}. The finite irreducible
diagrams have the following standard names \cite{Humphreys}.
The diagram $A_r$ is a path with all labels three; $B_r$ is
a path with one terminal label four; $D_r$ has three paths of
lengths $1,1,r-3$ meeting at one node, with all labels three.
The diagrams $E_6,E_7,E_8$ instead have path lengths $1,2,r-4$.
The diagram $F_4$ is a four-node path with labels $3,4,3$;
$H_3,H_4$ have a terminal label five and all other labels three.
Finally, $I_2(m)$ consists of two nodes joined with label $m$.
An isolated node is $A_1$.

The standard parabolic intersection identity is
$W_I\cap W_J=W_{I\cap J}$ \cite{Humphreys}. The subgroup index $[U:V]$ is the
number of cosets of $V$ in $U$. Our reflection presentations have
$S=I\cup J$, as required in Definition~\ref{def:reflection}.
Any entire diagram component in $I\cap J$
cancels from both coset spaces. We call a presentation with
these components removed \emph{effective}.

\subsection{Degree bounds and finiteness}\label{sec:degree-finiteness}
Degrees $(a,b)$ mean that every left vertex has degree $a$ and
every right vertex has degree $b$.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:parabolic-min-index}
If $(W,S)$ is irreducible of rank $r$ and $T\subsetneq S$, then
$[W:W_T]\ge r+1$.
\end{lemma}
\begin{proof}
In the real reflection representation, choose a nonzero point
$x$ in the closed fundamental chamber with stabilizer exactly
$W_T$: take a point on the walls indexed by $T$ and strictly
inside all other walls. Its orbit has $[W:W_T]$ points.
The linear span of the orbit is a nonzero invariant subspace,
so it is all of $\mathbb R^r$ by irreducibility. The sum of the
orbit points is invariant under $W$ and hence zero. Therefore
these spanning points are linearly dependent, and their number
is at least $r+1$.
\end{proof}

\begin{theorem}[Rank bound and degree finiteness]\label{thm:degree-finiteness}
Let $a,b\ge1$ be fixed integers.
\begin{enumerate}
\item Every connected cut-percolating bigraph of degrees $(a,b)$
has an effective reflection presentation of rank at most $a+b-2$.
\item There are finitely many such bigraphs up to isomorphism if
and only if at least one of $a,b$ is odd.
\end{enumerate}
\end{theorem}
\begin{proof}
Choose an effective presentation with $S=I\cup J$ and put
$K=I\cap J$. The degrees are
\[
 a=[W_I:W_K],\qquad b=[W_J:W_K].
\]
Call a component of the diagram induced on $I$ \emph{active}
if it contains a node outside $K$. If these active components
have ranks $r_1,\ldots,r_t$ and relative parabolic indices
$d_1,\ldots,d_t$, then
\[
 a=\prod_{i=1}^t d_i,\qquad
 \sum_{i=1}^t r_i\le\sum_{i=1}^t(d_i-1)\le a-1.
\]
The first inequality follows from Lemma~\ref{lem:parabolic-min-index}.
The second follows by repeatedly using
$(u-1)+(v-1)\le uv-1$ for $u,v\ge1$.
The analogous sum of active ranks for $J$ is at most $b-1$.
Every node of $I\setminus K$ or $J\setminus K$ belongs to an
active component. Every component of the diagram on $K$ must
touch one of these nodes, since otherwise it would be an entire
component of $S$ discarded from the effective presentation.
Thus the active $I$- and $J$-components together cover $S$,
giving $|S|\le a+b-2$.

At bounded rank, the only unbounded parameter in the finite
Coxeter classification is the label $m$ in a dihedral component
$I_2(m)$. Consider its two nodes. If one lies in $I\setminus J$
and the other in $J\setminus I$, this component contributes a
factor two to each of $a,b$. In every other effective assignment
with $I\cup J$ containing both nodes, one parabolic contains
both nodes and the other contains zero or one. The nontrivial
local degree is then $2m$ or $m$, so $m\le\max\{a,b\}$.
If at least one degree is odd, the unbounded assignment is
impossible. There are then only finitely many effective diagrams
of bounded rank and bounded labels, and only finitely many choices
of $I,J$ in each. This proves finiteness.

If both degrees are even, start with $C_{2m}$ and replace every
left vertex by $b/2$ twins and every right vertex by $a/2$ twins.
The resulting bigraph has degrees $(a,b)$. It is a reflection
bigraph: the cycle uses $I_2(m)$, and uniform twin duplication
is obtained by taking its tensor product with the complete
bigraph $K_{b/2,a/2}$, itself a reflection bigraph for a product
of symmetric groups. Products of Coxeter systems realize these
tensor products. The number of vertices grows with $m$, giving
infinitely many pairwise nonisomorphic examples.
\end{proof}

\subsection{The intrinsic fold group}\label{sec:intrinsic-fold-group}
The reflection representation in Theorem~\ref{thm:classification}
need not use the entire fold group. The following refinement
identifies that group once twins are removed. Atomic folds
are the reflections themselves, rather than merely lifts of
reflections in a quotient.

\begin{theorem}\label{thm:intrinsic}
Let $H$ be a finite connected twin-free cut-percolating bigraph
with an edge. Then $\Fold(H)$ has a faithful finite real reflection
representation whose full reflection set is exactly the set of
atomic fold involutions. Moreover, there is a Coxeter system
$(\Fold(H),S)$ and $I,J\subseteq S$ realizing the given vertex
and edge action of $H$ as the reflection bigraph
$\mathcal R(\Fold(H);I,J)$.
\end{theorem}

\begin{lemma}\label{lem:product-connected}
The part-respecting tensor product of two connected bigraphs
with an edge is connected. Every fold of one factor lifts to a
fold of the tensor product by fixing the other coordinate.
If both factors are twin-free, their atomic folds lift to atomic
folds of the product.
\end{lemma}
\begin{proof}
For any two product vertices choose paths in the factors.
Their lengths have the same parity. Insert backtracks along an
edge into the shorter path until the lengths agree, and then
walk in both coordinates simultaneously. This proves connectivity.

For a fold $f$ of one factor, use the involution $(v,x)\mapsto
(v,fx)$. The two exchanged sides are the products with the
original sides; there is no edge between them. Hence each
component of the moved induced subgraph is sent to a different
component. If $f$ is atomic, each of its two moved components
contains an edge: an isolated moved vertex and its mate would
be twins, because all their neighbors are fixed. The connectivity
argument shows that their products with the other factor are
connected, so the lifted fold is atomic.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:intrinsic}]
Induct on the number of edges. For one edge the fold group and
its reflection representation are trivial. Otherwise
Theorem~\ref{thm:tensor} gives $H=R\otimes F$, where $R$ is the
Fiedler quotient and $F$ the residual factor. Both are connected,
both are twin-free (a twin pair in either factor would yield a
twin pair in $H$), and $F$ cut-percolates by Theorem~\ref{thm:inherit}.
The quotient has at least two edges, so $F$ is smaller.
Write $W$ for the image of $\Fold(H)$ on the Fiedler eigenspace.
It is a finite real reflection group. Its action on $R$ is
faithful because the spectral vertex images span that eigenspace.

Let $f$ be an atomic fold of $H$. If it is visible on the
Fiedler eigenspace, the proof of Theorem~\ref{thm:inherit} gives
\[
 f(v,x)=(\alpha v,\tau_vx),
\]
where $\alpha$ is a reflection in $W$ and every $\tau_v$ is a
twin permutation of $F$. Twin-freeness gives $\tau_v=1$.
Every reflection in $W$ has such an atomic lift, so these folds
generate $W\times1$ on the tensor coordinates.

If $f$ is invisible, it has the form $f(v,x)=(v,\tau_vx)$.
For every edge $vw$ of $R$, $(\tau_v,\tau_w)$ is an automorphism
of $F$. If $v,v'$ share the neighbor $w$, composing these
pairs yields an automorphism of $F$ fixing the opposite part
pointwise. Such an automorphism only permutes twins, so
$\tau_v=\tau_{v'}$. Connectedness propagates this equality:
all left $\tau_v$ agree, and all right $\tau_w$ agree. Thus
$f=1\times\beta$ for one automorphism $\beta$ of $F$.
Restricting $f$ to an edge fiber, as in Theorem~\ref{thm:inherit}, shows that $\beta$ is a genuine fold.
Moreover it is atomic; otherwise its distinct moved component
pairs would lift to more than one pair for $f$.

Conversely, every fold of $F$ lifts by
Lemma~\ref{lem:product-connected}. Therefore
\[
 \Fold(H)=W\times\Fold(F).
\]
The two factors commute and intersect trivially. The induction
hypothesis supplies a faithful reflection representation of
$\Fold(F)$ with atomic folds exactly its reflections. Take its
direct sum with the representation of $W$. A reflection in this
direct sum acts as a reflection in exactly one factor and as the
identity in the other. The visible lifts above and the atomic
lifts from $F$ show that these are precisely the atomic folds
of $H$.

Finally, $R$ is a reflection bigraph for $W$ with its given
permutation action, and the induction hypothesis says the same
for $F$ and $\Fold(F)$. The product of the two Coxeter systems
and the union of the respective parabolics give exactly the
action on $R\otimes F=H$.
\end{proof}

\paragraph{Adding twins.}
Use the uniform twin blowup of Definition~\ref{def:twins}. The symmetric group $\mathfrak S_a$ consists of all
permutations of $a$ elements. A \emph{semidirect product}
$N\rtimes Q$ below means that $Q$ permutes the independent
symmetric-group factors of $N$ by its action on twin classes.

\begin{lemma}\label{lem:twin-fold}
An atomic fold in a connected bigraph either transposes two
twins and fixes all other vertices, or descends to an atomic
fold of its twin quotient, fixing every vertex in each fixed
quotient class pointwise.
\end{lemma}
\begin{proof}
Let $f$ be atomic, and suppose a twin class $T$ is preserved
by $f$ but not fixed pointwise. Choose $u\in T$ with $fu\ne u$.
If a neighbor $w$ of $u$ were moved, twinhood gives the two
edges $uw$ and $(fu)w$ inside the moved induced subgraph.
They connect $u$ to $fu$, forcing that component to be
preserved by $f$, contrary to the fold condition. Hence all
neighbors of $T$ are fixed. The moved vertices of $T$ are
isolated components. Atomicity now forces $f$ to transpose
only $u,fu$, which are twins.

Otherwise every quotient-fixed class is fixed pointwise, and
every moved class is exchanged with a different twin class.
The moved subgraph is a blowup of the moved subgraph in the
quotient. Components containing an edge lift to connected
components, since all adjacencies between classes are complete.
An isolated moved quotient vertex would have an isolated
exchanged mate with the same fixed neighborhood, contradicting
twin-freeness of the quotient. Thus all moved components
contain an edge, and the two components exchanged by $f$
project to exactly two quotient components exchanged by its
induced involution. This is an atomic quotient fold.
\end{proof}

\begin{corollary}[Uniform twins]\label{cor:all-twins}
Let $G=(A_0,B_0;E_0)$ be a finite connected twin-free bigraph
with an edge. For every $a,b\ge1$, with the natural permutation
action,
\[
 \Fold(G(a,b))\cong
 \left(\mathfrak S_a^{A_0}\times\mathfrak S_b^{B_0}\right)
 \rtimes\Fold(G).
\]
Every finite connected cut-percolating bigraph $H$ with an edge
has the form $G(a,b)$ for a twin-free cut-percolating quotient
$G$. In this case, modulo independent permutations inside twin
classes, the full fold group is the finite Coxeter group
in Theorem~\ref{thm:intrinsic}.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:twin-fold}, every atomic fold of $G(a,b)$
induces a quotient fold or the identity. All transpositions
inside a twin class are atomic folds, so the full product of
symmetric groups lies in $\Fold(G(a,b))$. Conversely, choose
clone indices consistently and lift every fold of $G$ by
retaining its clone index. A quotient fold's fixed classes
are fixed pointwise, and its moved components lift to
exchanged components. Thus these lifts belong to the fold
group and give a group section. The quotient-map kernel is
precisely the independent twin permutations, proving the formula.

For cut-percolating $H$, part transitivity makes the twin
classes on each specified part have a common size, say $a,b$.
Thus $H=G(a,b)$. The formula implies that $\Fold(G)$ is
transitive on each quotient part; the classification gives
cut-percolation of $G$. Apply Theorem~\ref{thm:intrinsic}.
\end{proof}

\begin{corollary}[Atomic generators bounded by the degrees]\label{cor:degree-generators}
Let $H$ be a finite connected cut-percolating bigraph of degrees
$d_A,d_B$. Its full fold group is generated by at most
$d_A+d_B-2$ atomic fold involutions. Consequently a positive
recognition certificate needs at most
$\min\{|V(H)|-2,d_A+d_B-2\}$ atoms.
\end{corollary}
\begin{proof}
Write $H=G(a,b)$ as in Corollary~\ref{cor:all-twins}, and let
$G$ have degrees $r,s$. By Theorem~\ref{thm:intrinsic}, the
intrinsic Coxeter system of $\Fold(G)$ realizes $G$.
It is effective: any diagram component in both vertex
stabilizers would act trivially, contradicting faithfulness;
and connectedness requires the union of the two parabolics
to contain the simple system. The rank argument in the proof of
Theorem~\ref{thm:degree-finiteness} gives at most $r+s-2$ simple
generators, all atoms.
Their clone-index-preserving lifts are atomic by the proof of Lemma~\ref{lem:twin-fold}, since a moved quotient component
contains an edge. Add $a-1$ transpositions connecting the
clones in one left twin class and $b-1$ such transpositions
in one right twin class. The quotient group is transitive
on each part. Conjugating these transpositions by its lifts
gives the corresponding generators in every twin class.
Thus they generate the full semidirect product, using at most
\[
 r+s+a+b-4\le br+as-2=d_A+d_B-2
\]
atoms. The inequality is equivalent to
$(b-1)(r-1)+(a-1)(s-1)\ge0$. The $|V(H)|-2$ certificate
bound follows by adding atoms that merge two current vertex
orbits until the two part orbits remain.
\end{proof}

\paragraph{Why the twin-free hypothesis is needed.}
For $H=C_6(3,1)$, the group above is
$\mathfrak S_3^3\rtimes\mathfrak S_3$, where the last factor
permutes the three left twin classes. Its order is $1296$.
Its subgroup $C_3^3\rtimes C_3$ of order $81$ is nonabelian;
here $C_3$ is a cyclic group of order three. It is a Sylow
three-subgroup, meaning its order is the largest power of
three dividing the full group order. In contrast, every
finite Coxeter group of order $1296$ has abelian Sylow
three-subgroups. Indeed, the only irreducible finite types
whose orders can divide $1296=2^4 3^4$ are $A_1,A_2,A_3,B_2,B_3$
and dihedral types; all have cyclic Sylow three-subgroups.
Their direct products have abelian Sylow three-subgroups.
Thus $\Fold(H)$ itself need not be a Coxeter group before
twins are removed, even for this twelve-vertex example.

\subsection{Odd prime degree}\label{sec:prime-degree}
The following small part of the finite Coxeter classification is
enough for a complete list at every odd prime degree.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:prime-index}
Let $(W,S)$ be a finite irreducible Coxeter system and let
$T\subsetneq S$ have odd prime index $p$. Then one
of the following holds:
\begin{enumerate}
\item $W$ has type $A_{p-1}$ and $T$ omits an endpoint of its
path diagram;
\item $W$ has type $I_2(p)$ and $T$ contains one of its two nodes.
\end{enumerate}
The alternatives coincide for $p=3$.
\end{lemma}
\begin{proof}
The parabolic must be maximal among standard parabolics. Otherwise
an intermediate standard parabolic factors its index into two
integers greater than one. It therefore omits a single node.
In type $A_{n-1}$, the resulting indices are $\binom nk$ for
$1\le k<n$. For $2\le k\le n-2$, this number exceeds $n$.
If it were prime $p$, the identity
$k\binom nk=n\binom{n-1}{k-1}$ would force $p$ to divide the
positive integer $\binom{n-1}{k-1}=(k/n)p<p$, a contradiction.
Only endpoint omissions remain, of index $n=p$.
The indices in $B_r$ are $2^k\binom rk$ for $1\le k\le r$.
In $D_r$ they are $2^k\binom rk$ for $1\le k\le r-2$ and
$2^{r-1}$ at the two fork endpoints. All are even.
For the exceptional types, the distinct indices are:
\begin{center}\small
\begin{tabular}{ll}
\toprule
Type&Maximal standard parabolic indices\\\midrule
$E_6$&$27,72,216,720$\\
$E_7$&$56,126,576,756,2016,4032,10080$\\
$E_8$&$240,2160,6720,17280,60480,69120,241920,483840$\\
$F_4$&$24,96$\\
$H_3$&$12,20,30$\\
$H_4$&$120,600,720,1200$\\\bottomrule
\end{tabular}
\end{center}
None is prime. These integers follow directly by dividing the
standard finite Coxeter group orders by the orders after one
node is deleted \cite{Humphreys}. Finally, a maximal standard
parabolic in $I_2(m)$ has index $m$, giving $m=p$.
\end{proof}

\paragraph{The four families.}
The \emph{hypercube} $Q_p$ has vertices $\{0,1\}^p$, with an
edge when two strings differ in one coordinate; its parts are
the strings of even and odd coordinate sum. The \emph{crown}
on $2q$ vertices is $K_{q,q}$ with one perfect matching removed.
The \emph{middle-layer inclusion bigraph} $M_p$ has parts
$\binom{[2p-1]}{p-1}$ and $\binom{[2p-1]}p$, with adjacency
by containment. Here $[n]=\{1,\ldots,n\}$ and $\binom Xk$
denotes the family of all $k$-element subsets of $X$.

\begin{theorem}[Odd prime degree]\label{thm:prime-degree}
For every odd prime $p\ge5$, the connected $p$-regular
cut-percolating bigraphs are exactly
\[
 K_{p,p},\qquad Q_p,\qquad
 K_{p+1,p+1}\setminus\text{a perfect matching},\qquad M_p.
\]
For $p=3$, the complete list is $K_{3,3}$, $Q_3$, $M_3$
(also called the Desargues graph), and the $192$-vertex edge--triangle
incidence bigraph of the regular $24$-cell, described in
Section~\ref{sec:large-girth}. The crown with
four vertices in each part coincides with $Q_3$.
\end{theorem}
\begin{proof}
Take an effective connected presentation and put $K=I\cap J$.
Since $[W_I:W_K]=[W_J:W_K]=p$, each of $I,J$ has exactly one
active component. Lemma~\ref{lem:prime-index} shows that each
is either $A_{p-1}$ or $I_2(p)$ and that
\[
 I\setminus J=\{s\},\qquad J\setminus I=\{t\}.
\]
The active component on $I$ consists of $s$ and exactly one
component $L$ of $K$: either $L=A_{p-2}$ with $s$ joined to an
endpoint by an edge labeled three, or $L=A_1$ with its edge
to $s$ labeled $p$. Similarly $t$ attaches to one component
$L'$ of $K$. No other component of $K$ remains in an effective
presentation.

For $p\ge5$, suppose that an active component is $I_2(p)$.
If $L=L'$, the other active component would also have to be
$I_2(p)$, because its part in $K$ must be the same one-node
component. Two edges labeled $p\ge5$ meeting at that node are
incompatible with positive definiteness of the Coxeter Gram
matrix, the matrix of inner products of the unit normals to
its simple walls; see Lemma~\ref{lem:large-labels}.
If $L\ne L'$ and $s,t$ were joined, the whole diagram
would be irreducible. For $p\ge7$, no finite irreducible diagram
of rank at least three contains an edge labeled $p$. For $p=5$,
the only possibilities are $H_3,H_4$; a second $I_2(5)$ gives
two edges labeled five, while an $A_4$ component gives total
rank six. Neither is possible. Hence $s,t$ commute, the two
active components are separate, and the bigraph is $K_{p,p}$.

It remains to consider two active components of type $A_{p-1}$.
If $L=L'$, then $s,t$ attach to the same or opposite endpoints
of one $A_{p-2}$ path. They cannot be joined directly, since
finite Coxeter diagrams have no cycle. Attachment to the same
endpoint gives $D_p$, and attachment to opposite endpoints
gives $A_p$. These presentations yield respectively $Q_p$
and the crown with $p+1$ vertices in each part.
For the first identification, $D_p$ acts by coordinate
permutations and changes of an even number of coordinate signs.
Its two vertex orbits are the sign vectors in $\{-1,1\}^p$
with an even or odd number of negative coordinates, and
adjacency changes one coordinate.
For the second, $A_p$ is the permutation group on $p+1$ points:
the two parts are singletons and $p$-subsets, with containment
as adjacency. Identifying a $p$-subset with its missing point
gives the crown.

If $L\ne L'$, then $s,t$ are endpoints of two disjoint
$A_{p-1}$ paths. If they commute, the bigraph is again
$K_{p,p}$. If they are joined by a label three, the diagram is
$A_{2p-2}$ and the two coset spaces are the $(p-1)$- and
$p$-subsets of a $(2p-1)$-point set, yielding $M_p$.
A larger joining label would be internal in a path of rank
$2p-2\ge8$, impossible in the finite Coxeter classification.
This exhausts $p\ge5$.

When $p=3$, the two alternatives in
Lemma~\ref{lem:prime-index} coincide as $A_2=I_2(3)$.
The common component $L=L'$ consists of one node, giving $A_3$
and $Q_3$, also the four-by-four crown. For $L\ne L'$, the
joining labels two, three, and four give respectively
$A_2\times A_2$, $A_4$, and $F_4$. Labels at least five do
not give a finite diagram of the form $3$--$m$--$3$.
The three resulting graphs are $K_{3,3}$, $M_3$, and the
$24$-cell edge--triangle incidence graph.
All listed presentations are reflection bigraphs and hence
cut-percolating by Conlon--Lee \cite{CL}.
\end{proof}

\subsection{Graphs without short cycles}\label{sec:large-girth}
The \emph{girth} of a graph is the length of a shortest cycle, with
girth infinity if it has no cycle. The \emph{subdivision} $S(G)$
replaces each edge $uv$ of $G$ by a path $u,x_{uv},v$ of two edges.
Its specified parts are the original vertices and the new edge
vertices. The $d$-dimensional \emph{hypercube} $Q_d$ has vertex set
$\{0,1\}^d$ and joins two binary strings differing in one coordinate.
The dodecahedral graph uses the twenty vertices and thirty edges
of the regular dodecahedron. The $120$-cell graph uses the
vertices and edges of the regular four-dimensional polytope
with $120$ dodecahedral three-dimensional faces. The $24$-cell is the convex hull
of the twenty-four coordinate permutations of $(\pm1,\pm1,0,0)$.
The \emph{edge--triangle
incidence bigraph of the $24$-cell} has one vertex for each edge
and one for each triangular face, with adjacency meaning containment.

\begin{theorem}\label{thm:large-girth}
Up to exchanging the specified parts, the connected cut-percolating
bigraphs of minimum degree at least two and girth at least eight
are exactly the following:
\begin{center}
\begin{tabular}{lrrl}
\toprule
Bigraph & Vertices & Degrees in the two parts & Girth\\
\midrule
$C_{2m}$, $m\ge4$ & $2m$ & $(2,2)$ & $2m$\\
$S(Q_d)$, $d\ge3$ & $(d+2)2^{d-1}$ & $(d,2)$ & $8$\\
$S(\text{dodecahedral graph})$ & $50$ & $(3,2)$ & $10$\\
$S(\text{$120$-cell graph})$ & $1800$ & $(4,2)$ & $10$\\
Edge--triangle incidence of the $24$-cell & $192$ & $(3,3)$ & $8$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\Needspace{5\baselineskip}
\begin{corollary}\label{cor:large-girth-min-degree}
The edge--triangle incidence bigraph of the $24$-cell is the only
connected cut-percolating bigraph of minimum degree at least three
and girth at least eight. Every other connected cut-percolating
bigraph of minimum degree at least three contains a four-cycle or
a six-cycle.
\end{corollary}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \foreach \yy/\name/\desc in {
      0/{$I_2(m)$}/{$C_{2m}$},
      -1.15/{$B_d$}/{$S(Q_d)$},
      -2.3/{$H_3$}/{subdivided dodecahedron},
      -3.45/{$H_4$}/{subdivided $120$-cell},
      -4.6/{$F_4$}/{$24$-cell edge--triangle incidence}} {
    \node[anchor=east,font=\bfseries] at (-.5,\yy) {\name};
    \node[anchor=west] at (4.65,\yy) {\desc};
  }
  \draw[fold edge] (0,0)--(1.25,0);
  \node[part A,minimum size=6pt] at (0,0) {};
  \node[part A,draw=foldorange,fill=foldorange,minimum size=6pt] at (1.25,0) {};
  \node[fill=white,inner sep=2pt] at (.625,.22) {$m\ge4$};
  \foreach \yy/\diagramN/\edgeLabel in {-1.15/4/4,-2.3/3/5,-3.45/4/5} {
    \draw[fold edge] (0,\yy)--(1.1,\yy);
    \node[part A,minimum size=6pt] at (0,\yy) {};
    \node[part A,draw=foldorange,fill=foldorange,minimum size=6pt] at (1.1,\yy) {};
    \node[fill=white,inner sep=1.5pt] at (.55,\yy+.2) {$\edgeLabel$};
    \ifnum\diagramN=3
      \draw[fold edge] (1.1,\yy)--(2.2,\yy);
      \node[part A,draw=foldgray,fill=foldgray,minimum size=6pt] at (2.2,\yy) {};
    \else
      \draw[fold edge] (1.1,\yy)--(2.2,\yy)--(3.3,\yy);
      \node[part A,draw=foldgray,fill=foldgray,minimum size=6pt] at (2.2,\yy) {};
      \node[part A,draw=foldgray,fill=foldgray,minimum size=6pt] at (3.3,\yy) {};
    \fi
  }
  \draw[white,line width=3pt] (1.65,-1.15)--(2.75,-1.15);
  \node[fill=white,inner sep=2pt] at (2.2,-1.15) {$\cdots$};
  \draw[fold edge] (0,-4.6)--(1.1,-4.6)--(2.2,-4.6)--(3.3,-4.6);
  \node[part A,draw=foldgray,fill=foldgray,minimum size=6pt] at (0,-4.6) {};
  \node[part A,minimum size=6pt] at (1.1,-4.6) {};
  \node[part A,draw=foldorange,fill=foldorange,minimum size=6pt] at (2.2,-4.6) {};
  \node[part A,draw=foldgray,fill=foldgray,minimum size=6pt] at (3.3,-4.6) {};
  \node[fill=white,inner sep=1.5pt] at (1.65,-4.4) {$4$};
\end{tikzpicture}
\caption{The effective Coxeter diagrams for girth at least eight.
Blue marks $I\setminus J=\{s\}$, orange marks
$J\setminus I=\{t\}$, and gray nodes belong to $I\cap J$.
The two distinguished nodes must be joined by a label at least
four. The finite Coxeter classification leaves just these five
possibilities; see Theorem~\ref{thm:large-girth}.
Each marked endpoint is omitted from the opposite parabolic.
Unlabeled edges have label three.}
\label{fig:coxeter-large-girth}
\end{figure}

Barnhill's angle formula for standard parabolic subgroups
\cite[Proposition~6.8]{Barnhill} gives the exact girth
$2\min\{m_{st}:s\in I\setminus J,\ t\in J\setminus I\}$
of a reflection bigraph when neither parabolic contains the other.
For the exhaustion argument, we only need the following elementary
upper bound, which we prove directly.

\begin{lemma}[A cycle from a cross pair]\label{lem:dihedral-cycle}
For $s\in I\setminus J$ and $t\in J\setminus I$,
$\mathcal R(W;I,J)$ contains a cycle of length $2m_{st}$.
\end{lemma}
\begin{proof}
The rank-two parabolic group $D=W_{\{s,t\}}$ is dihedral of order
$2m_{st}$. By the parabolic intersection property,
\[
 D\cap W_I=\langle s\rangle,\qquad
 D\cap W_J=\langle t\rangle.
\]
Consequently, the left and right cosets of these two order-two
subgroups embed in the two vertex parts of $\mathcal R(W;I,J)$.
The edges indexed by $D$ are distinct: their common stabilizer
is $D\cap W_{I\cap J}=\{1\}$. They form the rank-two reflection
bigraph, which is the cycle $C_{2m_{st}}$. Extra edges in the
ambient graph do not remove this cycle.
\end{proof}

\begin{lemma}[No two large labels meet]\label{lem:large-labels}
In a finite Coxeter diagram, no vertex is incident with two
edges whose labels are at least four.
\end{lemma}
\begin{proof}
Choose unit inward normals to the simple mirrors. Their Gram
matrix is positive definite and has entries
$-\cos(\pi/m_{st})$ off the diagonal. Suppose a vertex has two
neighbors with labels at least four. Put
$a,b\ge1/\sqrt2$ for the corresponding cosines and
$c\ge0$ for the cosine between those neighbors. The relevant
three-by-three principal determinant is
\[
 1-a^2-b^2-c^2-2abc\le0,
\]
contrary to positive definiteness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:large-girth}]
Choose a connected reflection presentation with $S=I\cup J$,
and put $K=I\cap J$. Neither $I\setminus J$ nor
$J\setminus I$ is empty: otherwise one part would have degree
one. Lemma~\ref{lem:dihedral-cycle} and girth at least eight
give $m_{st}\ge4$ for every pair
$s\in I\setminus J$, $t\in J\setminus I$.
Lemma~\ref{lem:large-labels} therefore forces
\[
 I\setminus J=\{s\},\qquad J\setminus I=\{t\}.
\]
These two nodes are joined by a label at least four. All other
nodes belong to $K$. Every irreducible component avoiding $s,t$
lies in both parabolics and cancels from both coset spaces, so
it can be discarded.

The finite irreducible Coxeter diagrams containing an edge labeled
at least four are precisely $I_2(m)$ for $m\ge4$, $B_d$ for
$d\ge3$, $F_4$, $H_3$, and $H_4$. In every case this edge is
unique. Our parabolics omit its opposite endpoints:
\[
 I=S\setminus\{t\},\qquad J=S\setminus\{s\}.
\]
For $I_2(m)$ this gives $C_{2m}$. For $B_d$, marking the
terminal edge labeled four gives the vertex--edge incidence of
the $d$-cube, namely $S(Q_d)$. The diagrams $H_3,H_4$ have a
terminal edge labeled five; they give respectively vertex--edge
incidence of the dodecahedron and of the $120$-cell. The middle
edge labeled four in $F_4$ gives edge--triangle incidence of the
$24$-cell. The rank-two case $B_2$ is already $I_2(4)$.

All these incidence graphs are reflection bigraphs and hence
cut-percolating by Conlon--Lee. Their girths are as listed.
For subdivisions, girth doubles: the hypercube has girth four,
and the dodecahedral and $120$-cell graphs have girth five.
The edge--triangle incidence of the $24$-cell has girth eight.
The geometric verification of these girths is given below.
\end{proof}

\paragraph{Girths of the positive examples.}
The dodecahedron and the $120$-cell have pentagonal two-faces.
The directions of the incident edges at a vertex form a simplex,
called its \emph{vertex figure}. Thus any two incident edges
lie in a pentagonal face and meet at angle $108^\circ$.
In a cycle of length three or four, let $u_1,\ldots,u_k$ be its
successive unit displacement vectors. Adjacent vectors have scalar
product $c=\cos72^\circ>0$, and their sum is zero. For $k=3$ this
would give $0=3+6c$. For $k=4$ it would give
\[
 0=4+8c+2(\langle u_1,u_3\rangle+\langle u_2,u_4\rangle)
 \ge8c>0.
\]
Thus neither skeleton has a triangle or a square; pentagonal faces
give girth five. Their subdivisions have girth ten. A hypercube
has no triangle and has square faces, giving girth four and eight
before and after subdivision.

For the $24$-cell, use the $24$ coordinate permutations of
$(\pm1,\pm1,0,0)$, joining pairs at squared distance two. Its
triangular faces are precisely its three-vertex cliques, and the
graph induced on the neighbors of any vertex is a cube $Q_3$.
Two different edges belong together to at most one triangular
face, ruling out a four-cycle in edge--triangle incidence. A
six-cycle would use three distinct edges that pairwise lie in
three distinct triangles. These three edges are either the sides
of a single triangle, which would repeat that face, or have a
common endpoint. In the latter case their other endpoints form
a triangle in its cube neighborhood, also impossible. A square
in that cube neighborhood gives four incident edges and four
triangular faces, hence an eight-cycle in the incidence bigraph.
This proves its girth is eight.

\subsection{Odd degree without four-cycles}
The same diagram argument gives a sharper conclusion at odd
regular degree, with no primality assumption. Recall that $M_d$
is the inclusion bigraph between the $(d-1)$- and $d$-subsets
of $[2d-1]$, defined in Section~\ref{sec:prime-degree}.

\begin{theorem}\label{thm:odd-no-four-cycles}
For every odd integer $d\ge3$, the connected $d$-regular
cut-percolating bigraphs without a four-cycle are exactly $M_d$,
and, when $d=3$, the edge--triangle incidence bigraph of the
$24$-cell.
\end{theorem}
\begin{proof}
Choose an effective connected reflection presentation, with
$S=I\cup J$ and $K=I\cap J$.
By Lemma~\ref{lem:dihedral-cycle}, every node of $I\setminus J$
is adjacent in the diagram to every node of $J\setminus I$:
a nonadjacent pair would have label two and give a four-cycle.
Finite irreducible Coxeter diagrams are trees. The complete
bipartite subgraph between these two nonempty exclusive sets
therefore has a singleton side. Suppose $I\setminus J=\{s\}$.

If $J\setminus I$ has at least two nodes, they are neighbors
of $s$. If $s$ has no other neighbor, its active component in
$I$ is $A_1$, giving degree two, contrary to oddness.
Thus $s$ has degree three in the diagram, with two neighbors
in $J\setminus I$ and one in $K$. It is the unique branch
node of a diagram of type $D$ or $E$.
Let $\ell_1,\ell_2$ be the lengths of the two arms starting
in $J\setminus I$, and let $\ell_3$ be the length of the
arm entirely in $K$. The local degrees are
\[
 [W_I:W_K]=\ell_3+2,
 \qquad [W_J:W_K]=(\ell_1+1)(\ell_2+1).
\]
For their common value to be odd, both $\ell_1,\ell_2$
must be even. A type-$D$ diagram has arms $1,1,r-3$,
so this is impossible. The type-$E$ arms are $1,2,L$,
where $L\in\{2,3,4\}$. The only possibility would use
the two even arms, leaving $\ell_3=1$; but then the two
degrees are $3$ and $3(L+1)$, unequal. We conclude that
$J\setminus I$ is also a singleton, say $\{t\}$.

The adjacent nodes $s,t$ are omitted from opposite maximal
parabolics. Regularity says these parabolics have equal
orders. In type $A_r$, adjacent omissions have indices
$\binom{r+1}i,\binom{r+1}{i+1}$; equality forces
$r=2i$, and the resulting graph is $M_{i+1}$.
In type $B_r$, number the nodes $0,\ldots,r-1$ with the
edge labeled four between $0$ and $1$. Omitting adjacent
nodes $k,k+1$ gives local degrees $2(k+1)$ and $r-k$;
the first is always even. In type $D_r$, number the long
arm edges starting at the branch node by $k=0,1,\ldots$.
Their local degrees are $2(k+3)$ and $r-k-2$, while a
fork edge has one local degree two. Thus neither type
contributes an odd regular example.
The maximal parabolic indices in $E_7,E_8,H_3,H_4$ are
all distinct. In $E_6$, the equal-index nodes are in opposite
arms and are not adjacent. The only adjacent equal-index
pair in $F_4$ is its middle edge, giving degree three and
the $24$-cell graph. Dihedral diagrams give degree two.
This exhausts the finite list.

Conversely, $M_d$ is a reflection bigraph with the two
adjacent central nodes of $A_{2d-2}$ distinguished. Its
girth is six by Barnhill's formula, or directly by subset
containment: two distinct $(d-1)$-subsets have at most
one common $d$-superset, excluding four-cycles, and the
three $(d-1)$-subsets extending a fixed $(d-2)$-subset by
three different points give a six-cycle. The $24$-cell
example was verified above. Both are cut-percolating.
\end{proof}

\section{A local obstruction that survives twins}\label{app:local-obstruction}
The profile inequality in Lemma~\ref{lem:profile-psd} also lifts a
local distance obstruction to arbitrary uniform twin blowups.
The unblown weighted-root method of \cite[Theorem~3]{KMPW}
uses the same principle: weight vertices by their distance from a
root, and compare the leading terms of a two-by-two minor.
Here the profiles retain enough information to choose two
neighborhood bijections even when the source vertices have twins.

Write $\operatorname{dist}_F(x,y)$ for graph distance, the minimum
number of edges in a path from $x$ to $y$. A rooted homomorphism
$\phi:F\to F$ fixing $v$ is \emph{distance-preserving from $v$}
if $\operatorname{dist}_F(v,\phi(z))=\operatorname{dist}_F(v,z)$
for every vertex $z$.

\begin{proposition}\label{prop:local-twin-obstruction}
Let $F=(A,B;E)$ be a connected $C_4$-free biregular bigraph,
with left degree at least three, right degree at least two,
and $\Aut(F)$ transitive on $B$. Fix $v\in B$ and $u_1\in N_F(v)$.
Suppose that for no distinct $x,y\in N_F(v)$ is there a
distance-preserving rooted homomorphism $\phi:F\to F$ such that
\[
 \phi(v)=v,\qquad \phi(x)=\phi(y)=u_1,
\]
and such that both maps
$\phi:N_F(x)\to N_F(u_1)$ and
$\phi:N_F(y)\to N_F(u_1)$ are bijections.
Then $F(a,b)$ is not weakly norming for any $a,b\ge1$.
\end{proposition}

\begin{proof}
The degree and $C_4$-freeness assumptions imply twin-freeness.
Choose $u_2\in N_F(v)\setminus\{u_1\}$, which exists
by the right-degree assumption. Suppose that $F(a,b)$ is weakly
norming. First we obtain a
profile matrix at one fixed source root, with no source coloring.
Average the matrices of Lemma~\ref{lem:profile-psd} over all
partitions $A=C\sqcup D$, assigning each vertex independently
to either side with probability $1/2$. Every ordered pair of
distinct inner classes appears with the same positive factor.
The average is positive semidefinite. Source automorphisms
taking one root to another preserve the uncolored matrix,
including the inner and outer activity vectors, by the same
relabeling argument as in that lemma. Dividing out the common
root count and the positive averaging factor shows that the
following matrix at source root $v$ is positive semidefinite:
\[
 J_{p,q}=\sum_{\substack{x,y\in N_F(v)\\x\ne y}}
       \text{unnormalized weight of }(h_x=p,\ h_y=q).
\]
It is symmetric because the source pairs are ordered.

Delete all right clones above $v$. Use the inner left target
alphabet $N_F(v)$, the outer left alphabet $A\setminus N_F(v)$,
and the right alphabet $B\setminus\{v\}$, with the incidence
kernel of $F$. Give every target state $z$ activity
$\gamma^{\operatorname{dist}_F(v,z)}$, where $\gamma>0$.
Lemma~\ref{lem:profile-psd} allows these separate alphabets
and zero kernel entries.

Every inner source class is monochromatic in a positive-weight
assignment. Indeed, two different labels in $N_F(v)$ have
no common right neighbor other than $v$, by $C_4$-freeness;
that label has been deleted, and a surviving neighboring right
clone exists.

For $u\in N_F(v)$, let $p_u$ be the profile containing $b$
copies of each label in $N_F(u)\setminus\{v\}$.
These profiles are distinct. They contain at least two
different labels, whose unique common left neighbor is $u$,
so a class with profile $p_u$ has every left clone at $u$.
Moreover, this profile permits a bijective choice of one label
from each remaining neighboring right base class. To see this,
form a bipartite graph between these base classes and the
labels in $N_F(u)\setminus\{v\}$, joining a class to every
label appearing on one of its clones. Each class has $b$
clones, and each target label occurs $b$ times in the profile.
For any set of source classes, its $b$ times as many slots fit
only into the labels adjacent to it, each with capacity $b$.
Every set of classes thus has at least as many adjacent labels.
This is Hall's matching condition, and it gives the desired
bijection.

Reinsert a virtual source root mapped to $v$. Every target
label assigned to a clone above $z$ is at distance at most
$\operatorname{dist}_F(v,z)$: lift a shortest source path to
the clones and apply the assignment to it. Consequently the
total exponent of $\gamma$ is at most
\[
 D=a\sum_{z\in A}\operatorname{dist}_F(v,z)
       +b\sum_{z\in B\setminus\{v\}}\operatorname{dist}_F(v,z).
\]
Equality holds exactly when every clone preserves distance.
The identity assignment attains this exponent.
Let $L_{ij}$ be the coefficient of $\gamma^D$ in
$J_{p_{u_i},p_{u_j}}$. The identity gives $L_{12}>0$.
We claim that $L_{11}=0$.

A contribution to $L_{11}$ would give two distinct inner
classes $x,y$, both assigned $u_1$, with the prescribed
profiles. Their remaining right neighborhoods are disjoint,
since a shared class would give a four-cycle through $v$.
We can therefore make the two matching choices above
independently, and choose one arbitrary clone label at
every other base vertex. The complete edges between clone
classes make the selected map a homomorphism of $F$.
Reinserting $v\mapsto v$ gives bijections on both marked
neighborhoods, and maximality of the exponent $D$ makes
the map distance-preserving. This contradicts the hypothesis.

The leading minor is consequently strictly negative:
\[
                       L_{11}L_{22}-L_{12}^2=-L_{12}^2<0.
\]
It is the coefficient of $\gamma^{2D}$ in the corresponding
minor of $J$. For sufficiently large finite $\gamma$, that
minor is negative, contradicting positive semidefiniteness.
The finite boundary model with zero incidence entries is
already permitted by Lemma~\ref{lem:profile-psd}.
\end{proof}

\begin{corollary}\label{cor:binary-not-norming}
The binary-coset bigraph $H_4$ is not weakly norming.
The same holds for every uniform twin blowup of $H_4$.
\end{corollary}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[font=\small\bfseries] at (0,4.55) {Source: distance four};
\node[font=\small\bfseries] at (6,4.55) {Target: distance at most two};
\coordinate (o) at (0,0);
\coordinate (x) at (-1.45,1.65);
\coordinate (y) at (1.45,1.65);
\coordinate (z) at (0,3.3);
\coordinate (ui) at (-.725,.825);
\coordinate (uj) at (.725,.825);
\coordinate (xu) at (-.725,2.475);
\coordinate (yu) at (.725,2.475);
\draw[fold edge] (o)--(ui)--(x)--(xu)--(z)--(yu)--(y)--(uj)--(o);
\foreach \name in {o,x,y,z}{\node[part A] at (\name) {};}
\foreach \name in {ui,uj,xu,yu}{\node[part B] at (\name) {};}
\node[below=4pt] at (o) {$0$};
\node[left=5pt] at (x) {$x$};
\node[right=5pt] at (y) {$y$};
\node[above=5pt] at (z) {$z=x+y$};
\node[left=5pt,font=\scriptsize] at (ui) {$U_i$};
\node[right=5pt,font=\scriptsize] at (uj) {$U_j$};
\node[left=5pt,font=\scriptsize] at (xu) {$x+U_j$};
\node[right=5pt,font=\scriptsize] at (yu) {$y+U_i$};
\draw[diagram arrow] (2.55,1.65)--(3.9,1.65)
 node[midway,above=5pt] {$\phi$};
\node[align=center,font=\scriptsize] at (3.22,.8)
 {$U_i,U_j$ both\\map to $U_k$};
\coordinate (K) at (6,1.65);
\coordinate (oo) at (6,0);
\coordinate (xx) at (4.8,2.8);
\coordinate (yy) at (7.2,2.8);
\coordinate (zz) at (7.5,.8);
\draw[fold edge] (oo)--(K)--(xx) (yy)--(K)--(zz);
\node[part B] at (K) {};
\foreach \name in {oo,xx,yy,zz}{\node[part A] at (\name) {};}
\node[left=4pt] at (K) {$U_k$};
\node[below=4pt] at (oo) {$0$};
\node[above=5pt,align=center] at (xx) {$x'$\\[-1pt]\scriptsize $b_k=0$};
\node[above=5pt,align=center] at (yy) {$y'$\\[-1pt]\scriptsize $b_k=1$};
\node[right=5pt] at (zz) {$z'\in U_k$};
\node[align=center,text=foldorange,font=\scriptsize] at (6,-.75)
 {a distance-preserving map\\cannot make this collapse};
\end{tikzpicture}
\caption{The local distance obstruction for $H_4$.
Points are filled and coset vertices are hollow. Choose
$x\in U_i$, $y\in U_j$ so that $z=x+y$ is at root distance
four. A putative collapse of both root cosets to $U_k$,
bijective on their point neighborhoods, allows a choice with
$x'=\phi(x)$ and $y'=\phi(y)$ having different ordinary
coordinate $b_k$ values. Any point collinear with both must
lie in $U_k$, since all other directions preserve $b_k$.
Thus $z'=\phi(z)$ has root distance at most two. The target
diagram shows membership in this one coset; target points
may coincide. Corollary~\ref{cor:binary-not-norming} makes
this obstruction analytic and retains it under twins.}
\label{fig:coset-corner}
\end{figure}
\begin{proof}
Apply Proposition~\ref{prop:local-twin-obstruction} to $H_4$
with the parts reversed: the left vertices are cosets and
the right vertices are points. Both degrees are four,
the graph is $C_4$-free, and translations are transitive on
points. Take the root point to be $0$.
Suppose a distance-preserving homomorphism $\phi$ maps two distinct
root cosets $U_i,U_j$ to the same root coset $U_k$, bijectively
on both point neighborhoods.

The three nonzero points of each source coset map bijectively
to $U_k\setminus\{0\}$. Choose $x\in U_i\setminus\{0\}$
and $y\in U_j\setminus\{0\}$ with images $a_k$ and $b_k$,
respectively. The point $z=x+y$ is collinear with both
$x$ and $y$ and has root distance four. To see the latter,
it suffices to show that $z$ lies in no $U_\ell$.
We have $z\notin U_i\cup U_j$ because $U_i\cap U_j=\{0\}$.
If either $x$ or $y$ has a nonzero ordinary coordinate,
that coordinate forces direction $i$ or $j$, already excluded.
Otherwise $z=a_i+a_j$, which is none of the $a_\ell$:
the only nonempty dependence among the four protected
directions is $a_1+a_2+a_3+a_4=0$.

Put $x'=\phi(x)$, $y'=\phi(y)$, and $z'=\phi(z)$.
The point $z'$ shares a coset with both $x'$ and $y'$.
If $z'\notin U_k$, neither of these cosets has direction $k$.
Every other direction preserves coordinate $b_k$, forcing
$b_k(z')=b_k(x')=b_k(y')$, a contradiction. Hence
$z'\in U_k$, so its distance from $0$ is at most two,
contrary to distance preservation. The proposition excludes
all uniform twin multiplicities.
\end{proof}

\begin{corollary}\label{cor:two-kernel-coset-witness}
For $H_4$, decorated H\"older already fails with two strictly
positive kernels: one on edges in a chosen coset direction
and one on all remaining edges. These two edge classes are
preserved by every oriented fold.
\end{corollary}
\begin{proof}
Work with the reversed parts as above. Partition the left
coset vertices into direction one and all other directions,
and choose the target profiles of $U_1,U_2$ at root $0$.
Translations preserve this source partition and act transitively
on roots, so the colored profile matrices at every root agree.
The two-profile proof of
Proposition~\ref{prop:local-twin-obstruction} now applies to
this colored matrix directly. The identity still contributes
to its off-diagonal entry, and the distance-preserving collapse
is still impossible for every pair of distinct source cosets.
Thus its leading minor is negative.

Choose a profile function giving a strictly negative quadratic
form. The rare-row interpolation and successive finite
approximations in Lemma~\ref{lem:profile-psd} then give a
finite model with strictly positive common kernel $W$ and a real
edge observable $F$ for which
$\Cov(X,Y)<0$. Here $X,Y$ are the sums of $F$ over the two
edge classes, as in Lemma~\ref{lem:cross-covariance}.
Strict negativity persists when zero entries are replaced by
sufficiently small positive entries; all parameters can be
chosen finite.

Let $Z(s,t)$ be the partition function with $We^{sF}$ on
the chosen direction and $We^{tF}$ on the others, and put
$\alpha=1/4$.
For the logarithmic H\"older gap
\[
 D(s,t)=\alpha\log Z(s,s)+(1-\alpha)\log Z(t,t)-\log Z(s,t)
\]
edge transitivity gives $\nabla D(0,0)=0$. Also $D(s,s)=0$
and $D_{st}(0,0)=-\Cov(X,Y)$. Consequently
\[
 \left.\frac{d^2}{d\varepsilon^2}D(\varepsilon,-\varepsilon)
 \right|_{\varepsilon=0}
                =4\Cov(X,Y)<0.
\]
For sufficiently small $\varepsilon>0$ the two positive
kernels $We^{\varepsilon F}$ and $We^{-\varepsilon F}$
therefore violate decorated H\"older on these two edge classes.
Coset direction is preserved by every atom, hence by every
oriented fold, proving the last assertion.
\end{proof}

\clearpage
\pdfbookmark[1]{References}{references}

\end{document}